\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm,heightrounded=false]{geometry}
\usepackage{mathtools,amssymb,enumitem,booktabs,microtype,flafter}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{links}{RGB}{18,73,128}
\definecolor{tealgraph}{RGB}{0,109,103}
\definecolor{redgraph}{RGB}{172,56,30}
\definecolor{bluegraph}{RGB}{51,74,153}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,
 pdftitle={Which Fourier modes parametrize slow manifolds with nonlinear fast reactions and cross diffusion?},
 pdfauthor={Haibo Lu},pdfdisplaydoctitle=true]{hyperref}
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\setlist[enumerate]{label=\textup{(\arabic*)},leftmargin=*}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\eps}{\varepsilon}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\newcommand{\D}{\mathrm D}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\im}{\operatorname{im}}
\newcommand{\spec}{\operatorname{spec}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\ol}{\overline}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\bino}[2]{\begin{pmatrix}#1\\#2\end{pmatrix}}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cS}{\mathcal S}

\newcommand{\pa}{\partial}

\newcommand{\sml}[1]{\textup{(#1)}}

\begin{document}
\title[Slow manifolds with nonlinear fast reactions and cross diffusion]{Which Fourier modes parametrize slow manifolds with nonlinear fast reactions and cross diffusion?}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{3 January 2027}
\begin{abstract}
We study locally invariant graphs over the current low Fourier modes
of a slow field in parabolic systems with fixed cross diffusion.
For two fields we characterize the limiting cutoffs on fixed
Sobolev balls with uniformly bounded slopes and uniform normal
domination. The principal decay rate at the cutoff must be constant
along the reaction branch. At the fast threshold the relaxation
rate must also be constant. A curved branch can select a unique
cutoff scale. For homogeneous reactions with analytic branch and
relaxation we give a criterion for prescribed interior cutoffs
and radii at some Sobolev order. It involves triples of equally
spaced wave vectors and distinguishes cutoffs with identical spectral
gaps. For systems we prove that even imaginary parts of the slow
eigenvalues must remain constant under a multiplicity condition,
and give a converse for transverse real crossings.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:introduction}

In a reaction--diffusion equation with a fast reaction, diffusion can
damp a short wave of a slow field more rapidly than the reaction damps
a spatially constant fast perturbation. One can prescribe just the
slower modes of the slow field and seek the other components as an
invariant graph \cite[\S5]{HK}, \cite[Theorem~3.1]{KS}. Which
cutoffs work on a neighborhood whose size does not shrink with the
reaction time? With fixed cross diffusion, even the shape of the
reaction branch can decide whether there is any such cutoff.

For example, on a periodic cube consider
\begin{equation}\label{eq:intro}
 u_t=\Delta(2u+v)+\frac{v^2/2-u}{\eps(1+c_0 v)},\qquad
 v_t=\Delta(u+2v).
\end{equation}
Both the linearization at zero and the limiting equation
$v_t=\Delta(2v+v^2/2)$ are independent of $c_0$. Prescribe the
\emph{current} coefficients of $v$ of energies $|k|^2\le n$, including
the whole last eigenspace. We ask for locally invariant $C^1$ graphs
through zero on a fixed small Sobolev ball, with uniformly bounded slopes.
We require normal domination, meaning that the norm of the linearized
flow on the quotient by the tangent space times the norm of the inverse
tangent flow is at most $C e^{-\beta t}$ with common $C,\beta>0$.

We prove in Section~\ref{sec:curved} that for $c_0=0$ there is no such
family with $\eps\to0$ and $n\to\infty$. For $c_0=3$ we can choose a
cutoff $n=n(\eps)$ for every sufficiently small $\eps$ so that such
graphs exist. Every such family satisfies $\eps n\to3/8$. In particular
keeping substantially fewer modes can destroy the possibility of
normal domination. The result concerns the original two-field PDE.
The nonexistence assertion leaves open other coordinates and graphs
without the uniform estimates.

\subsection{The criterion on the reaction branch}
For a scalar pair let $D$ be the constant diffusion matrix with
$D_{21}\ne0$, and let $f(x,u,v)/\eps$ be the fast term in the first
equation, while allowing smooth ordinary reactions in both equations.
We write $u=h(x,v)$ for the local attracting root of $f=0$ and
$a=-f_u$ on this branch, and suppose that $a(x,0)=a_0$ and
$h_v(x,0)=H$ are constant.
The principal decay matrix at the state $(h(x,v),v)$ on a wave
with $\eps |k|^2=q$ is $1/\eps$ times
\[
 qD+\mat{a}{-a h_v}00 .
\]
For a proposed positive limit $\Theta$ of $\eps n$, the smaller
eigenvalue at zero must be real, simple and at most $a_0$.
Normalize its eigenvector as $(\kappa,1)^T$. Our criterion is
\begin{equation}\label{eq:introtest}
 a(x,v)(h_v(x,v)-\kappa)=a_0(H-\kappa)
 \quad\text{for all small }v\text{ and all }x .
\end{equation}
This says that the same eigenvalue and eigenvector occur at the cut
at \emph{every} nearby state on the branch. At equality with the
constant fast rate $a_0$ we also require $a(x,v)=a_0$. At zero product
we take $\kappa=H$, so the branch must be linear. Under the stability and
regularity hypotheses in Section~\ref{sec:results} these conditions
are necessary and sufficient, including existence for every small
$\eps$ with a suitable choice of $n$ (Theorem~\ref{thm:class}).
A curved branch allows at most one limiting product. At the
endpoint we also characterize prescribed cuts by the separation
of two actual rates, including the ordinary reaction. The last
retained rate must stay below that of the constant fast mode by
a positive amount in physical time.

We give a second characterization for prescribed cutoffs with
$\eps n\to\Theta$ and a simple smaller eigenvalue at zero strictly
below $a_0$, including $\Theta=0$. Suppose $a,h$ and the slow reaction
restricted to the branch are independent of $x$. Prescribe radii of
order $b$ with $b$ sufficiently small, assuming $a,h$ analytic when
$b$ varies. Write $\nu$ for the midpoint between $n$ and the next
energy. Let $\omega$ be the largest absolute error in
\eqref{eq:introtest} on $|v|\le b$ with $\kappa$ computed at $\eps\nu$.
Graphs with the uniform estimates exist at some sufficiently high
Sobolev order exactly when, for some finite
$C,\alpha\ge0$,
\[
 \nu\omega\le C(1+|q|)^\alpha
     \max_{j=-1,0,1}\big||i+jq|^2-\nu\big|
 \qquad(i,q\in\Z^m,\ q\ne0).
\]
Theorem~\ref{thm:quant} also gives bounds at a specified order.
In dimensions one and at least four they match at every cut.
In dimensions two and three even unit gaps can allow different
scales. For one system in two space dimensions with $\eps n\to0$,
the largest attainable order of $n$ is $\eps^{-4/7}$, while on square levels it
is $\eps^{-1/2}$ (Theorem~\ref{thm:arith}).

The constructed graphs track nearby solutions exponentially.
The flow from the graph converges to the reduced flow lifted
to the reaction branch on a fixed time interval. For values
and derivatives from $H^s$ to $H^{s-2}$ the error has order
$\eps+\nu^{-1}$ (Theorem~\ref{thm:dynamics}). This order can
be necessary even on retained modes.

For systems we first derive a matrix inequality on the full branch
(Theorem~\ref{thm:packets}). If the spectral group with smallest real part
at the equilibrium cutoff has dimension equal to the number of slow
components, its \emph{entire} spectrum must be constant along the branch
(Theorem~\ref{thm:phase}). Variation of an imaginary part alone can
obstruct the graphs. At a transverse real level Theorem~\ref{thm:vector}
gives a two-sided criterion even for nonsymmetric diffusion.
It allows arbitrarily many fields but requires an injective fast-to-slow
diffusion block, hence at least as many slow fields as fast fields.
For a noninjective block we still prove sufficiency if a constant
matrix satisfies the branch condition \eqref{eq:vector} and the
remaining hypotheses hold.

\subsection{Relation to earlier results}
Hummel and Kuehn \cite[\S5, Propositions~5.2--5.3]{HK} construct a
backward fixed point and its terminal graph using a splitting of the
slow space. Engel, Hummel and Kuehn \cite[Theorem~3.1]{EHK} compare
this construction to Galerkin reduction. For fast reactions Kuehn and
Sulzbach \cite[Theorem~3.1, \S3.1]{KS} prove local invariance,
regularity and convergence under a gap hypothesis. They ask about
existence and counterexamples beyond that condition
\cite[\S4, p.~34]{KS}. For equal diffusion a linear fast-reaction
system even has a graph over the whole slow field
\cite[(2.1), Theorem~3.3]{KLS}. Applications of splitting estimates
include Holling-type responses \cite[Theorem~4.6]{Sulz} and reduction
in thin domains \cite[Remark~4.11, Theorem~4.25]{Thin}.

Cross diffusion occurs already in singular limits. For instance,
Daus, Desvillettes and J\"ungel \cite[Theorem~3]{DDJ} prove
subsequential convergence of very weak solutions to a system with
a pointwise reaction constraint. For invariant manifolds,
Desvillettes et al.\ \cite[Theorems~2.1--2.2]{DKSTT} allow a
cross-diffusion term tending to zero, with a spectral gap and trajectory
comparison in the abstract theorem \cite[(S1), (G), (C)]{DKSTT}.
Here the slow flux contains a fixed nonzero multiple of $u$.
It yields the nonlinear principal part $\Delta(D_{22}v+D_{21}h(x,v))$
in the limiting equation. For two species in a fast reversible reaction
\cite[p.~125]{BH}, \cite[(1)]{EHO}, such a flux arises in the equation
for total concentration when the diffusivities differ. With unit
exchange factors and power laws the two exponents must agree for
graphs on fixed balls (Corollary~\ref{cor:powers}).

A different way to obtain spectral separation is to increase the
damping of high modes. Kuehn and Sulzbach
\cite[(8.2)--(8.3), Theorem~8.3]{Ren} construct a graph for this
renormalized equation and study finite-time comparison with the
original dynamics \cite[Theorem~4.5]{Ren}.

For fast reactions on the three-torus, \cite[(1.1), Theorems~A,D]{LuGap}
gives exact graphs and an equilibrium rate test with scalar diffusion
in each field. For multiple diffusion speeds,
\cite[(1.1), Theorems~A--B]{LuMulti} gives a criterion using balanced
cuts and finite matrices. In both settings the slow flux depends only
on the slow variables. The fixed cross-diffusion problem with a
constant linear singular reaction is treated in
\cite[(2.1), Theorems~A,B,H]{LuCross}, allowing more general
projections than the common cutoff considered here. In that case the
principal matrix on every profile is already the one at zero.
Equation \eqref{eq:intro} shows why the equilibrium test alone cannot
settle the nonlinear problem.

Spectral restrictions from equilibria are also used to disprove normal
hyperbolicity of inertial manifolds \cite[Lemmas~3.2--3.3,
Proposition~3.4]{Romanov}. For existence we use Fourier cutoffs on
the nonlinearity as in \cite[(5.1), Proposition~5.1]{KLSZ}.
The role of spatial averaging in our argument depends on the
geometry of triples (Sections~\ref{sec:change} and~\ref{sec:arith}). Oscillations have a
different role in the spatio-temporal averaging of
\cite[(1.1), Theorem~1.1, \S3]{KSZ}, where the imaginary diffusion
coefficient is constant. For nonlocal diffusion see
\cite[Theorem~3.6, Corollary~3.8]{YCM}, where Remark~3.7 refers
to Proposition~2.10 for the scalar time change.
Recent constructions of inertial manifolds include nodal coordinates
for a prepared second-order equation \cite[Theorem~2.1]{Kuk} and
low spectral coordinates for higher-order equations on the circle
and vorticity on the sphere \cite[Theorems~1.1--1.2]{IKX}.
Our question concerns a family of local graphs as the singular
reaction and the number of coordinates both grow.

\subsection{Ideas of the proofs}
For necessity we extend the comparison of the quotient flow and the
inverse tangent flow at equilibrium in \cite[\S12.4]{LuGap}.
Along a moving profile we test their joint action on a map of rank
one. A localized observation on the retained side of the cut and a
localized perturbation on the omitted side can sample independent
spatial points. Their common large decay cancels. At the endpoint
we also use a fast multiplier, as in \cite[\S12.2]{LuGap}, now on
nonconstant solutions. For imaginary parts we follow two oscillatory
waves whose frequencies move in opposite directions through the cut.
Localized oscillatory tests are familiar from the construction of
approximate eigenfunctions for semiclassical systems
\cite[Theorem~3.10 and its proof]{Dencker}. Here the two waves test
transversality at one terminal time, and their product estimates
the relative evolution over an interval.

For sufficiency we begin with the change of variable $w=u-\kappa v$.
Near the cut the $w$ component of the slow linear response vanishes to
first order in the distance to the cut, up to discretization errors.
This factor compensates for the long time integral of that response.
We expand the reaction in the part of $v$ supported on a
frequency annulus. The coefficient of the linear term in this
expansion is controlled on the branch by \eqref{eq:introtest}.
For the larger errors allowed by Theorem~\ref{thm:quant},
a further correction of $w$ and a change of time leave a
mean-zero coefficient in a specific direction determined by
diffusion. We absorb it into the phases of the annular waves
using the bound on triples. We take the integral in time
before summing Fourier coefficients. A separate estimate on
the differentiated histories gives bounded slopes in $H^s$,
allowing the return to the current Fourier coordinates.

\medskip\noindent\textbf{Organization.}
Section~\ref{sec:results} states the two-field theorems.
Section~\ref{sec:comparison} supplies common estimates on the original
and limiting solutions. Sections~\ref{sec:packets}--\ref{sec:necessity}
prove the matrix inequality and the two-field obstructions.
Sections~\ref{sec:modes}--\ref{sec:dynamics} construct the graphs and
prove tracking. Readers interested in the spectral obstruction for
systems can pass from Section~\ref{sec:packets} to
Section~\ref{sec:phase}. Section~\ref{sec:systems} proves the converse
for systems. Sections~\ref{sec:arith}--\ref{sec:apps} examine the roles
of the lattice and the reaction.

\medskip\noindent\textbf{Conventions and notation.}
We work on $\T^m=(\R/2\pi\Z)^m$, $m\ge1$, with normalized volume,
Fourier waves $e^{ik\cdot x}$, $\la k\ra=(1+|k|^2)^{1/2}$ and
$\|z\|_s^2=\sum_k\la k\ra^{2s}|\widehat z_k|^2$.
The fields are real. We complexify linear maps when testing spectra
and waves. Matrix norms are induced by the Euclidean norm unless indicated otherwise.
The identity matrix is denoted by $I$, with dimension determined by
the space. Constants in estimates may depend on the equation and
the Sobolev order. The notation $a\asymp b$ means inequalities in
both directions up to positive constant factors.
\section{Admissible cutoffs for two fields}\label{sec:results}

We keep every multiplicity at the last retained Laplace eigenvalue. Both the
position of this eigenvalue on the fast time scale and its distance from the
next eigenvalue will matter. We begin with the precise uniformity required of a
graph.

\subsection{Equations and graphs}
Write $A=-\Delta$ on $\T^m$. For the two-field results take real scalar
$u,v$ and consider
\begin{equation}\label{eq:pde}
 z_t=-D A z+\eps^{-1}e_1 f(x,z)+g(x,z),\qquad
 z=\bino uv,\qquad D=\mat{d_{11}}{d_{12}}c{d_{22}},\qquad e_1=\bino10 .
\end{equation}
Here $\eps>0$, $c\ne0$ and $D$ is real with $\tr D>0$ and $\det D>0$.
In particular we allow nonsymmetric diffusion. The $C^\infty$ functions
$f,g$ are defined on a neighborhood of $\T^m\times\{0\}$, vanish at $z=0$,
and have spatially constant first derivatives in $z$ there. Put
\begin{equation}\label{eq:hyp}
 \D_z f(x,0)=(-a_0,a_0 H),\quad a_0>0,\qquad
 S_0=d_{22}+cH>0,\qquad J=\D_z g(x,0).
\end{equation}
Thus $f(x,h(x,v),v)=0$ defines a smooth branch through zero with
$h_v(x,0)=H$. We write
\[
 a(x,v)=-f_u(x,h(x,v),v)
\]
and restrict to a neighborhood where $a>0$ and $d_{22}+ch_v>0$. Write
$Vz=v$. On the branch the limiting equation is
\begin{equation}\label{eq:limit}
 v_t^0=-A\big(d_{22}v^0+c h(x,v^0)\big)+Vg(x,h(x,v^0),v^0).
\end{equation}

Let $\cS_m=\{|k|^2:k\in\Z^m\}$. For $n\in\cS_m$ positive, denote the
next member by $n^+$ and set
\begin{equation}\label{eq:scale}
 \nu=\frac{n+n^+}2,\qquad
 \rho=\frac{n^+-n}{2\nu},\qquad \theta=\eps\nu,\qquad
 P=\mathbf1_{[0,n]}(A).
\end{equation}
In particular $1/(2\nu)\le\rho\le C/\sqrt\nu$, by considering the squares.
We take $\eps\to0$, $n\to\infty$, usually suppressing the sequence index.
The norm $\|\cdot\|_s$ is that of $H^s$, with the same weight on each field.
We use an integer $s\ge4m+16$ throughout. This leaves room for the
estimates on the derivatives of the graphs. All uniform assertions
for a given order allow the constants and the chart to depend on $s$.

\begin{definition}\label{def:graph}
In $X=H^s(\T^m;\R^2)$ a graph of radius $R$ is the image of a $C^1$ map
\[
 \Gamma:\{p\in PH^s:\|p\|_s<R\}\longrightarrow X,\qquad
 PV\Gamma(p)=p,\qquad \Gamma(0)=0.
\]
We require local forward invariance for \eqref{eq:pde}, while $p(t)=PVz(t)$
remains in the domain. Uniform slopes mean $\|\D\Gamma(p)\|\le C$ throughout
the charts. Along a graph solution let $E(t)=\im\D\Gamma(p(t))$.
The variational solution operator $U(t,r)$ induces a tangent map
$U_E(t,r):E(r)\to E(t)$ and a map $\ol U(t,r):X/E(r)\to X/E(t)$ on the
quotients with their distance norms. Uniform normal domination means
\begin{equation}\label{eq:dom}
 \|\ol U(t,r)\|\,\|U_E(t,r)^{-1}\|\le C e^{-\beta(t-r)}
 \qquad(t\ge r)
\end{equation}
on every such segment, with common $C<\infty$ and $\beta>0$.
\end{definition}

The tangent map is invertible because in the coordinates $p$ the equation is
the finite-dimensional $C^1$ equation
\begin{equation}\label{eq:chart}
 \dot p=PV[-DA\Gamma(p)+g(x,\Gamma(p))].
\end{equation}
Since $P$ retains only finitely many Fourier modes, the right hand
side is well defined even at the initial time.
Differentiating the graph solution in $p$ gives the tangent evolution.
In the necessity proofs away from the zero solution we use only the bound in
\eqref{eq:dom} with $\beta=0$.

\subsection{The limiting products}
On the Fourier mode of energy $j$, the principal part of the linearization
at zero has decay matrix $B(\eps j)/\eps$, where
\begin{equation}\label{eq:pencil}
 B(q)=qD+\mat{a_0}{-a_0 H}00,\qquad
 \det B(q)=q(a_0 S_0+q\det D).
\end{equation}
Its eigenvalues have positive real parts for $q>0$. We call $\Theta\ge0$
\emph{admissible at zero} if either $\Theta=0$ or $B(\Theta)$ has two
distinct real eigenvalues and the smaller one, $\lambda(\Theta)$, satisfies
$\lambda(\Theta)\le a_0$. We set $\lambda(0)=0$. At any admissible
$\Theta$, the simple eigenvalue continues smoothly to nearby $q$, and
we normalize its eigenvector as $(\kappa(q),1)^T$, which is possible for
$q>0$ since $c\ne0$, with $\kappa(0)=H$.
Direct substitution gives
\begin{equation}\label{eq:kappa}
 \begin{split}
 d(q)&=d_{22}+c\kappa(q),\qquad \lambda(q)=q d(q),\\
 a_0(H-\kappa(q))&=q L(\kappa(q)),\qquad
 L(k)=d_{12}+(d_{11}-d_{22})k-ck^2 .
 \end{split}
\end{equation}
For a given slow value $v$ the same eigenvector at the cut would require
$a(x,v)(h_v(x,v)-\kappa(q))=qL(\kappa(q))$. Define
\begin{equation}\label{eq:omega}
 \Omega_q(x,v)=a(x,v)(h_v(x,v)-\kappa(q))-a_0(H-\kappa(q)).
\end{equation}
An identity near zero in this variable always means for all $x$ and all
$|v|<r_0$ with one $r_0>0$.

\begin{mainthm}\label{thm:class}
Under \eqref{eq:pde}--\eqref{eq:hyp} the following are equivalent for
$\Theta\in[0,\infty]$.
\begin{enumerate}
\item Along some sequence with $\eps n\to\Theta$ there are graphs on a
fixed positive ball with uniform slopes and uniform normal domination.
\item The product $\Theta$ is finite and admissible at zero. Near zero,
\begin{equation}\label{eq:test}
 \Omega_\Theta(x,v)=0,\qquad
 \text{and if }\lambda(\Theta)=a_0,\quad a(x,v)=a_0.
\end{equation}
\item Such graphs exist for a choice of $n=n(\eps)$ for every sufficiently
small $\eps>0$ with $\eps n\to\Theta$.
\end{enumerate}
The graphs in \sml{3} can be chosen with relative exponent at least
$\eta(n^+-n)$ for some $\eta>0$ independent of $\eps$.

Moreover at an admissible endpoint $\lambda(\Theta)=a_0$,
on a \emph{prescribed} sequence with $\eps n\to\Theta$, the
necessary and sufficient conditions are \eqref{eq:test} and
\begin{equation}\label{eq:endgap}
 \liminf \Delta_f>0,\qquad
 \Delta_f=\frac{\lambda_f^\eps(0)-\lambda_s^\eps(\eps n)}{\eps},
\end{equation}
where $\lambda_f^\eps(0)$ is the larger eigenvalue of
$B(0)-\eps J$ and $\lambda_s^\eps(q)$ the smaller one of
$B(q)-\eps J$ near $\Theta$. The optimal order of the relative
exponent on these cuts is $\min(n^+-n,\Delta_f)$.
\end{mainthm}

In particular, $\Theta=0$ is possible precisely for $h(x,v)=Hv$ near zero.
If $h\ne Hv$ as a germ, it can admit at most one product. Indeed, $a$ must then vary,
so subtracting the two identities in \eqref{eq:test} gives equality of the
two values of $\kappa$. In \eqref{eq:kappa} the value $L(\kappa)$ cannot be zero,
since this would give $\kappa=H$ and $h_v=H$. This also proves that any
such product is strictly positive and strictly below the endpoint
$\lambda(\Theta)=a_0$.

\subsection{Spacing and size of the neighborhood}
We next prescribe the cut itself, with $\theta\to\Theta$ admissible
at zero and $\lambda(\Theta)<a_0$. Multiplication by an oscillation of
wave vector $q$ couples the wave $i$ to its neighbors $i-q,i+q$.
We measure how close the energies of all three can be to the cut.
For this question suppose $a,h$ and the reduced reaction
$Vg(x,h(x,v),v)$ are independent of $x$. For varying radii we
also assume $a,h$ real analytic near zero. This will serve to
compare the sizes of two functions when the ball shrinks.
Fix $b_0>0$ sufficiently small within their common domain.
For a prescribed sequence $0<b\le b_0$ put
\begin{equation}\label{eq:contrast}
 \omega=\max_{|v|\le b}|\Omega_\theta(v)|.
\end{equation}
We ask for graphs of radius $R b$ with $R>0$ independent of the
sequence index. In computing $\omega$ we can replace $b$ by any
fixed positive fraction of $b$, up to constant factors by
Lemma~\ref{lem:germs} and the discussion following it. For
merely smooth $a,h$ take $b$ fixed. In choosing $b_0$ require
that if either $a-a_0$ or $\Omega_\Theta$ vanishes as a germ, it
vanishes on $[-b_0,b_0]$.

\begin{definition}\label{def:triple}
For $i,q\in\Z^m$, $q\ne0$, and $\alpha\ge0$, put
\begin{equation}\label{eq:triple}
 \begin{aligned}
 B_\nu(i,q)&=\max_{j=-1,0,1}\big||i+jq|^2-\nu\big|,\qquad
 \mathfrak d_\alpha=\min_{\substack{i\in\Z^m\\0\ne q\in\Z^m}}\la q\ra^\alpha B_\nu(i,q),\\
 d_\perp&=1+\min_{\substack{k'\in\Z^{m-1}\\ |k'|^2\le n}}
                 \sqrt{\nu-|k'|^2}.
 \end{aligned}
\end{equation}
The first minimum allows $i=0$. For $m=1$ the only $k'$ is $0$.
\end{definition}

By taking first and second differences in $j$,
\begin{equation}\label{eq:tripleorder}
 B_\nu(i,q)\asymp\big||i|^2-\nu\big|+|i\cdot q|+|q|^2,\qquad
 \nu\rho\le\mathfrak d_\alpha\le C_\alpha d_\perp\le C'_\alpha\sqrt\nu .
\end{equation}
Indeed every energy is at least $\nu\rho$ from the cut. For the
upper bound use $q$ the first coordinate vector and
$i=(i_1,k')$ with $k'$ minimizing in \eqref{eq:triple} and $i_1$
the nearest integer to $\sqrt{\nu-|k'|^2}$. In particular the
minimization in \eqref{eq:triple} is finite after discarding terms
above this upper bound.

A loss of a fixed number of derivatives between sufficiency and
necessity will allow a characterization independent of Sobolev order.

\begin{mainthm}\label{thm:quant}
Suppose $\theta\to\Theta$ with $\Theta$ admissible at zero and
$\lambda(\Theta)<a_0$. Under the assumptions of this subsection put
$s_-=s-2m-12$.
\begin{enumerate}
\item If $\nu\omega=O(\mathfrak d_{s_-})$, graphs on balls of radius
$R b$ exist with uniform slopes and uniform normal domination, with
relative exponent at least $\eta(n^+-n)$ for some $\eta>0$.
\item If graphs on balls of radius $R b$ have uniform slopes and uniform
normal domination, then $\nu\omega=O(\mathfrak d_s)$.
\end{enumerate}
Consequently such graphs exist at some order $s\ge4m+16$ if and
only if
\begin{equation}\label{eq:anyorder}
 \nu\omega\le C\la q\ra^\alpha B_\nu(i,q)
 \quad(i\in\Z^m,\ 0\ne q\in\Z^m)
\end{equation}
for some finite $C,\alpha\ge0$ independent of the index. In that
case there are graphs at every sufficiently large fixed order.
\end{mainthm}

The last assertion follows from monotonicity in $\alpha$. The graphs
at different orders need not be selected consistently. At fixed $s$
the bounds match when $\mathfrak d_s=O(\mathfrak d_{s_-})$, in
particular when minimizing directions for $\mathfrak d_{s_-}$ stay
bounded. We leave open the fixed-order criterion when the ratio of
the two quantities is unbounded.

By \eqref{eq:tripleorder}, $\omega=O(\rho)$ always suffices and is
necessary whenever $d_\perp=O(n^+-n)$. This includes all cuts in
dimension one and in dimensions at least four, and $n=N^2$ in
dimensions two and three. For $m\ge4$ we use the three-square theorem
\cite[Theorem~4.9]{Pollack}. The positive integers omitted by three
squares are $4^a(8b'+7)$ with $a,b'\ge0$. In any three consecutive
integers at least one avoids residues $0,4,7$ modulo $8$. Hence
$n^+-n\le3$ and $d_\perp$ is bounded. At a square in dimensions two
and three, $n+1$ is represented. In general, subtracting the largest
square not exceeding the remainder $m-1$ times starting from $\nu$
gives $d_\perp=O(1+\nu^{1/2^m})$ for $m=2,3$. In fact the remaining
squared length is $O(1+\nu^{1/2^{m-1}})$ and the energy subtracted,
being represented, is at most $n$. Theorem~\ref{thm:arith} shows
that the planar upper order $\nu^{1/4}$ can be attained even with
$n^+-n=1$.

\subsection{Dynamics on and near the graphs}
Here are quantitative conclusions of the construction. We include the
change of initial data needed for tracking. Let $S_\eps$ denote the
semiflow of \eqref{eq:pde}, $S_0^{\rm red}$ that of \eqref{eq:limit} and
$\mathcal K v=(h(x,v),v)$. For graphs on shrinking balls the assertions
apply in the variables $z/b$, with reactions $f(x,bz)/b,g(x,bz)/b$ and
branch $h(x,bv)/b$. In these variables the radius in the following theorem
is fixed.

\begin{mainthm}\label{thm:dynamics}
The constructions in Theorems~\ref{thm:class} and~\ref{thm:quant} can be
made on a fixed ball of radius $R>0$ with the following properties. Put
\begin{equation}\label{eq:window}
 \rho_*=\rho\quad\text{if }\lambda(\Theta)<a_0,\qquad
 \rho_*=\min(\rho,\Delta_f/\nu)\quad\text{if }\lambda(\Theta)=a_0.
\end{equation}
All constants are uniform along the family.
\begin{enumerate}
\item There are $\sigma_\pm$ bounded above and away from zero with
$\sigma_+-\sigma_-\ge 2\eta\rho_*$ and a smooth positive function
$\Lambda$ of the slow field, with
$\Lambda=1+O(\mathfrak d_{s_-}/\nu)$, $s_-=s-2m-12$.
Write $\tau_z(t)=\nu\int_0^t\Lambda(v(s_1))\dd s_1$ along a
solution $z=(u,v)$. On each graph segment, with
$\Delta\tau=\tau_z(t)-\tau_z(r)$,
\begin{equation}\label{eq:separate}
 \|U_E(t,r)^{-1}\|\le C e^{\sigma_-\Delta\tau},\qquad
 \|\ol U(t,r)\|\le C e^{-\sigma_+\Delta\tau} .
\end{equation}
In Theorem~\ref{thm:class} or when $\omega=O(\rho)$ one can
take $\Lambda=1$.
\item If a solution $z(t)$ stays in a sufficiently small fixed $H^s$ ball
on $[0,T]$, allowing $T=\infty$, there is a graph trajectory $z_*(t)$ on the same interval
satisfying
\begin{equation}\label{eq:track}
 \|z(t)-z_*(t)\|_s\le C e^{-\sigma_+\tau_z(t)}
             \|z(0)-\Gamma(PVz(0))\|_s .
\end{equation}
The ball and the constant can be taken independent of $T$.
\item On a smaller fixed ball the fast defect $y=u-h(x,v)$ of
$(u,v)=\Gamma(p)$ satisfies
\begin{equation}\label{eq:fastC}
 \|y(p)\|_{s-2}\le C\eps\|p\|_s,\qquad
 \|\D y(p)\|_{H^s\to H^{s-2}}\le C\eps .
\end{equation}
For slow inputs $v$ in this ball define
$\mathcal R_t(v)=S_\eps(t)\Gamma(Pv)-\mathcal K S_0^{\rm red}(t)v$.
For some $T_0>0$, uniformly on $0\le t\le T_0$ and for $0\le\alpha\le1$,
\begin{equation}\label{eq:compare}
 \|\mathcal R_t(v)\|_{s-2\alpha}\le C(\eps+\nu^{-1})^\alpha\|v\|_s,\qquad
 \|\D\mathcal R_t(v)\|_{H^s\to H^{s-2\alpha}}
       \le C(\eps+\nu^{-1})^\alpha .
\end{equation}
\end{enumerate}
\end{mainthm}

The orders of spatial differentiation in \eqref{eq:compare} allow the slow
input to contain frequencies at and above the cut. Section~\ref{sec:apps}
also considers the error on retained directions alone.
\section{Uniform estimates for the original equations}\label{sec:comparison}

To test a graph along a nonconstant profile, we need to determine the
coefficients of the linearized PDE after its initial layer. We prove the
needed approximation without any graph hypothesis. The argument also
applies to several fields.

\subsection{Fourier estimates with time norms}
For a sequence $w_k>0$ and $1\le p\le\infty$ write $\ell^p(w)$ for the
norm $\|(w_k a_k)_k\|_{\ell^p}$. If $B$ is such a sequence norm and $I$ is
a time interval, put
\begin{equation}\label{eq:time}
 S_B(z)=\big\|(\sup_I|\widehat z_k|)_k\big\|_B,\qquad
 I_B(z)=\big\|(\textstyle\int_I|\widehat z_k|)_k\big\|_B .
\end{equation}
For the time supremum we may use the essential supremum. A subscript $j$
alone means $\ell^2(\la k\ra^j)$, so that $S_j$ dominates the supremum of
the $H^j$ norm. Write $X_j=\ell^\infty(\la k\ra^j)$. We also use weights
\begin{equation}\label{eq:cap}
 w_k=\la k\ra^j(1+|k|/M)^{-l},\qquad M\ge1,\quad 0\le l\le j.
\end{equation}
Their ratios $w_k/w_i$ are bounded by
$C_j(1+|k-i|/\la i\ra)^j$ uniformly in $M$.

Here and below bounds on a family of smooth functions refer to uniform bounds
of each needed finite order on a fixed compact neighborhood.
For $B=\ell^p(w)$ with the polynomial or capped weights in
\eqref{eq:cap} we frequently use
\begin{equation}\label{eq:tame}
 I_B(uv)\le C\big[I_B(u)S_{\ell^1}(v)+S_{\ell^1}(u) I_B(v)\big].
\end{equation}
Indeed $w_{k+i}\le C(w_k+w_i)$, and on the factor to which we give the
weight we take the time integral. Either time integral on the right can
instead be given to the other factor, keeping the sequence weights in place.
For $S_B$ use two suprema. If an exponential weight is used on the left,
it goes on one of the factors in each term.

We give the composition estimate since time integration in
\eqref{eq:time} precedes the spatial norm. For a function $F(x,z)$ we
abbreviate $F(x,z(x))$ to $F(z)$ when there is no ambiguity.

\begin{lemma}\label{lem:comp}
Suppose $F$ is smooth, $F(x,0)=0$, and $\sup_I\|z\|_{X_{j_0}}\le R$
for some $j_0>2m+1$ and sufficiently small $R$. For
$B=\ell^p(w)$ with any fixed exponents in \eqref{eq:cap},
$N_B=S_B$ or $I_B$, and any nonnegative time weight $\gamma$,
\[
 N_B(\gamma F(z))\le C N_B(\gamma z).
\]
If $\D_zF(x,0)=0$ the constant can be taken to be $CR$. The same estimates
hold for several arguments, with the sum on the right.
\end{lemma}

\begin{proof}
We decompose $z$ into the dyadic shells $2^i\le\la k\ra<2^{i+1}$ for
$i\ge0$, writing $z_i$ for the $i$th shell and $Z_i$ for the partial sum
up to shell $i$, with $Z_{-1}=0$. Telescoping gives
$F(z)=\sum_i M_i z_i$ with
\[
 M_i=\int_0^1\D_z F(x,Z_{i-1}+t z_i)\dd t .
\]
Derivatives of the inputs of order at most $m+1$ are bounded by $CR$ in
supremum norm. At order $m+1+L$ they are bounded by $C_L R\,2^{iL}$.
The product rule thus gives, for all integers $L\ge0$,
\[
 |\widehat M_i(q)|\le C_L\la q\ra^{-m-1}
                            (1+|q|/2^i)^{-L}.
\]
The sum of the excess orders above $m+1$ in any term is at most $L$.
If $\D_z F(x,0)=0$, all its $x$ derivatives vanish there as well.
In terms with no differentiated input we thus gain a factor $R$
by the mean value theorem in $z$. Every other term already has this
factor.
For $L$ larger than the exponent of the numerator in \eqref{eq:cap}, the
weight ratio is absorbed and the weighted coefficients are bounded by a
convolution with $C\la q\ra^{-m-1}$. The shells of the input are disjoint.
Multiplying by $\gamma$ and taking the indicated time norm, we obtain
the result by the $\ell^1$ convolution inequality.
\end{proof}

\subsection{Several fast and slow components}
For this section and Section~\ref{sec:packets} take $u\in\R^p$ and
$v\in\R^q$ pointwise. Denote fast injection by $E_f$, and keep $V$ for slow
projection. We assume
\begin{equation}\label{eq:many}
 z_t=-DAz+\eps^{-1}E_f f(x,z)+g(x,z),\qquad R_0=E_f\D_z f(x,0).
\end{equation}
The reactions are smooth and vanish at zero, $R_0$ is constant, and $D$ is
a constant real matrix. We call a matrix positive stable if all its
eigenvalues have strictly positive real parts. Require positive stability of
\begin{equation}\label{eq:stability}
 D,\quad -f_u(x,0),\quad S_0=VD\bino HI,\quad
 rD-R_0\ \ (r>0),\qquad H=-f_u(x,0)^{-1} f_v(x,0).
\end{equation}
Here $\bino HI$ denotes the block column with entries $H,I$.
Write $h$ for the implicit branch and $\mathcal K v=(h(x,v),v)$ as before.
The reduced equation is $v_t^0=-A VD\mathcal K v^0+Vg(x,\mathcal K v^0)$.
For two fields \eqref{eq:stability} follows from
\eqref{eq:hyp} and \eqref{eq:pencil}.

The following estimates separate the fast response to a source from the
ordinary parabolic smoothing. Constants denoted by $C,c_*>0$ may change
between estimates.

\begin{lemma}\label{lem:matrix}
Let $M_r=rD-R_0$ and assume \eqref{eq:stability}. For $r,\tau\ge0$,
\begin{align}
 \|e^{-M_r\tau}\|&\le C e^{-c_* r\tau},\label{eq:mat1}\\
 \|e^{-M_r\tau} E_f\|&\le C\big(e^{-c_*(1+r)\tau}
                           +\min(r,1)e^{-c_*r\tau}\big).\label{eq:mat2}
\end{align}
\end{lemma}

\begin{proof}
At $r=0$ the zero space is $\im\bino HI$ and the complementary invariant
space is $\im E_f$. For small $r$ take the spectral projection onto the
group near zero by integrating $(\zeta I-M_r)^{-1}/(2\pi i)$ on a small
circle. This projection is analytic by the resolvent series. In coordinates
given by $V$ its range has frame $\bino HI+O(r)$ with bottom block $I$.
The matrix on it is $r(S_0+O(r))$, and the projection applied to $E_f$ is
$O(r)$. The complementary matrices remain positive stable. A compact family
of positive stable matrices has a common exponential bound, by a resolvent
contour enclosing the spectra in a right half-plane separated from zero.
For small $r>0$ we apply this bound to the slow matrix divided by $r$
and to the unscaled fast matrix. On compact intervals away from zero we
use $M_r$, and for large $r$ we use $M_r/r$. This proves
\eqref{eq:mat1}--\eqref{eq:mat2}.
\end{proof}

\subsection{Initial layers and smoothing}
We use $S_j$ and $I_j$ on $[0,T_0]$ unless otherwise indicated. For short
physical times the following estimates hold for initial data with no
preparation along the fast direction.

\begin{prop}\label{prop:compare}
Assume \eqref{eq:many}--\eqref{eq:stability} and $s\ge4m+16$ an integer.
For some $T_0>0$, all sufficiently small data in $H^s$ and $0<\eps\le1$,
there are unique mild solutions $z,v^0$ on $[0,T_0]$, continuously
differentiable in their initial data. Write
$M=\|z(0)\|_s+\|v^0(0)\|_s$. Then
\begin{align}
 S_s(z)+S_s(v^0)+I_s(Az)+I_s(Av^0)&\le CM,\label{eq:SM}\\
 S_{s-2}(v-v^0)&\le C\big(\|v(0)-v^0(0)\|_{s-2}+\eps M\big).\label{eq:v0}
\end{align}
The defect $y=u-h(x,v)$ has a decomposition $y=y_i+y_f$ with
\begin{equation}\label{eq:y}
 S_s(e^{c_*t/\eps}y_i)\le C\|y(0)\|_s,\qquad
 S_{s-2}(y_f)\le C\eps M,\qquad I_s(y)\le C\eps M .
\end{equation}
Also $S_{s-2}(e^{c_*t/\eps}y_i)\le C\|y(0)\|_{s-2}$.
For any fixed finite number of extra spatial derivatives and $t_0>0$,
on $[t_0,T_0]$ the same bounds for $v-v^0$ in \eqref{eq:v0}
hold in those higher orders with constants depending on $t_0$ and
the order. For the indicated $j\ge0$,
\begin{equation}\label{eq:high}
 S_{s+j}(z,v^0)\le C_j t_0^{-j/2}M,\qquad
 S_{s+j}(y)\le C_j\eps t_0^{-1-j/2}M .
\end{equation}
One may decrease the initial ball and $T_0$ for the chosen finite
list of orders, independently of $t_0$.

For a first variation \eqref{eq:SM} holds with the corresponding initial
variation norm $M_1$. For \eqref{eq:v0} the bound becomes
\[
 C\big(\|\delta v(0)-\delta v^0(0)\|_{s-2}
       +(\eps+\|v(0)-v^0(0)\|_{s-2})M_1\big).
\]
In addition,
\begin{equation}\label{eq:vary}
 S_{s-2}(\delta y)\le C\big(\|\delta y(0)\|_{s-2}
                  +(\|y(0)\|_{s-2}+\eps)M_1\big),
 \qquad M_1=\|\delta z(0)\|_s+\|\delta v^0(0)\|_s .
\end{equation}
All statements are uniform over bounded smooth families satisfying the
matrix assumptions with the same matrices.
\end{prop}

\begin{proof}
We first prove the uniform bounds, then estimate the defect and compare the
slow fields.

\smallskip\noindent\textbf{Step 1. Solutions.}
At energy $j=|k|^2$ the kernel for the linearized principal equation is
$U_j(t)=\exp(-M_{\eps j}t/\eps)$. By Lemma~\ref{lem:matrix},
\begin{equation}\label{eq:Lone}
 \sup_{j\ge0}\int_0^\infty
 \big(j\|U_j(t)\|+\eps^{-1}\|U_j(t) E_f\|\big)\dd t\le C.
\end{equation}
In the mild equation for $z$, the nonlinear part of $f$ is quadratic at
zero. On an $S_s$ ball of radius $r$ it has Lipschitz constant $Cr$, by
Lemma~\ref{lem:comp} and \eqref{eq:tame} applied to the mean derivative.
The contribution of $g$ has Lipschitz constant $CT_0$. Thus the mild
equation is a contraction on this ball for $r,T_0$ small, with initial data
in a suitably smaller ball. For $v^0$ the linear kernel is $e^{-j S_0t}$
and the term with $A$ on the right after linearization has a quadratic
argument. Its kernel $j e^{-j S_0t}$ also has a uniform integral. The
same construction works. The maps preserve continuity into $H^s$ by
coefficientwise continuity and the summable squared majorant. The derivative
of each nonlinear substitution follows by the same product estimates on the
Taylor remainder. Differentiating the contractions gives the first variation
bounds in $S_s$. For fixed $\eps$, local uniqueness for the full equation
in $C([0,T_0],H^s)$ follows also by integration against its bounded semigroup.
For the reduced equation uniqueness among small continuous $H^s$ solutions
follows by the contraction estimate in $S_{s-m-1}$, finite for such solutions.

\smallskip\noindent\textbf{Step 2. Integrated derivatives.}
For fixed $\eps$ the integral $I_s(Az)$ is finite by \eqref{eq:Lone}
applied to the data and to the time integrals of the right hand side. This
bound at first depends on $\eps$. Set
\[
 F(z)=\int_0^1 f_u(x,h(x,v)+t y,v)\dd t,\qquad F_0=f_u(x,0).
\]
The equation for $y$ is
\begin{equation}\label{eq:fastode}
 y_t=\eps^{-1}F(z)y+R(z),\qquad
 R(z)=(I,-h_v(x,v))[-D A z+g(x,z)] .
\end{equation}
It holds in $H^{s-2}$ by the mild equations, or by differentiating each
Fourier coefficient and applying the chain rule. We have
$I_s(R)\le C(I_s(Az)+M)$ by \eqref{eq:tame}.
Convolution against $e^{tF_0/\eps}$ and absorption of the small multiplier
$F(z)-F_0$ in $I_s$ give
\[
 I_s(y)\le C\eps(M+I_s(Az)).
\]
For the slow equation write
\begin{equation}\label{eq:slowcompare}
 v_t+S_0 A v=-A VD E_f\big(h(x,v)-Hv+y\big)+Vg(x,z).
\end{equation}
To close the integrated derivative estimate, apply \eqref{eq:Lone} to
the full equation with its nonlinear singular source written as
\begin{equation}\label{eq:fastsplit}
 f(z)-\D_z f(x,0)z=(F(z)-F_0)y-F_0(h(x,v)-Hv).
\end{equation}
For the first term use the $L^1$ bound for $j U_j$ and the estimate on
$I_s(y)$. For the second move $A$ onto its argument and use the bound for
$\eps^{-1}U_j E_f$. In fact,
\[
 I_s(A(h(x,v)-Hv))
 \le C r\big(I_s(Av)+M\big)
\]
by Lemma~\ref{lem:comp} in order $s+2$, since
$I_{s+2}(v)\le I_s(Av)+T_0 S_s(v)$.
Consequently $I_s(Az)\le CM+Cr I_s(Az)$, proving the required bound.
For $v^0$ the same estimate follows directly from its quadratic flux. To
justify finiteness there, use the Picard iterates with the bound just
proved for the flux at the preceding iterate, then pass to the limit
coefficientwise.

\smallskip\noindent\textbf{Step 3. The slow field.}
Let $y_i$ solve the homogeneous part of \eqref{eq:fastode} with $y_i(0)=y(0)$,
and put $y_f=y-y_i$. Convolving again with $e^{tF_0/\eps}$ in the weighted
supremum norm gives the bounds for $y_i$ in \eqref{eq:y} in both orders.
Since $S_{s-2}(R)\le CM$, the same argument with unweighted time norm gives
the bound for $y_f$. We now subtract the reduced equation from
\eqref{eq:slowcompare}. For $y_i$ we place the two derivatives on
$y_i$ and use $I_s(y_i)\le C\eps M$. For $y_f$ we use the integrable
kernel $j e^{-j S_0t}$. The flux difference apart from $y$ has
Lipschitz constant $Cr$ in $S_{s-2}$. The remaining source has integral
at most $C(T_0 S_{s-2}(v-v^0)+I_{s-2}(y))$. Taking $r$ and $T_0$
small, we can absorb both terms involving $S_{s-2}(v-v^0)$ and
obtain \eqref{eq:v0}.

\smallskip\noindent\textbf{Step 4. Positive times.}
We establish the smoothing bounds directly from the mild equations.
Each of the kernels $K_j= j U_j,\eps^{-1} U_j E_f,j e^{-j S_0t}$
has integral bounded uniformly and satisfies
\[
 \int_{t/2}^{t}\|K_j(u)\|\dd u\le C e^{-c_*jt}\qquad(t>0).
\]
The kernels without $j$ for ordinary sources have the analogous bound on
$[0,T_0]$. We induct on the integer $l\ge1$ to bound
$S_{s+2l}(t^l z)+S_{s+2l}(t^l v^0)\le C_l M$.
On the part of the integral with source time $u\le t/2$, the factor
$t^l\la k\ra^{2l}e^{-c_*jt}$ is bounded. On $u\ge t/2$ use
$t^l\le 2^l u^l$, Lemma~\ref{lem:comp} and absorption, shrinking $r,T_0$
for this finite list if needed. The same estimates on successive iterates
justify the higher norms before passage to the limit.
Intermediate orders follow by interpolation. For $y$ start
\eqref{eq:fastode} at $t_0/2$, using two further orders for $z$.
On $[t_0/2,T_0]$,
\[
 S_{s-2}(y)\le C\eps M/t_0,\quad S_{s+j}(R)\le C_j t_0^{-1-j/2}M,
 \quad S_{s+j}(F-F_0)\le C_j t_0^{-j/2}M
\]
by Step 3 and the bounds just proved. Split the convolution against
$e^{tF_0/\eps}$ into a homogeneous part from $y(t_0/2)$ and a
part from $R$. In the integral with $(F-F_0)y/\eps$, assign the
spatial weight to $y$ for offsets of $y$ at least as large as those
of $F-F_0$, and to $F-F_0$ otherwise. The latter part has weighted
source bound $C_j t_0^{-1-j/2} M^2$ using $S_{\ell^1}(y)$.
The former defines a linear integral operator on $y$ of norm at
most $C_j r$ in $S_{s+j}$, also with time weight
$e^{c_*(t-t_0/2)/\eps}$ for small $c_*$. Inverting the identity minus
this operator, with the exponential time weight for the initial term and
no weight for the sources, gives on $[t_0,T_0]$
\[
 S_{s+j}(y)\le C_j M(t_0^{-j/2}e^{-c_* t_0/(2\eps)}
                         +\eps t_0^{-1-j/2}),
\]
which proves \eqref{eq:high}.

For the difference $v-v^0$, we restart on
$[t_0/2,T_0]$ with its bound in $S_{s-2}$. The flux difference is a
matrix times $v-v^0$, with matrix small in the low order and bounded in
every required higher order. In the same split integral estimate use
\eqref{eq:tame}, putting the time power on the difference. The term
with the high order on the coefficient is bounded by the low-order
difference times its high-order bound. The source from $y$ already has
order $\eps M$ there. This proves the asserted smoothing of
\eqref{eq:v0}.

\smallskip\noindent\textbf{Step 5. First variations.}
In the differentiated \eqref{eq:fastode} the new terms are
$\eps^{-1}(\D F(z)\delta z)y$ and $\delta R$. The former has $I_s$ norm
at most $C M M_1$ by \eqref{eq:y}. Also
$I_s(\delta R)\le C(I_s(A\delta z)+M_1)$.
Using the differentiated \eqref{eq:fastsplit} as in Step 2 gives
$I_s(\delta y)\le C\eps M_1$ and $I_s(A\delta z)\le C M_1$.
Indeed the flux derivative in $I_{s+2}$ is bounded by
$Cr I_{s+2}(\delta v)+C I_{s+2}(v)S_s(\delta v)$.
The analogous calculation applies to $v^0$. In the differentiated homogeneous
equation for $y_i$ use a smaller exponential weight to get, for $j=s,s-2$,
\[
 S_j(e^{c_*t/\eps}\delta y_i)
   \le C(\|\delta y(0)\|_j+M_1\|y(0)\|_j).
\]
For $\delta y_f$ the new source before division by $\eps$ contains $y_f$,
of order $\eps M$ in $S_{s-2}$. This gives \eqref{eq:vary}.
Finally, the coefficients in the slow difference equation acquire variations
bounded by $C M_1$ in $S_{s-2}$. In \eqref{eq:v0} this gives the additional
term $C M_1\|v(0)-v^0(0)\|_{s-2}$ when the two initial slow fields differ.
\end{proof}
\section{A necessary matrix inequality for several fields}\label{sec:packets}

Two localized waves can sample different parts of the same solution.
An omitted wave tests the quotient norm. To test inverse motion on the
graph, we observe a retained wave at the final time. Combining the tests
before estimating either evolution will also allow us to resolve very small
differences of rates in Section~\ref{sec:necessity}.

\subsection{The condition on a profile}
We consider \eqref{eq:many}--\eqref{eq:stability} with $p$ fast and $q$
slow components. In Definition~\ref{def:graph} take
$X=H^s(\T^m;\R^{p+q})$ with $P$ acting on every slow component. For a slow value $\xi$ put
\[
 R(x,\xi)=E_f\D_z f(x,h(x,\xi),\xi),\qquad
 S(x,\xi)=VD\bino{h_v(x,\xi)}I .
\]
For finite $\Theta\ge0$ and squared frequency relative to the cut $r\ge0$,
define
\begin{equation}\label{eq:pointmatrix}
 \mathsf B(x,\xi;r)=
 \begin{cases}
 rD-\Theta^{-1}R(x,\xi),&\Theta>0,\\
 r S(x,\xi),&\Theta=0 .
 \end{cases}
 \qquad V_\Theta=\begin{cases}V,&\Theta>0,\\ I_q,&\Theta=0.\end{cases}
\end{equation}
For a matrix $B$ write $m(B)=\min\{\Rea\lambda:\lambda\in\spec B\}$.
All norms of matrices in this section are Euclidean.

\begin{mainthm}\label{thm:packets}
Let $\theta\to\Theta<\infty$. Assume there are graphs on a fixed ball
with uniform slopes and \eqref{eq:dom} with $\beta=0$.
For every sufficiently small smooth slow profile $\psi$ in $H^s$,
$x,y\in\T^m$ and $0<r_-\le1\le r_+<\infty$, put
\[
 B_-=\mathsf B(x,\psi(x);r_-),\qquad
 B_+=\mathsf B(y,\psi(y);r_+).
\]
There is a matrix $K$ with $V_\Theta K=I_q$ such that
\begin{equation}\label{eq:matrixtest}
 \|e^{-B_+T}\|\,\|e^{B_-T}K\|\le C\qquad (T\ge0).
\end{equation}
If $\Theta>0$, the same $K$ satisfies, for every smooth fast field $a_*$,
\begin{equation}\label{eq:multtest}
 \big\|\exp\big(T f_u(\cdot,h(\cdot,\psi),\psi)/\Theta\big)a_*\big\|_s\,
                 \|e^{B_-T}K\|\le C\|a_*\|_s\qquad(T\ge0).
\end{equation}
The constant can be taken uniform in all the tests for the given
system and graph bounds. In particular, for some $r_0>0$,
$m(\mathsf B(x,\xi;1))$ is independent of $x$ and $|\xi|<r_0$.
All eigenvalues at that real part are semisimple, and $V_\Theta$ maps
the sum of their eigenspaces onto the slow space. At $\Theta=0$ all
eigenvalues of $S(x,\xi)$ have that same real part.
\end{mainthm}

Here and below a real invariant sum may be tested in the complexification.
At $\Theta=0$, for instance, \eqref{eq:matrixtest} at equal points and
radii one bounds the condition numbers of the exponentials of $S$. It
therefore tests the eigenvectors as well as the real parts.

\subsection{Evolution of a map from tangent to quotient}
We extend the comparison at zero in \cite[\S12.4]{LuGap}
to a moving solution. The variation of constants formula here avoids
differentiating the tangent bundle. Let $\mathcal L(t)$ denote the generator
of the variation in the time variable in use. Denote the quotient map at
time $t$ by $Q(t)$. For a differentiable family $W(t)$ of finite-rank maps
with smooth range and smooth coefficient functionals set
\[
 \mathcal R=W'-\mathcal L W+W\mathcal L .
\]
The last composition is interpreted by moving the derivatives onto the
functionals. On a positive-time graph segment $[s_1,s_2]$,
\begin{equation}\label{eq:transfer}
 \|Q(s_2)W(s_2)|_{E(s_2)}\|
 \le C\left(\|Q(s_1)W(s_1)|_{E(s_1)}\|
              +\int_{s_1}^{s_2}\|\mathcal R(t)\|\dd t\right).
\end{equation}
Indeed, for a tangent solution $\zeta(t)$ the vector $W(t)\zeta(t)$
satisfies the variational equation with source $\mathcal R(t)\zeta(t)$.
We take the quotient of its integral formula and write
$\zeta(t)=U_E(s_2,t)^{-1}\zeta(s_2)$. Applying \eqref{eq:dom} to the
forward quotient map and the inverse tangent map gives
\eqref{eq:transfer}. This proof
also applies with finite spatial regularity sufficient for the displayed
compositions, by the same integral identity. We have used only forward
evolution of the original PDE.

Write $J_E(t)$ for the lift $\D\Gamma(PVz(t))$. If $PVz_*=0$, then
\begin{equation}\label{eq:vertical}
 \|Q(t)z_*\|\ge (1+\|J_E(t)\|)^{-1}\|z_*\|.
\end{equation}
This follows by applying $I-J_E(t)PV$ to any representative of the coset.

\subsection{Packet tests}
All estimates for a fixed packet are taken before shrinking its spatial
support. For a smooth amplitude $b$ and a smooth row $l$ let
\begin{equation}\label{eq:pack}
 \mathcal I_k b=\la k\ra^{-s}e^{ik\cdot x}b(x),\qquad
 \mathcal O_k(l)z=\la k\ra^s\int_{\T^m}e^{-ik\cdot x}l(x) z(x)\dd x ,
\end{equation}
where integration uses normalized volume. For $|k|\to\infty$ their
$H^s$ and dual norms tend to $\|b\|_{L^2}$ and $\|l\|_{L^2}$, respectively.
Indeed, in the squared norms the ratios of the shifted Fourier weights
tend to one for each fixed offset $i$ and are bounded by
$C_s\la i\ra^{2s}$. This proves both limits for $H^s$ amplitudes, also
for convergent families in that space. For several columns or rows we
apply the same fact to linear combinations. If every fixed finite set of
offsets eventually lies inside (respectively outside) the cut, projecting
to the other side gives norm $o(1)$.

\begin{proof}[Proof of Theorem~\ref{thm:packets}]
We first place the packets on a solution, then test the finite matrix
evolutions, and finally draw the spectral consequences.

\smallskip\noindent\textbf{Step 1. The base trajectory.}
Take initial data $\Gamma(P\psi)$. By the slope bound and
Proposition~\ref{prop:compare} the solution stays strictly in the chart on
a common short interval for $\|\psi\|_s$ small. The initial slow error in
$H^{s-2}$ is $O(\nu^{-1})$, because only omitted modes occur.
At any fixed positive time $t_0$ in this interval, the solution tends to
$\mathcal K v^0(t_0)$ in $H^{s+2}$, where $v^0(0)=\psi$. This holds
uniformly on intervals of length $T/\nu$ ending at $t_0$ for each fixed
$T$. We use that $y=O(\eps)$ in $H^{s+2}$ there. With two more orders in
Proposition~\ref{prop:compare}, $v_t$ and $z_t$ are bounded in $H^{s+2}$
on compact positive-time intervals. In taking $t_0\downarrow0$ one has
$v^0(t_0)\to\psi$ in $H^s$.

\smallskip\noindent\textbf{Step 2. Frozen matrices.}
We use the time variable $\tau=\nu(t-t_0)+T$, $0\le\tau\le T$, and
choose lattice carriers $k_\pm$ with $|k_\pm|^2/\nu\to r_\pm$ such that
every fixed offset eventually lies on the indicated side. Rounding along
a coordinate axis works, first shifting the length by $\pm\nu^{1/4}$ at
$r_\pm=1$. Choosing smooth real $L^2$-unit functions
$\varphi_-,\varphi_+$ supported near $x,y$, respectively, we construct
an injection $I_+$ of outgoing amplitudes and an observation $O_-$ of
the incoming amplitudes such that
\begin{equation}\label{eq:residual}
 I_+'-\mathcal L I_+-I_+ B_+=o(1),\qquad
 O_-'+O_-\mathcal L+B_-O_-=o(1).
\end{equation}
Here $\mathcal L=\nu^{-1}[-DA+\eps^{-1}E_f\D_z f(x,z)+\D_z g(x,z)]$.
The error tends to zero in operator norm, first as the sequence tends to
its limit, then as $t_0\downarrow0$, then as the supports shrink. More
precisely these are iterated upper limits of the norms.

For $\Theta>0$ take $I_+ b=\mathcal I_{k_+}(\varphi_+ b)$ and
$O_-=\mathcal O_{k_-}(\varphi_- I)$. Moving $A$ past a carrier contributes
its squared frequency and an error bounded in the packet norms by
$C(1+|k_\pm|)$ before division by $\nu$. The remaining error in
\eqref{eq:residual} is bounded in the limit by the oscillation of the
matrix coefficients on the two supports, by \eqref{eq:pack}. The signs in
\eqref{eq:residual} correspond to a forward equation with generator
$-\mathsf B$.

For $\Theta=0$ the fast reaction cannot be frozen with an unscaled
coefficient error. Put $R_t=E_f\D_z f(x,z(t))$. At each point use the
slow spectral group of $-R_t+\theta r D$, with $r=|k_\pm|^2/\nu$.
Write $K_r$ for the frame obtained by normalizing its bottom block to
$I_q$ and $L_r$ for the left inverse vanishing on the other group.
The same contour argument as in Lemma~\ref{lem:matrix} gives
\begin{align*}
 (-R_t+\theta rD)K_r&=\theta K_r B_r,
 & L_r(-R_t+\theta rD)&=\theta B_r L_r,\\
 B_r&=rVDK_r,
 &K_r&=\bino{-f_u^{-1} f_v}I+O(\theta),\qquad L_r=V+O(\theta).
\end{align*}
In these expressions the derivatives are evaluated at the actual solution.
The formulas follow from $V R_t=0$ and invariance of the groups. They
hold in $H^{s+2}$ with uniformly bounded physical time derivatives in
$H^s$ away from time zero, by Step 1 and smooth dependence of the matrices.
We then set $I_+ b=\mathcal I_{k_+}(\varphi_+ K_{r_+^{\,n}} b)$ and
$O_-=\mathcal O_{k_-}(\varphi_- L_{r_-^{\,n}})$, where
$r_\pm^{\,n}=|k_\pm|^2/\nu$. The two exact matrix identities cancel the
terms divided by $\theta$. This proves \eqref{eq:residual} with the
matrices in \eqref{eq:pointmatrix} also at $\Theta=0$.

\smallskip\noindent\textbf{Step 3. Simultaneous comparison.}
For a constant matrix $C_0$ use
\[
 W(\tau)=I_+(\tau)e^{-B_+\tau} C_0 e^{B_-\tau} O_-(\tau).
\]
By \eqref{eq:residual} its residual in \eqref{eq:transfer} tends to zero
for fixed $T$. The injection has asymptotically vanishing $PV$ projection
and norm bounded below on amplitudes by $1-o(1)$, by its slow block at
$\Theta=0$ and by \eqref{eq:pack} otherwise. Thus \eqref{eq:vertical}
gives a common lower bound after quotienting. At the terminal time apply
the resulting map to
\[
 J_E(t_0)P\mathcal I_{k_-}(\varphi_- b),\qquad b\in\C^q.
\]
The matrix $K$ obtained as a subsequential limit of
$O_-(T)J_E(t_0)P\mathcal I_{k_-}(\varphi_- I_q)$ satisfies $V_\Theta K=I_q$.
Indeed $PVJ_E$ is the identity, and the omitted tail of the incoming
observation tends to zero. The matrices in this limit are bounded and
independent of $T$ and $C_0$. Taking successive subsequences in the three
limits, \eqref{eq:transfer} gives
\[
 \|e^{-B_+T}C_0 e^{B_-T}K\|\le C\|C_0\|.
\]
Taking the supremum over rank-one $C_0$ of norm one proves
\eqref{eq:matrixtest}. Since the decay matrices are real, the same
inequalities hold for the real part of $K$, still a right inverse.
The same limits work for every fixed $T$ since only the terminal
matrix has been extracted.

For \eqref{eq:multtest} use a low fast test as in \cite[\S12.2]{LuGap}.
Replace the entire outgoing factor
$I_+ e^{-B_+\tau}$ by the column
\[
 E_f\exp\big(\tau f_u(\cdot,h(\cdot,\psi),\psi)/\Theta\big)a_* .
\]
Its $PV$ projection is zero. Its residual tends to zero by Step 1 and
the factor $1/\nu$ on the diffusion. For this smooth column no carrier
limit is needed. This proves \eqref{eq:multtest}.

\smallskip\noindent\textbf{Step 4. Consequences.}
For $r_-=r_+=1$, \eqref{eq:matrixtest} gives $m(B_-)\le m(B_+)$,
since the range of $K$ is nonzero. Interchanging the points gives
equality. At the same point the range of $K$ must lie in the ordinary
eigenspaces at the minimal real part. This follows by putting $B_-$ in
Jordan form and using $\|e^{-B_+T}\|\ge e^{-m(B_+)T}$. On this range
$\|e^{B_-T}K\|\ge c_K e^{m(B_-)T}$ with $c_K>0$. A Jordan block of
length greater than one at that real part in $B_+$ would contradict
\eqref{eq:matrixtest}. The projection assertion follows from
$V_\Theta K=I_q$. Finally, take a translate of a fixed smooth bump with
value $\xi$ at its center and zero outside a small ball. For all small
$|\xi|$ its norm meets the same bound, and it compares the center with a
point at the zero state. This proves the common rate on a full neighborhood.
\end{proof}
\section{Why the rates must agree}\label{sec:necessity}

In two fields the slow row of the matrix fixes the fast component of a
normalized eigenvector as soon as the decay rate is known. We can thus
deduce an identity for the reaction from Theorem~\ref{thm:packets}.
For a quantitative test we shall then compare the packets on a longer
interval.

\subsection{The limiting test and its endpoint}
We first prove \sml{1} $\Rightarrow$ \sml{2} of Theorem~\ref{thm:class},
together with the necessity of \eqref{eq:endgap} and the upper bound on
the relative exponent at an admissible endpoint. At the equilibrium
the tangent is invariant under the linearized semiflow. To see how
strict domination separates its spectrum from that of the quotient, we
complexify the space and consider the time-one map $U$. By
\eqref{eq:dom} at integer times, every eigenvalue of $U$ on the
tangent has modulus strictly larger than the spectral radius of the
quotient. The tangent is finite dimensional and $U$ restricted to it is
invertible. A circle between these two parts of the spectrum therefore
gives the projection onto the tangent by taking the exterior spectral
projection. Indeed in an orthogonal decomposition with the tangent first,
$U$ is block upper triangular with these two diagonal blocks, and the
resolvent formula gives range in the first block and identity there.
In particular the tangent splits over Fourier waves, since the spectral
projection commutes with every Fourier projection. The isomorphism $PV$ on
the tangent requires exactly one dimension on each retained wave and none
on the other waves. At a retained energy $j$ the matrix
\begin{equation}\label{eq:exactM}
 B(\eps j)-\eps J
\end{equation}
must have two real eigenvalues and the smaller one belongs to the tangent.
Indeed equality of real parts contradicts the strict spectral separation.
The larger eigenvalue at $j=0$ is $a_0+O(\eps)$. It bounds the smaller
eigenvalue at $n$ from above, so $\eps n$ is bounded by positive stability
of $D$. At a prescribed admissible endpoint the exponent $\beta$
in \eqref{eq:dom} cannot exceed either $\Delta_f$ or
$(\lambda_s^\eps(\eps n^+)-\lambda_s^\eps(\eps n))/\eps$,
by applying the same argument to integer multiples of time one.
The latter difference is $O(n^+-n)$ by simplicity. This proves
necessity of \eqref{eq:endgap} and the upper bound on the exponent.

For $\Theta=0$ the scalar matrix $S(x,v)=d_{22}+ch_v(x,v)$ must be
constant by Theorem~\ref{thm:packets}. For $\Theta>0$ apply the same
theorem at zero. Each eigenvalue with minimal real part at the cut must be
semisimple. A repeated real eigenvalue is impossible since the bottom left
entry of $B(\Theta)$ is nonzero. A nonreal pair is excluded by
\eqref{eq:exactM}. This proves admissibility at zero. The smaller eigenvalue
remains simple for small $v$. At every point it must equal
$\lambda(\Theta)/\Theta$ in \eqref{eq:pointmatrix}. The bottom row
therefore gives the same $\kappa(\Theta)$, and the top row gives
$\Omega_\Theta=0$.

Suppose now $\lambda(\Theta)=a_0$. We apply \eqref{eq:multtest} with
$a_*=1$ and $r_-=1$. Since the incoming minimal real part
is $a_0/\Theta$ and $K$ has nonzero range, we obtain
\begin{equation}\label{eq:threshold}
 \sup_{T\ge0}\|\exp((a_0-a(\cdot,\psi))T/\Theta)\|_s<\infty .
\end{equation}
Here one can take $B_-$ at a point with $\psi=0$ for the bump profiles
used below. The uniform bound implies $a(\cdot,\psi)\ge a_0$. If the
inequality is strict somewhere and $\psi$ vanishes on an open set, the
pointwise limit is a nonconstant indicator on the connected torus. This
is impossible because a bounded $H^s$ family is equicontinuous, by the
Fourier series and $s>m/2+1$. The same translated bumps as in
Theorem~\ref{thm:packets} give $a(x,v)=a_0$ near zero. This proves the
endpoint assertion.

\subsection{The size of the contrast}
For Theorem~\ref{thm:quant}, divide the fields by $b$. In these variables
the branch, relaxation and rate discrepancy are
\begin{equation}\label{eq:rescaled}
 h_b(v)=h(bv)/b,\qquad a_b(v)=a(bv),\qquad
 \Omega_\theta(bv)=a_b(v)(h_b'(v)-\kappa(\theta))-a_0(H-\kappa(\theta)).
\end{equation}
All the rescaled reactions form a bounded smooth family extending to $b=0$.
We record a small finite-dimensional fact for use in both directions.

\begin{lemma}\label{lem:germs}
Let $\mathcal F$ be a finite-dimensional space of real analytic germs
vanishing at zero. On a sufficiently small fixed interval choose common
representatives. The nonzero functions
\[
 F(b\,\cdot)/\max_{|v|\le b}|F(v)|,\qquad
 F\in\mathcal F,\quad 0<b\le b_0,
\]
are precompact in each $C^j([-1,1])$. Their limits are analytic, vanish at
zero and are nonconstant on every interval of positive length.
\end{lemma}
\begin{proof}
By successively eliminating the lowest nonvanishing Taylor coefficient,
we obtain a basis $F_i$ of strictly increasing orders $p_i$ with leading
coefficients equal to $1$. The functions $b^{-p_i}F_i(b\,\cdot)$ extend at $b=0$ to the monomials
of degrees $p_i$, continuously in each indicated norm. They are linearly
independent at every $b\in[0,b_0]$. The supremum norm on their span thus
bounds the coefficient vector uniformly by compactness of the unit sphere.
Every limit has norm one and lies in a limiting span.
\end{proof}

In the analytic case apply the lemma to the span of $a-a_0$ and $a(h'-H)$, omitting zero
functions. In particular $\omega$ controls all fixed orders of derivatives
of the function $v\mapsto\Omega_\theta(bv)$ on $[-1,1]$. When the contrast is nonzero it also
controls, up to fixed factors, its supremum on any smaller interval about
zero.

For fixed $b$ and smooth data, if $\Omega_\Theta$ is nonzero as
a germ, the normalized functions converge smoothly to the corresponding
normalization at $\Theta$, nonconstant on every neighborhood of
zero. Otherwise, by the choice of $b_0$,
\[
 \Omega_\theta(v)=(\kappa(\Theta)-\kappa(\theta))(a(v)-a_0)
 \quad(|v|\le b).
\]
If the contrast is nonzero its normalization is now a fixed smooth
function up to sign, also nonconstant on every neighborhood of zero.

\subsection{Testing three nearby energies}
We now prove Theorem~\ref{thm:quant}\sml{2}, passing to subsequences
whenever needed. If $\omega$ stays bounded below, the packet proof of
Theorem~\ref{thm:packets} applies to the smooth limit of the rescaled
systems. In detail, Proposition~\ref{prop:compare} is uniform, and for
fixed smooth initial $\psi$ the reduced solutions converge to the limiting
one by the contraction in Step 1 of that proof. Thus the same errors in
\eqref{eq:residual} vanish. The resulting identity near zero contradicts
the nonconstancy of the normalized limit just proved. It remains to exclude
\begin{equation}\label{eq:contra}
 \omega\to0,\qquad q\ne0,\quad Q_1=\la q\ra,\qquad
 G=\nu\omega Q_1^{-s},\qquad B_\nu(i,q)=o(G)
\end{equation}
for some $i,q\in\Z^m$ depending on the sequence index. Then
$G\to\infty$, $Q_1^2=o(G)$ and $Q_1\le\nu^{1/s}$ eventually by
\eqref{eq:tripleorder}. The direction $q$ may vary as well as
grow in length.

Use the coordinates $w=u-\kappa(\theta)v,v$ for the rescaled fields.
Write $\kappa=\kappa(\theta)$, $d=d(\theta)$ and $d_f=d_{11}-c\kappa$.
At a slow value $v$ the decay matrix in scaled time at the cut is
\begin{equation}\label{eq:cutmatrix}
 \mat{a_b(v)/\theta+d_f}{-\Omega_\theta(bv)/\theta}c d.
\end{equation}
Write its slow eigenvalue as $d+\delta(v)$. The eigenvalue equation gives
\begin{equation}\label{eq:shift}
 (a_b(v)+\theta(d_f-d-\delta(v)))\delta(v)=c\,\Omega_\theta(bv).
\end{equation}
At $v=0$ the coefficient of $\delta$ is bounded below by a positive
constant, from the simple eigenvalue at $\Theta>0$ and from $a_0$ at zero.
On a small interval $\delta/\omega$ therefore converges, along a
subsequence, in all fixed smooth norms to a function $D_*$ nonconstant
on every neighborhood of zero. Indeed the limiting denominator is
nonzero, and the limiting numerator after normalization vanishes
at zero and is nonzero arbitrarily close to zero. Right and left slow vectors and a left fast
vector are
\begin{equation}\label{eq:frames}
 R_s=\bino{\delta/c}1,\qquad
 l_s=\left(\frac{-c\theta}{a_b+\theta(d_f-d-\delta)},1\right),
 \qquad l_f=(1,-\delta/c).
\end{equation}
The last vector has rate $a_b/\theta+d_f-\delta$. In particular its
rate exceeds $d$ by a fixed positive amount for small inputs. All three
vectors have bounded derivatives in $v$.

In physical time the rate difference tested below has order $G$.
The factor $Q_1^{-s}$ is the amplitude available on an $H^s$ ball.
An omitted wave can always be placed near $i$ on its line of direction
$q$. The corresponding line may contain no retained wave. In that
case we must also handle a retained wave cutting across the profile.
We give the proof in five steps.

\smallskip\noindent\textbf{Step 1. Carrier waves.}
Choose $k_-$ of energy $n$ and write $H_1=k_-\cdot q$. Then
$\nu-n\le B_\nu(i,q)=o(G)$. Pass to one of the alternatives
\[
 H_1=o(G),\qquad |H_1|\ge c_2 G\quad(c_2>0).
\]
Changing the sign of $q$ if necessary, take $i\cdot q\ge0$.
There is an omitted $k_+=i+h q$ with
\begin{equation}\label{eq:tangential}
 \big||k_+|^2-\nu\big|+|k_+\cdot q|=o(G),
 \qquad k_++j q\ \text{eventually omitted for each fixed }j\in\Z .
\end{equation}
Indeed let $h_0$ be the first nonnegative integer giving energy above
$\nu$. We have $h_0\le 1+\sqrt{B_\nu(i,q)}/|q|$. At this crossing
the excess and the dot product with $q$ are $O(B_\nu(i,q))$, by
first differences and \eqref{eq:tripleorder}. Add to $h_0$ a positive
integer tending to infinity sufficiently slowly.

\smallskip\noindent\textbf{Step 2. Profiles.}
Choose a small real $a$ with $D_*'(a)\ne0$. Use the initial slow
profile and time
\begin{equation}\label{eq:qbase}
 \psi=a+Q_1^{-s}\chi(q\cdot x),\qquad
 N=\sqrt\nu,\qquad t_0=1/(Q_1^2 L_0),\qquad
 L_0=\min(N^{1/10},\sqrt{G/Q_1^2}).
\end{equation}
Here $\chi$ is a smooth function on the circle, supported in a short
interval, constant and nonzero on a smaller interval. It has one
sign, chosen so that $D_*$ decreases from $D_*(a)$ on the nonzero
part of this perturbation. We shall take its size sufficiently small
after fixing its shape. The $H^s$ norm of $\psi$ is at most
$|a|+\|\chi\|_{H^s(\T)}$. In particular $a$ and $\chi$ can be chosen
after the smallness requirements for any finite list of higher estimates
in Proposition~\ref{prop:compare}. We have
$t_0 G\to\infty$, $t_0 Q_1^2\to0$ and $t_0^{-1/2}\le N^{1/4}$.

Start on the graph at $P\psi$. As in Theorem~\ref{thm:packets} the
solution stays in the chart on a common short interval. With the
reduced solution from $\psi$, for $t_0/2\le t\le t_0$ we have
\begin{equation}\label{eq:approxbase}
 \|v-v^0\|_{s-2}+\|u-h_b(v)\|_{s-2}\le C/\nu,\qquad
 \|\eps^{-1}(u-h_b(v))\|_{s-2}+\|z_t\|_{s-2}\le C
\end{equation}
by \eqref{eq:v0}--\eqref{eq:y}. Here $t_0\ge N^{-1/2}$ and
$\eps\le C/\nu$, so the initial fast exponential divided by $\eps$
is bounded. Write
\[
 v^0(t,x)=a(t)+Q_1^{-s}\chi_t(y),\qquad y=q\cdot x ,
\]
where $a(t)$ is the spatially constant reduced solution from $a$.
In this notation the subscript on $\chi_t$ indexes the function.
We have $\chi_t\to\chi$ and $\pa_t\chi_t=O(Q_1^2)$ uniformly on
$[0,t_0]$ in any needed finite $C^j$ norm on the circle. To see
this, subtract the constant solution and use time $|q|^2t$.
The flux is
\[
 d_{22}\chi_t+c Q_1^s
 \big(h_b(a(t)+Q_1^{-s}\chi_t)-h_b(a(t))\big)
\]
and the reaction is the analogous scaled difference divided by
$|q|^2$. These functions have uniform smooth bounds in $\chi_t$,
with flux derivative close to $S_0$. The contraction in Step~1 of
Proposition~\ref{prop:compare} in one dimension, in a sufficiently
high fixed order, gives uniform bounds on a common scaled interval
for small $a,\chi$. The linear perturbation of the flux at zero
is small by the bound on $a(t)$. The equation bounds the scaled
time derivative two orders lower. This proves the assertions by
integration, also verifying the representation by uniqueness.

Use the notation
\[
 \lambda(v)=d+\delta(v),\qquad \mu(v)=a_b(v)/\theta+d_f-\delta(v),
 \qquad R_t(y)=\frac{\nu}{G}(\lambda(v^0)-\lambda(a(t))).
\]
After a subsequence, $Q_1^{-s}$ has a limit $b_*\ge0$. Then $R_t$
tends uniformly with its required $y$ derivatives to
\[
 R_*(y)=\chi(y)\int_0^1 D_*'(a+r b_*\chi(y))\dd r ,
\]
and $\partial_t R_t=O(Q_1^2)$, by the mean derivative formula
for $\delta/\omega$. On the plateau $R_*=-b_c$ for some $b_c>0$,
and outside the support $R_*=0$.

\smallskip\noindent\textbf{Step 3. Errors in packet norms.}
Let $\mathcal L$ be the variational generator in physical time in
the coordinates $(w,v)$. We explain how to estimate amplitudes
after removing the carriers in \eqref{eq:pack}. For $|k|/N\to1$,
the direct and dual norms for an amplitude $b_N$ of bounded $L^2$
length are $\|b_N\|_{L^2}+o(1)$ provided
\begin{equation}\label{eq:qmoment}
 \|b_N\|_{H^J}\le C N^{J/4+5},\qquad J=4s+16 .
\end{equation}
In fact on offsets smaller than $\eta N$ the weight ratios are
$1+O_s(\eta)+o(1)$. Above $\eta N$ the worst dual ratio is
$C N^s$ and the direct one is bounded by $C(1+|j|/N)^s$ at offset
$j$. By \eqref{eq:qmoment} both tails are $o(1)$ for each fixed
$\eta>0$. We then let $\eta\downarrow0$ to obtain the norm limits.

This argument will also apply to residuals divided by $G$.
Here are details ensuring \eqref{eq:qmoment}. For $j$ through
$J+2$, \eqref{eq:high} gives $H^j$ bounds $C_j N^{j/4}$ on
the fields and $C_j N^{(j+2)/4}$ on their physical time derivatives
and the defect divided by $\eps$. This uses the equation and the
mean derivative in the fast reaction. A bounded smooth function
of the fields satisfies the same spatial bounds by
Lemma~\ref{lem:comp}. Smooth amplitudes in $y$ with bounded
$y$ derivatives have bounds $C_j Q_1^j$ in $H^j$ on the torus.
Products preserve these bounds with the larger scale $N^{1/4}$ per
derivative by the product rule or \eqref{eq:tame}. For functions of
$y$ one can use their Fourier $\ell^1$ norms, bounded uniformly by
two extra $y$ derivatives. Time differentiation of these functions
below costs at most $C Q_1^2$ in this rule. We cancel the singular
matrix terms algebraically before applying the estimates. The
remaining terms use at most two spatial derivatives or one time
derivative and factors bounded by $C\nu$ or $C Q_1^s\le C\nu$.
Thus \eqref{eq:qmoment} holds, with room in the exponent.
All uses of high regularity here involve only a fixed finite number
of orders.

Choose a fixed real $L^2$-unit smooth function $\varphi_+(y)$
supported in the plateau. With
$I_+=\mathcal I_{k_+}(\varphi_+ R_s(v))$, we have
\begin{equation}\label{eq:qout}
 I_+'-\mathcal L I_+-\lambda_+ I_+=o(G),
 \qquad \lambda_+=\nu\lambda(a(t))-b_c G .
\end{equation}
Indeed the defect in the reaction derivative costs $O(1)$ in $L^2$
after removing the carrier by \eqref{eq:approxbase}.
At energy $\nu$ we use \eqref{eq:frames} at $v$ exactly.
Replacing $\lambda(v)$ afterwards by $\lambda(v^0)$ costs $O(1)$
in the physical rate. The diffusion errors from differentiating
the amplitudes are
$O(1+Q_1^2+|k_+\cdot q|)$, since replacing $v$ by $v^0$ in these
derivatives costs $O((N Q_1+Q_1^2)/\nu)$ by \eqref{eq:approxbase}.
Together with \eqref{eq:tangential} and the plateau value of $R_*$
this proves \eqref{eq:qout}. At the terminal time
$\|Q(t_0)I_+(t_0)\|$ is bounded below by \eqref{eq:vertical}.
Indeed the slow component has only offsets $j q$, with each fixed
one eventually omitted and the remaining tail small by smoothness
of $\varphi_+$ and \eqref{eq:qmoment}.

\smallskip\noindent\textbf{Step 4. The incoming row.}
We construct $O_-=\mathcal O_{k_-}(b_-)$ and a real $\lambda_-$
such that
\begin{equation}\label{eq:qin}
 O_-'+O_-\mathcal L+\lambda_- O_-=o(G),\qquad
 \lambda_--\lambda_+\ge c_3 G,\quad c_3>0.
\end{equation}
If $H_1=o(G)$, take $b_-=\varphi_-(y)l_s(v)$, where
$\varphi_-$ vanishes on $\supp\chi$ and is as close to one in
$L^2$ as needed for the tangent test below. This is possible by
first choosing the length of the support small. Then take
$\lambda_-=\nu\lambda(a(t))$ and argue as in \eqref{eq:qout},
moving $A$ onto the row.

Suppose $|H_1|\ge c_2G$. We shall compensate the differentiation
along the carrier by a scalar factor and one fast row correction.
We use the diffusion matrix $D_\kappa=\mat{d_f}{L(\kappa)}c d$ in
$(w,v)$ coordinates. For this calculation, unless an argument is
specified, we evaluate the following functions at $v^0(t,y)$.
Write
\[
 l=l_s,\quad R=R_s,\qquad m_0=l R,\qquad h_0=l D_\kappa R,\qquad
 \Pi_f=I-Rl/m_0 .
\]
Both $m_0$ and $h_0$ are uniformly positive. At the zero state the
ratio $h_0/m_0$ is the derivative of the slow eigenvalue with respect
to relative energy at the cut, namely $\lambda'(\theta)$ in the
notation of \eqref{eq:kappa}. It is positive in the limit, by
\eqref{eq:det} and implicit differentiation for $\Theta>0$, and by
$S_0>0$ for $\Theta=0$. We set
\[
 \lambda_-=\frac{\int_{\T}\nu\lambda(v^0)\,m_0/h_0\dd y}
                  {\int_{\T}m_0/h_0\dd y}.
\]
We choose $\chi$ with largest absolute value on its plateau. The limit
$R_*$ lies in $[-b_c,0]$, and is zero on an interval of fixed length.
Thus the rate difference in \eqref{eq:qin} is at least $c_3G$.

In the transport equation $i$ denotes the imaginary unit.
We define $B(t,y)$ by $B(t,0)=1$ and
\begin{equation}\label{eq:qtransport}
 \frac{\partial_y B}{B}
 =-\frac{(\partial_y l)D_\kappa R}{h_0}
  +\frac{i}{2H_1}\big(\nu\lambda(v^0)-\lambda_-\big)\frac{m_0}{h_0}.
\end{equation}
The first term has a primitive depending only on the scalar $v^0$,
and the second term has mean zero by definition. Thus $B$ is periodic.
It is as close to one as desired by decreasing the size of $\chi$,
since $G/|H_1|$ is bounded. This choice uses only the direction and
cut sequences and the common graph bounds. In particular the choice
of $k_-$ and the alternative for $H_1$ were made before fixing $\chi$.
The required $y$ derivatives of $B$ are bounded and those of
$\partial_t B$ are $O(Q_1^2)$ by Step~2.

Take
\begin{equation}\label{eq:qrow}
 b_-=B l_s(v)+b_f,\qquad
 b_f=-\frac{2i H_1}{\nu(\mu-\lambda)}
              \partial_y(B l)D_\kappa\Pi_f .
\end{equation}
The first row uses the actual slow field $v$. The correction $b_f$
and its $y$ derivatives are $O(\theta |H_1|/\nu)$ since
$\theta(\mu-\lambda)$ is uniformly positive and smooth.
To check \eqref{eq:qin}, the operator $A$ on the integral row
after removing the carrier is
$|k_-|^2+2i k_-\cdot\nabla-\Delta$. In the principal matrix at
$\nu$ use the exact left slow row at $v$. On $b_f$ replace $v$ by
$v^0$ at cost $O(|H_1|/\nu)$ by \eqref{eq:approxbase}, including
the factor $1/\theta$. The extra derivative along $k_-$ on $b_f$
costs $O(H_1^2/\nu)=O(Q_1^2)$, and the replacement by $v^0$ in the
derivative of the first row costs $O((N Q_1+Q_1^2)/\nu)$. The
time derivatives and the Laplacian on the amplitudes cost
$O(1+Q_1^2)$. We have $|\nu\lambda(v^0)-\lambda_-|\le C G$ and
$|H_1|/\nu\to0$, so $(\nu\lambda(v^0)-\lambda_-)b_f=o(G)$.
In the normalization of \eqref{eq:pack}, the row amplitude of
$O_-'+O_-\mathcal L+\lambda_-O_-$ is therefore, modulo $o(G)$,
the negative of
\[
 (\nu\lambda(v^0)-\lambda_-)B l
       +2iH_1\partial_y(B l)D_\kappa+\nu(\mu-\lambda)b_f .
\]
Multiplying this row by $R$ gives zero by \eqref{eq:qtransport},
and multiplying by $\Pi_f$ gives zero by \eqref{eq:qrow}. This
proves \eqref{eq:qin}, using Step~3 for the dual norm.

\smallskip\noindent\textbf{Step 5. Tangent test and contradiction.}
At the terminal time the incoming row has the form
$B l_s(v)+o(1)$ in packet norm, with $B=\varphi_-$ in the first
alternative. The row $B V$ gives an observation on the tangent of
norm bounded below. Indeed on the lift of the $H^s$-unit slow wave
at $k_-$ its value differs from one by at most
$C\|B-1\|_{L^2}+o(1)$ by Step~3. The choices in Step~4 of the
support of $\chi$ in the first alternative and its amplitude in the
second ensure that this error is less than $1/2$ for large indices.
When $\Theta=0$ we have $l_s=V+o(1)$.

For $\Theta>0$ the fast row $l_f$ gives a vanishing observation on
the terminal tangent even with a coefficient $b$ of bounded smooth
norms in $y$. On the last $T/\nu$ units of physical time use
$\tau=\nu(t-t_0)+T$ and apply \eqref{eq:transfer} to
\[
 I_+(\tau)\,
 \mathcal O_{k_-}\left(
 b(y)\,e^{-(T-\tau)(\mu(v^0(t_0,y))-d)}\,l_f(v)\right).
\]
The residual tends to zero in scaled time at each fixed $T$.
Indeed $\lambda(v)=d+O(\omega)$,
$\mu(v)=\mu(v^0(t_0))+o(1)$ on this interval by
\eqref{eq:approxbase}, and the spatial derivative errors cost at
most $C_T(NQ_1+Q_1^2)/\nu=o(1)$. The initial norm has upper limit
at most $C e^{-c_*T}$ by the fast separation and the packet norm
limit. Since the terminal column has quotient norm bounded below,
letting $T\to\infty$ proves the assertion. In \eqref{eq:frames},
$l_s$ equals $(1+O(\omega))V$ plus a bounded smooth multiple of
$l_f$. In the multiplier of $l_f$ we may use $v^0$ at cost $o(1)$.
Consequently
\[
 \liminf\|Q(t_0) I_+(t_0)\|\,
             \|O_-(t_0)|_{E(t_0)}\|>0 .
\]

Finally use \eqref{eq:transfer} in physical time from $t_1=t_0-T/G$
to $t_0$, on the map
\[
 W(t)=\exp\left(\int_{t_1}^t(\lambda_--\lambda_+)\dd r\right) I_+(t) O_-(t).
\]
The residual has integral $o(1)$ at fixed $T$ by
\eqref{eq:qout}--\eqref{eq:qin}, since the exponent is $O(T)$.
The initial norm stays bounded independently of $T$, while the
terminal norm after restriction and quotient has lower limit at
least $c e^{c_3T}$. This contradiction proves
Theorem~\ref{thm:quant}\sml{2}.
\section{Estimates at the last retained frequency}\label{sec:modes}

We return to two fields. The equality in \eqref{eq:test} allows a change
of fast variable in which the forcing from a slow variation nearly vanishes
at the cut. The next estimate measures this cancellation in time. It will
apply both to histories on a half-line and to tracking on a finite interval.

\subsection{Families used in the construction}
Under the hypotheses of Theorem~\ref{thm:class}\sml{2}, we make one of
the following choices of cut.
We use $\nu$ from \eqref{eq:scale}.
\begin{itemize}
\item At $\Theta=0$ take $n\le\eps^{-1/2}<n^+$.
\item If $0<\lambda(\Theta)<a_0$ take $n\le\Theta/\eps<n^+$.
\item At $\lambda(\Theta)=a_0$ take
$n\le(\Theta-\eps^{1/4})/\eps<n^+$.
\end{itemize}
In the first two cases $|\theta-\Theta|=O(\rho)$, since in the first
$\eps\nu^2$ stays bounded. In the third, $\Theta-\theta\asymp\nu^{-1/4}$.
We shall also construct graphs for any sequence in
Theorem~\ref{thm:quant}\sml{1}, using the normalized reactions
\eqref{eq:rescaled}. We use $f,g,h,a$ for the reactions and branch in
the current variables in all these cases. Constants may depend on the
bounds in the chosen family. The matrices at zero are unchanged.

Call $\lambda(\Theta)<a_0$ the interior case, including $\Theta=0$, and
$\lambda(\Theta)=a_0$ the endpoint case. To see the separation of the
rates, observe that
\begin{equation}\label{eq:det}
 \det(B(q)-\lambda I)
   =(\det D)q^2+(a_0 S_0-\lambda\tr D)q-\lambda(a_0-\lambda).
\end{equation}
For $\lambda=\lambda(\Theta)>0$ the positive root $\Theta$ is simple,
with positive derivative of the polynomial there. The other root is
negative in the interior and is zero at the endpoint. Implicit
differentiation gives $\lambda'(\Theta)>0$, since the derivative with
respect to $\lambda$ is negative at the smaller simple eigenvalue. For
$0<q<\Theta$ the two roots in $\lambda$ are real and on opposite sides
of $\lambda(\Theta)$. For $q>\Theta$ the determinant in \eqref{eq:det}
is positive and the trace of $B(q)-\lambda(\Theta)I$ is positive.
Both rates are then larger in real part. At the endpoint $\tr D-S_0>0$ by factoring out $q$ in
\eqref{eq:det}. This gives a positive derivative of the fast
eigenvalue at zero. We treat \emph{all} prescribed endpoint cuts
satisfying \eqref{eq:endgap}. In particular the third choice above
satisfies
\[
 \Delta_f\asymp\nu^{3/4},\qquad \rho_*=\rho
\]
by the positive derivative of $\lambda$ at $\Theta$, the
$O(\eps)$ perturbation of the two simple eigenvalues and
$\nu\rho=O(\sqrt\nu)$.

\subsection{The linear boundary problem}
We first use time $\tau=\nu t$. Let $r_c=1$ in the interior and
$r_c=n/\nu=1-\rho$ at the endpoint. Write
\[
 \kappa=\kappa(\theta r_c),\quad w=u-\kappa v,\quad
 d=d(\theta r_c),\quad d_f=d_{11}-c\kappa,\quad L=L(\kappa),
 \quad l=H-\kappa .
\]
Denote the matrix $J$ in these coordinates by $J_\kappa$.
At $r=|k|^2/\nu$, the linearized decay matrix is
\begin{equation}\label{eq:symbol}
 M(r)=\mat{a_0/\theta+r d_f}{(r-r_c)L}{r c}{r d}
             -\nu^{-1}J_\kappa .
\end{equation}
In particular the upper right entry at $r=r_c$ is only $O(\nu^{-1})$.
Write $\lambda_s(r)$ for the smaller eigenvalue of $M(r)$ near
$r=1$. Use $\rho_*$ from \eqref{eq:window} and put
\begin{equation}\label{eq:weights}
\begin{array}{c|cc}
 & \text{interior} & \text{endpoint}\\ \hline
 \sigma_0 &\lambda_s(1)&\lambda_s(r_c)+c_0\rho_*\\
 g_k &\min(1,|r-1|)&\min(1,\rho_*+|r-r_c|)\\
 h_k &1&\min(1,\gamma+r),\qquad\gamma=\Delta_f/\nu .
\end{array}
\end{equation}
Here $c_0>0$ is sufficiently small. At the endpoint the distance
from the last retained rate to the fast rate may be much smaller
than the gap across the spatial cut. Centering the eigenvector
at $r_c$ keeps the upper right entry small on the scale of this
shorter interval. In both cases put $m_k=\min(1,(1+|k|^2)/\nu)$.
We have $g_k,h_k\ge\rho_*\ge c_*/\nu$.
The letter $g_k$ in these estimates is a weight, never a Fourier
coefficient of the reaction $g$.

For a mode $Z=(w,v)$ and a source pair $(F,G)$ with $F$ scalar and
$G$ a column of length two, we measure the solution and the source
on an interval $I$ by
\begin{align}
 \mathcal N_k(Z)&=\sup_I |Z|+\int_I(h_k|w|+g_k|v|)\dd\tau,\label{eq:Nk}\\
 \mathcal F_k(F,G)&=\sup_I(|F|+|G|)+\int_I(|F|+|G|)\dd\tau .\label{eq:Fk}
\end{align}
If the norms have subscript $B,\sigma$ in place of $k$, take the sequence
norm $B$ of these quantities for the Fourier coefficients multiplied by
$e^{\sigma\tau}$. We use $B=s$ for $\ell^2(\la k\ra^s)$ as in
\eqref{eq:time}.

\begin{lemma}\label{lem:green}
There exist $\eta>0$ and $C$ such that for every sufficiently large $\nu$
and
\begin{equation}\label{eq:sigma}
 |\sigma-\sigma_0|\le 3\eta\rho_*
\end{equation}
one has $\sigma_0=d+O(\rho)$ and $\sigma$ is bounded above and
away from zero. For
\begin{equation}\label{eq:mode}
 Z'=-M(r)Z+\theta^{-1} e_1 F+G
\end{equation}
on $(-\infty,0]$, prescribe $v(0)=p_k$ for retained modes and require
$\mathcal N_k(e^{\sigma\tau}Z)<\infty$. There is a unique solution for
finite weighted source norm, and
\begin{equation}\label{eq:greenest}
 \mathcal N_k(e^{\sigma\tau}Z)
 \le C\big(|p_k|+\mathcal F_k(e^{\sigma\tau}F,e^{\sigma\tau}G)\big)
\end{equation}
with $p_k=0$ for omitted modes. The unforced terminal lift on retained
modes, denoted by $J_0$, is a uniformly bounded Fourier multiplier.

On $[0,T]$ one may prescribe $v(T)$ on retained modes and the projection
of $Z(0)$ onto the fast eigenline along the slow one on those modes,
and prescribe $Z(0)$ on omitted modes. Then the data on the right of
\eqref{eq:greenest} are replaced by the weighted terminal data and the
specified initial data.
\end{lemma}

\begin{proof}
We detail the uniform estimates, since the integral in
\eqref{eq:Nk} will absorb the leading nonlinearity.

\smallskip\noindent\textbf{Step 1. Near and below the cut.}
On $0\le r\le 1+\delta_0$ with $\delta_0>0$ small the eigenvalues
$\lambda_s(r)<\lambda_f(r)$ are real and distinct, with separation at
least $c_*/\theta$. The eigenprojections are uniformly bounded.
For $\Theta>0$ this follows from \eqref{eq:det} on $[0,1]$ after the
change $q=\Theta r$, followed by a small extension and perturbation.
For $\theta\to0$ apply the simple-root formula to $\theta M(r)$ at
$\theta=0$. On bounded $r$ intervals
$\lambda_s(r)=r S_0+O(\theta+\nu^{-1})$ with the same error in its
$r$ derivative, and $\lambda_f(r)=a_0/\theta+O(1)$.
By \eqref{eq:symbol}, $\lambda_s(r_c)=r_c d+O(\nu^{-1})$,
whence $\sigma_0=d+O(\rho)$. In the interior we have
$\sigma_0=d+O(\nu^{-1})$. The slow derivative in $r$ near one
has a uniform positive lower bound, by \eqref{eq:det} at positive
product and by $S_0>0$ at zero product. With $c_0$ small and then
$\eta$ sufficiently small we have on the discrete modes
\begin{equation}\label{eq:rates}
 \operatorname{sgn}(\lambda_s-\sigma)=\operatorname{sgn}(r-1),\qquad
 |\lambda_s-\sigma|\ge c_* g_k,\qquad
 \lambda_f-\sigma\ge c_* h_k/\theta .
\end{equation}
Indeed in the interior use the crossing at one. At the endpoint
$r_c$ is the last retained point, and on the omitted side
$r-r_c\ge2\rho\ge2\rho_*$. Moreover
$\lambda_f(0)-\lambda_s(r_c)=\gamma\ge\rho_*$ exactly.
For the fast bound near zero use the positive fast derivative
there, which persists under the ordinary perturbation. Away
from the crossing and the fast endpoint use compactness and
the strict inequalities from \eqref{eq:det}, or the expansions
at zero product.

Use the slow eigenvector $(w_s,1)^T$ and a unit fast vector with
second component $v_f$. The slow normalization is uniformly bounded.
In fact at $r=0$ the unperturbed slow vector has second component
one, and for $r>0$ the slow line has nonzero second coordinate
in the unperturbed problem, by $c\ne0$. For $\Theta=0$ one uses convergence
of the entire slow frame on the bounded interval. For these vectors and the dual slow row $l_s$ we obtain
\begin{equation}\label{eq:proj}
 |w_s|\le C\theta g_k,\qquad
 |v_f|+|l_s e_1|\le C\theta(r+\nu^{-1}).
\end{equation}
Indeed near $r=1$ the first row of the slow equation has diagonal
difference from $\lambda_s$ bounded below in modulus by $c_*/\theta$.
At $r=r_c$ without the kinetic perturbation that difference is the
eigenvalue gap. The upper right entry is
$O(|r-r_c|+\nu^{-1})=O(g_k)$ near the cut.
Near $r=0$ use the bottom row of the fast equation. When $\theta$ is
small the same diagonal estimates apply throughout this bounded interval.
Elsewhere boundedness suffices, and $l_s e_1$ follows by inversion of
the frame.

We multiply \eqref{eq:mode} by the time weight and integrate the fast
coordinate forward, with zero datum at $-\infty$ for a history. Its
kernel has integral at most $C\theta/h_k$. For the supremum from
$F/\theta$ we use the supremum of $F$ in the interior, and its integral
at the endpoint, where $\theta$ is bounded below. For the time integrals
of the two components along the fast line we need $h_k$ and $g_k|v_f|$,
both bounded by $C h_k$. The slow source is bounded by $C(|F|+|G|)$ by
\eqref{eq:proj}. We integrate forward for an omitted mode and backward
for a retained one, determining the terminal slow coordinate by
subtracting the fast contribution to $v$. The kernel has supremum one
and integral at most $C/g_k$, while the two factors on this coordinate
are $h_k|w_s|$ and $g_k$. This proves \eqref{eq:greenest} on these
modes. It is important that the first factor is $O(g_k)$ even when
$\theta$ has a positive limit.

\smallskip\noindent\textbf{Step 2. Above the cut.}
For $r\ge1+\delta_0$, we integrate each Fourier block forward.
The kernels
\[
 e^{-(M(r)-\sigma I)\tau},\qquad
 \theta^{-1} e^{-(M(r)-\sigma I)\tau}e_1,\qquad \tau\ge0,
\]
have bounded integrals, and the first also has bounded supremum.
For $\Theta>0$ use \eqref{eq:det} and positive stability of $D$ at
infinity. For $\Theta=0$ and bounded $r$ this follows by the splitting
in Step 1 extended to the bounded interval. For large $r$ apply
\eqref{eq:mat1}--\eqref{eq:mat2} at $\theta r$ and time $\tau/\theta$,
conjugating by the change to $w$. The minimum unshifted decay is at least
$c_* r$, which absorbs the shift. The kinetic term of size $O(\nu^{-1})$
preserves both integral estimates and the first supremum estimate by
the convolution identity for semigroups and absorption. This proves
the required bounds. The integration directions in both steps give
uniqueness, since any additional unprescribed homogeneous component
would grow in the weighted norm at $-\infty$ or violate the boundary
conditions.
\end{proof}

In the interior, where $r_c=1$ and $\rho_*=\rho$, we also use
\begin{equation}\label{eq:pairforce}
 Z'=-M(r)Z+\theta^{-1}e_1 F+G+rG_D.
\end{equation}
Include $G_D$ in \eqref{eq:Fk} with the same norms as $G$.
Lemma~\ref{lem:green} holds unchanged since the first kernel in
Step~2 has integral $O(1/r)$ for large $r$. The extra source will
arise from a change of time.

Put $\mathcal A=A/\nu$, $B=\bino Ld$ and $e_2=\bino01$.
In the interior the second column of $M(r)$ is
$d e_2+(r-1)B-J_\kappa e_2/\nu$.
For a fixed $0<b_*<1/4$ write
\begin{equation}\label{eq:annulus}
 P_a=\mathbf1_{\{|\mathcal A-I|\le b_*\}},\qquad
 P_\ell=\mathbf1_{\{\mathcal A\le1/64\}},\qquad
 \delta=\mathfrak d_{s_-}/\nu,\qquad s_-=s-2m-12.
\end{equation}
Write $v_a=P_av$, $v_o=(I-P_a)v$, $v_\ell=P_\ell v$.
We have $\rho\le\delta\le C/\sqrt\nu$ by \eqref{eq:tripleorder}.
In the interior $g_k\ge b_*$ off the annulus. On the annulus a source with coefficient
of size $\delta$ can be too large to estimate by the integral of
$g_k|v|$ in \eqref{eq:Nk}. We will remove this term by changing the
Fourier waves themselves.
\section{The reaction on modes near the cut}\label{sec:change}

For Theorem~\ref{thm:class} a Taylor expansion in the slow field on
the annulus suffices. For the larger range in Theorem~\ref{thm:quant}
we first separate a term in direction $B$ with a coefficient of mean
zero. We then absorb this coefficient in the phases of the Fourier
waves. As in spatial averaging \cite[\S6]{KLSZ}, the lattice enters
through the interaction of neighboring modes. Here we use the energy
of a wave and its two neighbors in each direction.

\subsection{Coordinates and time on the original equation}
Keep the notation $\kappa,d,d_f,L,l$ of Section~\ref{sec:modes},
and let
\begin{equation}\label{eq:nonlinear}
 \begin{split}
 \mathsf H(x,v)&=h(x,v)-\kappa v,\qquad
 N(x,w,v)=f(x,w+\kappa v,v)+a_0(w-lv),\\
 g_\kappa(x,w,v)&=\mat1{-\kappa}01 g(x,w+\kappa v,v).
 \end{split}
\end{equation}
We suppress $x$ in substitutions. In particular
\begin{equation}\label{eq:annjet}
 N_w(\mathsf H(v),v)=a_0-a(v),\qquad
 N_v(\mathsf H(v),v)=\Omega_{\theta r_c}(v).
\end{equation}
In the interior $r_c=1$ and in normalized variables
$\Omega_\theta(v)$ denotes the right side of \eqref{eq:rescaled}.
In this case $N_v(\mathsf H(v),v)$ is $O(\delta)$ with
all fixed derivatives, by Lemma~\ref{lem:germs} and the discussion following it for
Theorem~\ref{thm:quant}, or by \eqref{eq:test} and
$|\theta-\Theta|=O(\rho)$ for Theorem~\ref{thm:class}.

With $\mathcal A=A/\nu$, change variables and time by
\begin{equation}\label{eq:archange}
 u=\kappa v+w+\mathcal T(v),\qquad
 \mathcal T(v)=\mathcal C(v_\ell)v_a,\qquad
 \frac{\dd\tau}{\dd t}=\nu\Lambda(v),\qquad
 \Lambda=1+\zeta(v_\ell).
\end{equation}
Here $\mathcal C$ is a field supported in $P_\ell$ and $\zeta$
is constant in space. Set both to zero for Theorem~\ref{thm:class}
and whenever $\omega=O(\rho)$. Otherwise put
\begin{equation}\label{eq:avcoeff}
 \begin{aligned}
 D_b&=a(v_\ell)+\theta(d_f-d)-\theta Lc/d,\\
 \zeta&=\frac{(c/d)\langle\Omega_\theta(v_\ell)/D_b\rangle}
                  {1+(\theta Lc/d)\langle 1/D_b\rangle},\qquad
 \mathcal C=P_\ell\frac{\Omega_\theta(v_\ell)-\theta L\zeta}{D_b} .
 \end{aligned}
\end{equation}
Angle brackets on fields denote spatial mean. At zero,
$dD_b=d(a_0+\theta(d_f-d))-\theta Lc$ is bounded below by a positive
constant. At a positive limit this follows by differentiating
$\det(M(r)+J_\kappa/\nu-dI)$ at $r=1$ and using
\eqref{eq:det}. At zero product the limit is $S_0 a_0$.
The denominator defining $\zeta$ at zero equals
$(a_0+\theta(d_f-d))/D_b$, also uniformly positive by the spectral
separation at one. Thus the formulas are smooth on a fixed neighborhood.
Both $\mathcal C$ and $\zeta$ vanish at zero and are $\delta$ times
uniformly smooth functions of their inputs, with the projections
and spatial means indicated. In particular the change in \eqref{eq:archange}
and its inverse are uniformly smooth on small $H^s$ balls.

Put $\beta_0=\zeta-c\mathcal C/d$ and $\beta=\beta_0/\Lambda$.
The two equations solved by \eqref{eq:avcoeff}, up to a high
frequency remainder in the second one, are
\begin{equation}\label{eq:avidentity}
 \begin{aligned}
 \langle\beta\rangle&=0,\\
 \Omega_\theta(v_\ell)-(a(v_\ell)+\theta(d_f-d))\mathcal C
                -\theta L\beta_0
 &=D_b(I-P_\ell)\frac{\Omega_\theta(v_\ell)-\theta L\zeta}{D_b}.
 \end{aligned}
\end{equation}
When $\mathcal C=\zeta=0$ by choice, we use only the zero mean and
the $O(\rho)$ bound on $\Omega_\theta$ in the interior.
The first identity removes diagonal interactions. The second
determines the direction of the source to be absorbed in the phases.

\subsection{Expansion in the slow field on the annulus}
We carry out the interior calculation first. Writing $Z=(w,v)$ and
abbreviating $\mathcal C=\mathcal C(v_\ell)$, we define
\begin{equation}\label{eq:annE}
 \begin{split}
 E(w,v_o)&=N_v(w,v_o)+
  \big(N_w(w,v_o)-a_0-\theta(d_f-d)\big)\mathcal C-\theta L\beta_0,\\
 N(w+\mathcal T,v)&=N(w,v_o)+
  \big(N_v(w,v_o)+N_w(w,v_o)\mathcal C\big)v_a+Q v_a^2 .
 \end{split}
\end{equation}
The second line defines $Q$ by Taylor's integral formula in direction
$(\mathcal C,1)$ from $(w,v_o)$. It is smooth in $x,w,v_o,\mathcal C,v_a$.
The expression for $E$ at $(\mathsf H(v_\ell),v_\ell)$ is precisely the
second left side in \eqref{eq:avidentity}, by \eqref{eq:annjet}.

At this stage the equation is \eqref{eq:pairforce} with the extra
source $B\Phi$. We give all its sources explicitly. We use $D_\kappa=\mat{d_f}Lc d$, the diffusion
matrix in the linear coordinates of \eqref{eq:nonlinear}, and write
$[\mathcal A,\mathcal C]b=\mathcal A(\mathcal C b)-\mathcal C\mathcal A b$.
\begin{align}
 \Phi&=\beta v_a,\qquad
 \Lambda G_D=\zeta D_\kappa\bino w{v_o},\label{eq:arPhi}\\
 \Lambda F&=N(w,v_o)+E(w,v_o)v_a+Q v_a^2
                 +a_0\zeta(w-lv_o),\label{eq:arF}\\
 \Lambda G&=\bino{L\zeta-(d_f-d)\mathcal C}{d\beta_0}
                           (\mathcal A-I)v_a
       -\bino{d_f}c [\mathcal A,\mathcal C]v_a\notag\\
 &\quad +e_1\left(c\mathcal C P_a\mathcal A(w+\mathcal T)
         +\D\mathcal C(v_\ell)[\mathcal A(dv_\ell+cw_\ell)]v_a\right)
                                                               \label{eq:arG}\\
 &\quad +\nu^{-1}\left((I-e_1\D\mathcal T(v)V)g_\kappa(w+\mathcal T,v)
                              -\Lambda J_\kappa Z\right).\notag
\end{align}
In \eqref{eq:arG}, $V$ is the slow projection. All multipliers inside
the products in \eqref{eq:arG} are bounded on their contributing
frequencies. In particular $\mathcal T$ is supported in $1/4\le r\le4$.

To verify the formulas, in time $\nu t$ the slow derivative is
$-d\mathcal A v-c\mathcal A(w+\mathcal T)+Vg_\kappa/\nu$.
The equation for $w$ uses this derivative with factor
$-\D\mathcal T(v)$. Since $P_\ell\mathcal T=0$, the diffusion part
of this correction is
\[
 d\mathcal C\mathcal A v_a+c\mathcal C P_a\mathcal A(w+\mathcal T)
       +\D\mathcal C(v_\ell)[\mathcal A(d v_\ell+c w_\ell)]v_a .
\]
Combining the first term with $-d_f\mathcal A\mathcal T$ gives the
commutator and $-(d_f-d)\mathcal C\mathcal A v_a$.
Subtract $\Lambda$ times the linear equation, using $a_0l=\theta L$.
The part of the slow row with factor $v_a$ at $\mathcal A=I$ is
$d\beta_0 v_a$. In the fast row \eqref{eq:annE} separates
$L\beta_0 v_a$ from $E v_a/\theta$. The resulting vector divided
by $\Lambda$ is $B\Phi$. This proves \eqref{eq:arPhi}--\eqref{eq:arG}.

At the endpoint \eqref{eq:test} gives $a=a_0$ and $h(v)=Hv$.
We use \eqref{eq:mode} without the annular expansion. Then
\begin{equation}\label{eq:endN}
 F=N=B_2(w,v)(w-lv)^2,\qquad
 G=\nu^{-1}(g_\kappa-J_\kappa Z)
\end{equation}
for a smooth $B_2$, by Taylor expansion at $w=lv$.

\subsection{A phase for each Fourier wave}\label{sec:gauge}
In the interior we conjugate the part of the spatial operator that
acts on the annular slow field. The divisor $2i\cdot q$ for a wave
$i$ and offset $q$ is twice the scalar product used in the homological
equation for the Schr\"odinger operator on a flat torus
\cite[(5.9), (5.19)--(5.22), Lemma~5.8]{BLM}. Here the phase varies
with the low slow field. We need an error bounded by a small constant
times $g_i$ on every input column, including those at the two
energies nearest the cut. Write $\varphi_i(x)=\exp(\mathrm i i\cdot x)$
for $i\in\Z^m$, with $\mathrm i$ the imaginary unit. Define
\begin{equation}\label{eq:weightL}
 a_1=s_-+2,\qquad a_2=a_1+2=s-2m-8,\qquad
 \mathcal B=\ell^1(\la q\ra^{a_2}).
\end{equation}
The shift of two powers from $s_-$ to $a_1$ absorbs the $|q|^2$
term in \eqref{eq:tripleorder}. For $i$ in the annulus we have
\begin{equation}\label{eq:qdivisor}
 \nu\delta\le C_0\la q\ra^{a_1}(\nu g_i+|2i\cdot q|)\qquad(q\ne0),
\end{equation}
since $\nu g_i\ge1/2$.

For each $i$ with $||i|^2/\nu-1|\le b_*/2$ let
\begin{equation}\label{eq:gauge}
 \mathcal D_i=\left\{q\ne0:|2i\cdot q|\ge
                \frac{\nu\delta}{2 C_0\la q\ra^{a_1}}\right\},
 \qquad p_i(x)=\sum_{q\in\mathcal D_i}
            \frac{\nu\widehat\beta_q}{2i\cdot q} \varphi_q(x).
\end{equation}
The denominator here is real. For the other $i$ take $p_i=0$.
Put
\begin{equation}\label{eq:SU}
 \mathcal U \varphi_i=P_a\big(\varphi_i(\exp(p_i)-1)\big),\qquad
 S=I+\mathcal U,\qquad
 \mathcal H=-(\mathcal A-I)\mathcal U+\beta S P_a .
\end{equation}
Since $\beta$ is real, $p_i$ is purely imaginary and $p_{-i}=\ol p_i$,
so the operators preserve real fields. They depend on $v_\ell$
through $\beta$. For $\beta=0$ they give $S=I$ and $\mathcal H=0$.

We use an elementary matrix estimate to handle the dependence of
these operators on the background. For an operator $T$ supported
on pairs of frequencies with lengths comparable to $\sqrt\nu$ define
\[
 |T|_{\rm c}=\sum_{q\in\Z^m}\sup_i|T_{i+q,i}|.
\]
For time-dependent entries take the supremum in time as well
inside the sum, denoting this by $S_{\rm c}$. The corresponding
$I_{\rm c}$ uses $\sum_q\sup_i\int |T_{i+q,i}|$.
Products satisfy the convolution bounds on offsets. For example
for $X=X_{s-2},\mathcal B$ or any $\ell^2$ norm with
weights \eqref{eq:cap},
\begin{equation}\label{eq:col}
 S_X(Tz)\le C S_{\rm c}(T)S_X(z),\qquad
 I_X(Tz)\le C\min\{S_{\rm c}(T) I_X(z),I_{\rm c}(T)S_X(z)\}.
\end{equation}
Indeed all the input and output weights are comparable on the support,
and the absolute convolution bound applies after taking the indicated
time norms. An exponential time weight can be assigned to either factor.
For operators with domain restricted to the annulus write $T/g$
for the matrix obtained by dividing column $i$ by $g_i$.

\begin{lemma}\label{lem:gauge}
For $S_{\mathcal B}(v_\ell)$ sufficiently small the inverse of $S$
exists and
\begin{equation}\label{eq:colbound}
 S_{\rm c}(\mathcal U,S^{-1}-I,\mathcal H/g)
                   \le C S_{\mathcal B}(v_\ell).
\end{equation}
For the first derivatives the right side is replaced by the norm of
the increment, and for the second derivatives by the product of the
increment norms. One can take an integral or an exponential time
weight on one increment with the corresponding change on the left.
\end{lemma}

\begin{proof}
The absolute Fourier coefficients of $p_i$ are bounded by
$C\la q\ra^{a_1}|\widehat\beta_q|/\delta$. Thus the sum with
weight $\la q\ra^2$ of the suprema over $i$ and time is bounded
by $C S_{\mathcal B}(v_\ell)$, by \eqref{eq:avcoeff} and
Lemma~\ref{lem:comp}. Here we may apply the composition bound
when only $\mathcal B$ smallness is assumed, since $a_2>2m+1$.
The same majorant estimate holds for $\exp(p_i)-1$ by its power
series and $\la q+j\ra^2\le2\la q\ra^2\la j\ra^2$.
This proves the bound for $\mathcal U$ and allows a Neumann series
on the annulus for $S^{-1}$.

To prove the estimate on $\mathcal H$, use first a column with
$||i|^2/\nu-1|\le b_*/2$ and omit $P_a$ in \eqref{eq:SU}.
Write $b_i=\exp(p_i)$ and $\beta_i^g$ for the sum of the modes
in $\mathcal D_i$ of $\beta$. Then
$-2\mathrm i\, i\cdot\nabla b_i=\nu\beta_i^g b_i$, so the unprojected
column of $\mathcal H$ is
\begin{equation}\label{eq:gaugeerr}
 \varphi_i\left[-(|i|^2/\nu-1)(b_i-1)
           +(\beta-\beta_i^g)b_i-\nu^{-1}A b_i\right].
\end{equation}
For $q\notin\mathcal D_i$, $q\ne0$, \eqref{eq:qdivisor} gives
$\delta\le 2C_0\la q\ra^{a_1}g_i$, and
$\widehat\beta(0)=0$. Thus the second term divided by $g_i$
has the required summable majorant. The first and last terms do
also since $\nu^{-1}\le2g_i$ and the majorant for $b_i-1$ has
two moments.

For the projection error the discarded offsets have $|q|\ge c_*\sqrt\nu$.
There the coefficient multiplier of $\mathcal A-I$ on $\varphi_{i+q}$
is bounded by $C|q|^2/\nu$. Thus the discarded part of
$\varphi_i(b_i-1)$, with or without this multiplier, costs
$C S_{\mathcal B}(v_\ell)/\nu$ in $S_{\rm c}$. This suffices also
in the product with $\beta$. On the outer part of the annulus
$\mathcal H\varphi_i=\beta\varphi_i$ and $g_i>b_*/2$. All columns of the final
operator have output in $1/4\le r\le4$ by the supports.

For derivatives, the substitutions defining $\beta/\delta$ have
uniformly bounded first and second derivatives in $\mathcal B$,
by the mean derivative formula, projection and the algebra bound.
Their derivatives have zero spatial mean. Differentiate the same
absolutely convergent series and \eqref{eq:gaugeerr}. The support
conditions on the offsets are independent of $v_\ell$, and the
majorants remain valid with one factor replaced by each increment.
Putting the desired time norm on that factor proves the last assertion.
\end{proof}

\subsection{The equation after the phase change}
From here through the end of the construction, we denote by $Z=(w,v)$
the unknown after the phase substitution. The original fields are
\begin{equation}\label{eq:realchange}
 v^\circ=S(v_\ell)v,\qquad
 z=\left(w+\kappa v^\circ+\mathcal T(v^\circ),v^\circ\right).
\end{equation}
In particular $v^\circ_o=v_o$, $v^\circ_\ell=v_\ell$.
The inverse uses the same low field. By Lemma~\ref{lem:gauge}
both maps are uniformly smooth to first order on small balls
in $H^s$ and $H^{s-2}$, since these spaces embed into $\mathcal B$.
At the endpoint take $S=I$ throughout.

In the interior use a superscript $\circ$ on the terms
\eqref{eq:arPhi}--\eqref{eq:arG} for evaluation at $(w,v^\circ)$.
We have $G_D^\circ=G_D$. Define
\begin{equation}\label{eq:ell}
 L_\ell=\Lambda^{-1}\left[-\mathcal A(c w_\ell+d v_\ell)
       +\nu^{-1}P_\ell Vg_\kappa(w+\mathcal T(v^\circ),v^\circ)\right].
\end{equation}
Then $v_\ell'=L_\ell$ since $P_\ell\mathcal T=0$.
After the substitution the fast and diffusion sources of
\eqref{eq:pairforce} are $F^\circ,G_D$. The regular source becomes
\begin{equation}\label{eq:gaugereg}
 \begin{aligned}
 G_{\rm new}={}&\diag(1,S^{-1})\Big[
     G^\circ+B\mathcal H v_a+\nu^{-1}J_\kappa e_2\mathcal U v_a
                  -e_2\D\mathcal U(v_\ell)[L_\ell]v_a\\
     &\qquad +e_2\mathcal U
      \big(c\mathcal A w+d(\mathcal A-I)v
                     -\nu^{-1}VJ_\kappa Z-\mathcal A VG_D\big)\Big].
 \end{aligned}
\end{equation}
Indeed the second column of $M(r)$ yields the change
$-de_2\mathcal U v_a-B(\mathcal A-I)\mathcal U v_a+
\nu^{-1}J_\kappa e_2\mathcal U v_a$. Combining the middle term with
$B\beta S v_a$ gives $B\mathcal H v_a$. The time derivative of
$v^\circ$ is $Sv'+\D\mathcal U[L_\ell]v_a$. On moving the action
of $S$ on the linear slow equation and $\mathcal A V G_D$
to the right, we obtain the last line of \eqref{eq:gaugereg},
including the contribution of $-d\mathcal U v_a$.

The estimate on $\mathcal H/g$ now applies directly to the second
term of \eqref{eq:gaugereg}. We shall also use
\begin{equation}\label{eq:Agauge}
 (\mathcal A-I)S v_a=(\mathcal A-I)v_a-\mathcal H v_a+\beta S v_a .
\end{equation}
When this appears in \eqref{eq:arG} it has another coefficient of
size $O(\delta)$. Hence the last term has coefficient of order
$\delta^2\le C/\nu$.
\section{Construction by backward histories}\label{sec:histories}

We extend the nonlinear terms without changing the distance factor
in \eqref{eq:gaugeerr}. The additional constraint on the extension
concerns $E$ in \eqref{eq:arF}. It is small on the branch and need
not be small enough on an arbitrary history. We will restrict this
coefficient separately, then prove that the resulting graph satisfies
the original equations.

\subsection{An extension of the reaction and the other sources}
Fix a small $R_1>0$ independently of the two scales and let $j_*=s-2$.
For an even positive sequence $b_k$ write
$(\chi_b z)^{\wedge}_k=b_k\chi(\widehat z_k/b_k)$. Here
$\chi$ is a smooth radial map on $\C=\R^2$, equal to identity on
the unit disk and zero outside the disk of radius two, with
$|\chi(y)|\le|y|$. Use the same real multiplier of $y$ on conjugate
pairs. In the nonlinear sources only use
\begin{equation}\label{eq:clip}
 \begin{gathered}
 b_k=R_1\la k\ra^{-s},\qquad W=\chi_b w,\qquad V_1=\chi_b v,\\
 Y=\begin{cases}
 \chi_{(m+\rho)b} E(W,(V_1)_o),&\text{interior},\\
 \chi_{mb}(W-l V_1),&\text{endpoint}.
 \end{cases}
 \end{gathered}
\end{equation}
Sequence products use $(mb)_k=m_k b_k$.
In the interior use $W,V_1$ in place of $w,v$ in all the sources
$F^\circ,G_{\rm new},G_D$ of \eqref{eq:arPhi}--\eqref{eq:arG}
and \eqref{eq:gaugereg}, with $Y$ in place of $E$ in \eqref{eq:arF}.
In particular the transformed annular input is
$V_a^\circ=S((V_1)_\ell)(V_1)_a$. At the endpoint use
\eqref{eq:endN} at $W,V_1$ with $Y^2$ in place of $(w-lv)^2$.
Denote the resulting sources by $\mathcal P_e=(F_e,G_e,G_{D,e})$,
omitting the last one at the endpoint.

Every first derivative of clipping is bounded on the real Fourier
pairs by a common constant. We have
\begin{equation}\label{eq:smallY}
 \begin{aligned}
 S_{X_s}(W,V_1,Y)&\le C R_1,\qquad
 S_{X_{j_*}}((V_1)_a)\le C R_1/\nu,\\
 S_{X_{j_*}}(Y)&\le
 \begin{cases}
 C R_1\rho,&\text{interior},\\
 C R_1/\nu,&\text{endpoint}.
 \end{cases}
 \end{aligned}
\end{equation}
Here and below a norm of several fields denotes the sum of their norms.
In particular the sources themselves have unweighted $S_{X_s}$ bound
$C R_1^2$ by Lemma~\ref{lem:comp}. In $G_{D,e}$ the factor $r$ of
\eqref{eq:pairforce} is outside the source.

We give the bounds for the extension in some detail. For the
contraction we work two derivatives below the prescribed order and
also use $\mathcal B$ from \eqref{eq:weightL}. In the latter space
the changes of the phases are controlled by the variation itself.
Write $e_\sigma=e^{\sigma\tau}$.

\begin{lemma}\label{lem:extension}
For histories in the norms of Lemma~\ref{lem:green} and
\eqref{eq:sigma}, formal first derivatives and differences satisfy
\begin{equation}\label{eq:weakder}
 \mathcal F_{X,\sigma}(\delta\mathcal P_e)
       \le C R_1\mathcal N_{X,\sigma}(\delta Z),
       \qquad X=X_{j_*},\ \mathcal B .
\end{equation}
For values we have
\begin{equation}\label{eq:strongval}
 \mathcal F_{s,\sigma}(\mathcal P_e)\le C R_1\mathcal N_{s,\sigma}(Z).
\end{equation}
\end{lemma}

\begin{proof}
First we verify the derivative estimate in the interior, separating
the annular inputs. We then give the Sobolev estimate and treat the
endpoint. Differences follow by integration along segments.

\smallskip\noindent\textbf{Step 1. Inputs off the annulus and fast inputs.}
In \eqref{eq:weakder} the increment in $w,v_o$ has its full time
integral since $h_k=1$ and $g_k\ge b_*$ off the annulus. In either
space $X$ we may put both the time norm and exponential on such
an increment. Smooth factors and their derivatives are bounded
in unweighted $S_{X_s}$ by Lemma~\ref{lem:comp}, with the factor
$R_1$ for those vanishing at zero. They act by multiplication on
$X$ by the algebra estimate, since $X_s$ embeds into both spaces.
Clipping derivatives act diagonally on the real Fourier pairs with
uniform bounds. In $G_{\rm new}$ all occurrences of $\mathcal A$
are bounded multipliers on the contributing modes, in particular
inside $\mathcal U$.

For a derivative on an operator of \eqref{eq:colbound} use
\eqref{eq:col} and the embedding $X_{j_*}\subset\mathcal B$.
This places the time norm on the low input increment and uses
the unweighted supremum on the annular factor. The same argument
works for $\D\mathcal U[L_\ell]$ by the second derivative estimate.
In fact at clipped inputs
\begin{equation}\label{eq:ellsize}
 S_{\mathcal B}(L_\ell)\le C R_1/\nu,\qquad
 S_{\rm c}(\D\mathcal U[L_\ell])\le C R_1/\nu .
\end{equation}
This follows from \eqref{eq:ell} since $X_s$ embeds into
$\ell^1(\la k\ra^{a_2+2})$. For an increment in $w,v_o$ even
the bound on $P_\ell\mathcal A$ without the gain $1/\nu$ suffices.
Every product in the derivative retains a factor $C R_1$ by
quadratic vanishing, including the subtraction of the linear part
in \eqref{eq:arG}. These estimates apply to the unweighted source
values in $S_{X_s}$ as well, using \eqref{eq:col} with that norm.

\smallskip\noindent\textbf{Step 2. The annular slow input.}
Write $b_a=(V_1)_a$ in this proof. A variation here leaves
$W,(V_1)_o,Y,\mathcal C,\zeta,\beta,\mathcal U,\mathcal H$ fixed.
It suffices to bound each derivative by $C R_1$ on the sequence
$(g_i|\widehat{\delta v}_i|)_i$ in $X$, with the time norm on
the variation. In particular a factor $1/\nu$ or $\rho$ will
suffice by $g_i\ge\rho$.

In \eqref{eq:arF} the products $Y S b_a$ and $Q(S b_a)^2$
retain $Y$ or $S b_a$ after differentiation. These have bounds
$C R_1\rho$ in $S_{X_{j_*}}$, hence also in $S_{\mathcal B}$,
by \eqref{eq:smallY} and \eqref{eq:col}. The term $G_D$
has no annular slow input. In \eqref{eq:arG} we check the
following terms.
\begin{itemize}
\item In $(\mathcal A-I)S b_a$ use \eqref{eq:Agauge}. The
multipliers of the first two terms there cost $C g_i$ on input
$i$ by \eqref{eq:colbound}. The last term carries $\beta$, and
the coefficient of the product in \eqref{eq:arG} supplies another
factor $O(\delta)$.
\item In the commutator, on the contributing modes $i,k$ one has
$|r_k-r_i|\le C|k-i|/\sqrt\nu$, where $r_k=|k|^2/\nu$.
Consequently the matrix of $[\mathcal A,\mathcal C]$ has
$S_{\rm c}$ bound $C R_1\delta/\sqrt\nu\le C R_1/\nu$.
Apply this estimate before or after composing with $S$ on the input.
\item The term containing $\mathcal C P_a\mathcal A\mathcal T$
has two factors of $\mathcal C$. In the term with
$\D\mathcal C$ the low input with $\mathcal A$ has $S_{X_{j_*}}$
norm at most $C R_1/\nu$. In the last line of \eqref{eq:arG}
use $\nu^{-1}$ and the subtraction of the linear part.
\end{itemize}
For the new terms of \eqref{eq:gaugereg} use the estimate on
$\mathcal H/g$, \eqref{eq:ellsize} and the factor $\nu^{-1}$
on the only part of $L_\ell$ depending on $v_a$. In the last line
the direct multiplier on $v_a$ is $d(\mathcal A-I)$ up to
$O(\nu^{-1})$. Thus \eqref{eq:weakder} holds.

\smallskip\noindent\textbf{Step 3. Sobolev values in the interior.}
Write $M=\mathcal N_{s,\sigma}(Z)$ and
$[b]=(S_s+I_s)(e_\sigma b)$. We have
\begin{equation}\label{eq:valueI}
 \begin{aligned}
 [W]+[(V_1)_o]+[Y]&\le C M,&
 [S b_a]&\le C M/\rho,\\
 [\mathcal H b_a]&\le C R_1 M,&
 \delta[(\mathcal A-I)S b_a]&\le C (R_1+\delta) M .
 \end{aligned}
\end{equation}
Indeed $E$ uses only $W,(V_1)_o$, and all the operations in
\eqref{eq:annE} obey Lemma~\ref{lem:comp} and \eqref{eq:tame}.
The brackets of $\mathcal C,\zeta$ are at most $C\delta M$.
For the annular estimates use \eqref{eq:col}--\eqref{eq:colbound}
and \eqref{eq:Agauge}, with $\delta^2/\rho\le C$.
When the spatial weight is on $\beta$ in
$\delta\beta S b_a$ we use $[\beta]\le C\delta M$.
When it is on $S b_a$ we in fact obtain
$C R_1\delta^2 M/\rho\le C R_1 M$ for this term.

For $Y S b_a$ take $S_{\ell^1}(Y)\le C R_1\rho$
when the spatial weight is on $S b_a$. In $Q(S b_a)^2$ use
$S_{\ell^1}(S b_a)\le C R_1/\nu$ on at least one copy.
The coefficient $Q$ is its smooth value at zero plus a term
with bracket $O(M/\rho)$. This gives $C R_1 M$ for
\eqref{eq:arF} and the same bound holds directly for $G_{D,e}$.

For \eqref{eq:arG}, when the spatial weight is on the annular
input use Step~2 with $g_i$ times that input, taking the full
bracket on the input. All matrices in \eqref{eq:colbound}
act on comparable frequencies, so no further splitting of the
spatial weight is needed inside them. When the weight is on a
coefficient built from $W,(V_1)_o$ take its full bracket and
the unweighted $S_{\ell^1}$ bounds on the other factors. For the
last line of \eqref{eq:arG} the prefactor $1/\nu$ allows the
cost $1/\rho$ on any input. These estimates also give $C R_1 M$
for the new terms in \eqref{eq:gaugereg}, using
\eqref{eq:ellsize} when the input is $b_a$. This proves
\eqref{eq:strongval} in the interior.

\smallskip\noindent\textbf{Step 4. Endpoint.}
Here the ordinary source has factor $1/\nu$, and the derivative
of $B_2 Y^2$ retains $Y$, of size $C R_1/\nu$ in $S_{X_{j_*}}$.
This proves \eqref{eq:weakder} since $h_k,g_k\ge c_*/\nu$.
For values all brackets cost at most $C M/\rho_*$ after subtracting
constant terms. At least one copy of $Y$ in the quadratic source
supplies $C R_1/\nu$ in unweighted $S_{\ell^1}$. This proves
\eqref{eq:strongval} at the endpoint.
\end{proof}

\subsection{The fixed point and its derivative}
We prescribe $Pv(0)=p$ in the new variables. Lemmas~\ref{lem:green}
and~\ref{lem:extension} give a contraction in
$\mathcal N_{X_{j_*},\sigma}$ for all sufficiently small $R_1$, using
continuous Fourier coefficients. The space is complete by
completeness of the scalar time norms on each mode. The integral
equations hold coefficientwise, all nonlinear sums converge absolutely,
and the equations give continuous derivatives of the coefficients.
Write $\Gamma_e(p)$ for the terminal value in coordinates $Z=(w,v)$.
We have
\begin{equation}\label{eq:weakgraph}
 \mathcal N_{X_{j_*},\sigma}(Z_1-Z_2)\le C\|p_1-p_2\|_{X_{j_*}}
 \qquad (|\sigma-\sigma_0|\le3\eta\rho_*).
\end{equation}
The fixed points are independent of the weight by nesting and uniqueness.
Translating the history to an earlier terminal time therefore gives
the history for its projected slow value at that time.

For fixed parameters $\Gamma_e$ is $C^1$ into $X_{j_*}$.
We justify this since the clipping radii tend to zero as $|k|\to\infty$.
We solve the differentiated integral equation by contraction on the whole
space of variations using \eqref{eq:weakder}. Its solution satisfies
\eqref{eq:weakgraph} with $\dot p$ in place of $p_1-p_2$.
We choose a slightly larger weight exponent for the Taylor remainder than
for the increments. The contribution of times $\tau<-T$ to the
source norm of the divided differences and linearizations is bounded by
$C_{\nu,\eps}e^{-(\sigma_{\rm larger}-\sigma_{\rm smaller})T}$.
This follows directly from the two weighted norms and the Lipschitz
estimates.

On $[-T,0]$ the histories of increments divided by
$\|p_1-p_2\|_{X_{j_*}}$ and the linearized histories have uniformly
small tails in $X_{j_*}$. To see this, at large $|k|$ the entire
block is integrated forward. For fixed parameters the weighted kernel
for $F,G$ has integral $O_{\nu,\eps}(\la k\ra^{-2})$. For $rG_D$ the integral is only $O(1)$, but in
\eqref{eq:arPhi} a variation on the scalar factor leaves a clipped
input in $X_s$. The variation on the input itself is diagonal with
coefficient $O(R_1)$, so this term can be absorbed on each large mode
in the weighted supremum. This gives the asserted tail bound.

Uniform smallness of these tails is preserved through first clipping
derivatives and multiplications by coefficients bounded in $X_s$.
For the latter fact split the convolution into finite offsets and the
tail, using $s>j_*$. Thus on this interval one can first discard a
uniformly small tail in the divided remainders, and then use ordinary
differentiability on finite sets of coefficients. The matrices in \eqref{eq:SU} use only finitely many inputs and
outputs for fixed parameters and are smooth functions of those inputs. Absorbing the linearized contraction proves
differentiability. Applying the same argument to the linearized solution
at varying base inputs gives continuity of the derivative, since the
space of terminal parameters is finite-dimensional.

We record the value bounds and a weaker unweighted bound used only
to estimate tails of differentiated products.
\begin{lemma}\label{lem:values}
For the history at $p$ and \eqref{eq:sigma},
\begin{equation}\label{eq:values}
 \mathcal N_{s,\sigma}(Z)\le C\|p\|_s,\qquad
 \|\Gamma_e(p)-J_0p\|_s\le C R_1\|p\|_s .
\end{equation}
On the entire history,
\begin{equation}\label{eq:poly}
 S_s(W,V_1,Y)\le C R_1\nu^{m/4}.
\end{equation}
\end{lemma}

\begin{proof}
Starting at the linear lift history, successive iterates satisfy
$M_{\rm next}\le C\|p\|_s+C R_1 M$ for
$M=\mathcal N_{s,\sigma}(Z)$ by \eqref{eq:strongval}. Pass to the
limit coefficientwise, using lower semicontinuity of the time norms. The linear estimate applied to the correction gives
the second bound of \eqref{eq:values}.

For \eqref{eq:poly} use the $\ell^2$ norm $B_M$ with weights
\eqref{eq:cap} for $j=s$, $l=m+4$. For finite $M$ the unweighted
$S_{B_M}$ norms of the clipped fields are finite by \eqref{eq:smallY}.
On $r\le R_*$ for a sufficiently large constant $R_*$ they cost
$C R_1\nu^{m/4}$ by counting the modes. On $r>R_*$ the unweighted
forward kernels used in Step~2 of Lemma~\ref{lem:green} have bounded
integrals for all three sources $F,G,G_D$, including their prefactors.
There is no past homogeneous term by the weighted history condition.
Thus on those modes the $S_{B_M}$ norm of $Z$
is at most $C R_1 S_{B_M}(W,V_1)$ by the quadratic source bounds.
Here $Y$ costs at most $C S_{B_M}(W,V_1)$ by \eqref{eq:clip} and
Lemma~\ref{lem:comp}. Clipping cannot enlarge individual coefficients,
so we absorb the last contribution and let $M\to\infty$.
\end{proof}

\subsection{Restriction to the original reaction}
For $\|p\|_s\le R$ with $R$ sufficiently small compared to $R_1$,
both primary clips are inactive at the terminal time with a strict
margin by \eqref{eq:values}. From the projected slow equation in the
new time and \eqref{eq:weakgraph},
\begin{equation}\label{eq:Zprime}
 \|p'\|_{X_{s-2}}+\|Z'\|_{X_{s-2}}\le C\nu^{-1}\|p\|_s .
\end{equation}
Indeed the slow equation for $v^\circ$ has only $\mathcal A$ and
$\nu^{-1}$ on the right before division by $\Lambda$, since the
secondary clip affects only the fast source. Thus
$\|(v^\circ)'\|_{X_{s-2}}\le C\|p\|_s/\nu$ by \eqref{eq:values}.
The same is true for $v'$ by Lemma~\ref{lem:gauge}, applied to
$v=S(v^\circ_\ell)^{-1}v^\circ$. For the second bound use translation
and $Z'=\D\Gamma_e(p)p'$ from the left at time zero.

Write $y=w+\mathcal T(v^\circ)-\mathsf H(v^\circ)$. In the interior let
$f_e(w,v)$ be $f(w+\mathcal T(v^\circ)+\kappa v^\circ,v^\circ)$
with $E$ replaced by $Y$ in \eqref{eq:annE}, that is, add
$(Y-E)v^\circ_a$. Only this change remains
where $W=w,V_1=v$. At the endpoint put
$f_e=-a_0(w-lv)+B_2(w,v)Y^2$. The equation for $w+\mathcal T$
and \eqref{eq:Zprime} give
\[
 \|f_e(w,v)\|_{X_{s-2}}\le C\eps\|p\|_s .
\]
At $w_*=\mathsf H(v^\circ)-\mathcal T(v^\circ)$ the secondary clip is inactive.
In the interior we use the decomposition
\begin{equation}\label{eq:pointE}
 \begin{gathered}
 E(w_*,v_o)=E_0+E_1,\qquad \|E_0\|_{X_s}\le C\rho\|p\|_s,\\
 \|E_1\|_{X_s}+\nu\|E_1\|_{X_{s-2}}\le C\|p\|_s .
 \end{gathered}
\end{equation}
Indeed replacing $v^\circ,v_o$ by $v_\ell$ and dropping $\mathcal T$ costs
$C\|p\|_s/\nu$ in the lower norm and $C\|p\|_s$ in the higher norm by
\eqref{eq:values} and the Fourier supports. If the correction
\eqref{eq:avcoeff} is used, take $E_0=0$ and apply
\eqref{eq:avidentity}, where $I-P_\ell$ gains $C/\nu$ in the lower
norm. Otherwise take $E_0=\Omega_\theta(v_\ell)$ and use the
$O(\rho)$ bound with all fixed derivatives. Thus
$|\widehat E_k|\le C(\rho+m_k)\la k\ra^{-s}\|p\|_s$, giving strict
inactivity for small $R$ even when $\nu\rho$ is unbounded.
At the endpoint the argument of the secondary clip is zero at $w_*$.

Consequently $f_e(w_*,v)=0$. Apart from $-a_0(w-w_*)$ the difference
of $f_e$ at these two points has $X_{s-2}$ norm at most
$C R_1\|w-w_*\|_{X_{s-2}}$ by the product rule and the bounded
diagonal clipping derivative. We obtain
\begin{equation}\label{eq:pointy}
 \|y\|_{X_{s-2}}\le C\eps\|p\|_s,\qquad
 \|y\|_{X_s}\le C\|p\|_s .
\end{equation}
Since $\eps=\theta/\nu$ and $\theta$ is bounded, \eqref{eq:pointE}
also holds at $w$, adding the difference to $E_1$. At the endpoint \eqref{eq:pointy} applies to
the clipping argument itself. After decreasing $R$, every input
has modulus at most half its clipping radius. For fixed parameters
these inequalities persist on an $H^s$ neighborhood since $m_k\ge1/\nu$.

At this stage we have a parametrization in $p=Pv$.
The projected equation for $p$ in physical time is $C^1$
by the equation for $v^\circ$, \eqref{eq:realchange} and weak
differentiability of $\Gamma_e$. In the time derivative of
$S(v^\circ_\ell)^{-1}$ both the base point $v^\circ_\ell$ and the
direction $(v^\circ_\ell)'$ lie in the finite-dimensional low subspace.
The translated histories give its backward solutions locally
inside the chart after converting time. By uniqueness
of the projected equation, the lift of every short forward solution
is part of the backward history ending at its final point. Such a
lift solves the original PDE, since the coefficient equations imply
the mild equation, for instance first in $H^{s-m-3}$ by absolute
summation. Uniqueness there and continuation prove local invariance.

For fixed parameters the lift is $C^1$ into $H^s$. Near an interior
point we solve the projected equation backward on a common short
interval. We then evolve the earlier lift forward in physical time,
using the $C^1$
dependence of the positive-time map from $H^{s-m-3}$ into $H^s$
along this solution. For this last fact the mild equation on the
lower Sobolev algebra gives $C^1$ dependence there. The heat kernel
of $D$ gains one derivative at cost $C(1+t^{-1/2})$. The integral
and differentiated integral therefore gain one derivative on each
later interval. Iteration on finitely many nested intervals gives the
assertion. We next prove bounds independent of the parameters. These
will allow us to replace $p$ by the required coordinate $Pv^\circ$.
\section{Uniform slopes in the Sobolev norm}\label{sec:slopes}

In a derivative of $Y(V_1)_a$ the high frequency can be in the
background $(V_1)_a$ and the low one in the variation of $Y$.
The former may have a large weighted time integral. The endpoint
term $Y^2$ presents a similar difficulty. We prove that the low
variation of $Y$ is small where these terms are needed.

\begin{prop}\label{prop:slopes}
In the $(w,v)$ coordinates, after restriction to a sufficiently small
fixed ball, the lift satisfies, for $j=s-2,s$,
\begin{equation}\label{eq:slope}
 \|(\D\Gamma_e(p)-J_0)\dot p\|_j\le C R_1\|\dot p\|_j .
\end{equation}
Moreover for $y=w+\mathcal T(v^\circ)-\mathsf H(v^\circ)$ on the graph,
\begin{equation}\label{eq:defectD}
 \|\D y(p)\dot p\|_{s-2}\le C\nu^{-1}\|\dot p\|_s.
\end{equation}
The constants in \eqref{eq:slope} are independent of sufficiently small
$R_1$, with the lower bound on $\nu$ allowed to depend on $R_1$.
\end{prop}

\subsection{A low-frequency part of the differentiated history}
We fix $\sigma=\sigma_0$ and an input direction with $\|\dot p\|_j\le1$,
denote the differentiated history by $\dot Z$, and reserve primes on
time-dependent fields for time derivatives. Then
$\mathcal N_{X_{j_*},\sigma}(\dot Z)\le C$ by \eqref{eq:weakgraph}.
For
\[
 K=\nu^{1/3},\qquad P_K^x=\mathbf1_{\{|k|\le K\}},\qquad
 \mu=(1+K^2)/\nu
\]
let $U=(U_w,U_v)$ solve the differentiated extended equation projected
onto $P_K^x$, with $U_v(0)=P_K^x\dot p$. Thus the coefficients are
evaluated on the full history $Z$, the input of the derivative is $U$,
and its output is projected. We denote by $\delta_U$ the variation of a
function of the fields in the direction $U$, and write
$Z_{\rm rem}=\dot Z-U$ for the remainder throughout the proof.

\begin{lemma}\label{lem:low}
There is a fixed $C_0$ such that
\begin{align}
 S_{X_{j_*}}(e^{C_0\mu\tau}U)&\le C,\label{eq:lowwt}\\
 (S_{\mathcal B}+I_{\mathcal B})(e^{\sigma\tau} Z_{\rm rem})&\le C\nu K^{-m-6}.
                                                            \label{eq:remwt}
\end{align}
Fix $T=L_0\log\nu$ with $L_0$ sufficiently large. For small terminal
$\|p\|_s\le R$ write $(w_L,v_L)=P_K^x Z$ and use
$X=X_{s-6}$ in this lemma. On $[-T,0]$ we have
\begin{equation}\label{eq:Ylow}
 \begin{gathered}
 S_X\big(v_L',U_v',w_L-\mathsf H(v_L),
        U_w-\mathsf H'(v_L)U_v\big)\le C/\nu,\\
 S_X(\delta_U Y)\le C\rho\quad\text{in the interior},\qquad
 S_X(\delta_U Y)\le C/\nu\quad\text{at the endpoint}.
 \end{gathered}
\end{equation}
Here $\mathcal B=\ell^1(\la k\ra^{a_2})$ as in \eqref{eq:weightL}.
In particular $m+a_2-j_*=-m-6$.
\end{lemma}

\begin{proof}
We first estimate the projected equation and then use its fast dynamics
on a recent interval.

\smallskip\noindent\textbf{Step 1. Two weights.}
For the projected problem the contraction from \eqref{eq:weakder}
works in $\mathcal N_{X_{j_*},\sigma}$, since projection is contractive.
To prove \eqref{eq:lowwt} integrate the equation for $U_w$ from the
infinite past with the diagonal kernel for $a_0/\theta$, and that for
$U_v$ backward from zero with no diagonal part. In the supremum norm of
\eqref{eq:lowwt} these two operations on the right hand sides have
increment bounds
\[
 C\|U_v\|+C(R_1+\mu)\|U_w\|,\qquad
 \frac{C}{C_0}(\|U_w\|+\|U_v\|),
\]
respectively. Indeed $r\le\mu$, the fast kernel has weighted integral at
most $2\theta/a_0$, and the slow row has size $O(\mu)$, including its
nonlinear derivative. In the interior the terms of
\eqref{eq:arG} outside the last line and the new terms
containing $\mathcal U,\mathcal H$ in \eqref{eq:gaugereg} have no
low output. The term $rG_{D,e}$ has factor $r$. Here $C_0$ is fixed before taking $\nu$ large.
Giving the fast norm a sufficiently small constant weight, then taking
$C_0$ large, gives a contraction. The solution belongs to the original
weighted history space since $C_0\mu<\sigma$, so it is $U$.

Above $K$ the $\mathcal N_{\mathcal B,\sigma}$ norm of $\dot Z$ is
$O(K^{-m-6})$ by summing \eqref{eq:weakgraph}. Below $K$ the equation
for $P_K^x Z_{\rm rem}$ has zero terminal slow datum. Its additional source is the
projection of the nonlinear derivative applied to $(I-P_K^x)\dot Z$.
By \eqref{eq:weakder} this source is bounded in $\mathcal F_{\mathcal B,\sigma}$
by $C R_1 K^{-m-6}$. The same estimate for the unknown part, with its
$\mathcal N_{\mathcal B,\sigma}$ norm in place of $K^{-m-6}$, is absorbed.
This also proves
$\mathcal N_{\mathcal B,\sigma}(Z_{\rm rem})\le C K^{-m-6}$, hence
\eqref{eq:remwt} since the integral weights are at least $c_*/\nu$.

\smallskip\noindent\textbf{Step 2. Clipping on low modes.}
On $[-4T,0]$ all inputs of $W,V_1$ with $|k|\le K$ are strictly inside
their clipping disks. To verify this, the global bounds for the sources
on each such mode are $C R_1^2\la k\ra^{-s}$ for $F_e$ and
$C\mu R_1^2\la k\ra^{-s}$ for the regular forcing, including $rG_{D,e}$
in the interior.
In the unweighted fast coordinate of the linear frame of
Lemma~\ref{lem:green}, forward integration bounds the coefficient by
$C R_1^2\la k\ra^{-s}$. Its past homogeneous term vanishes by the weighted
history condition. The slow source has bound $C\mu R_1^2\la k\ra^{-s}$
by \eqref{eq:proj}, and the slow eigenvalue is $O(\mu)$ for $r\le\mu$.
The latter follows from the simple zero at $r=0$ before the
$O(\nu^{-1})$ perturbation. Integrating backward over $4T$ gives
\[
 \sup_{[-4T,0]}\|P_K^x Z\|_{X_s}
 \le C e^{C\mu T}(\|p\|_s+R_1^2(1+\mu T)).
\]
This is less than $R_1/2$ for our choices. In particular
$\delta_U W=U_w$, $\delta_U V_1=U_v$ on this interval.

\smallskip\noindent\textbf{Step 3. Approach to the branch.}
In the interior put
$F_*(w,v)=f(x,w+\kappa v,v)/\Lambda(v)$, and at the endpoint put
$F_*=-a_0(w-lv)$. Then
\begin{equation}\label{eq:flat}
 F_*(\mathsf H(v),v)=0,\qquad
 (F_*)_w=-a_0 I+O(R_1)
\end{equation}
on the small fields as an operator in $X$. On $[-4T,0]$ we have
\begin{align}
 \|v_L'\|_X+\|U_v'\|_X&\le C/\nu,\notag\\
 \|\theta w_L'-F_*(w_L,v_L)\|_X
  +\|\theta U_w'-\D F_*(w_L,v_L) U\|_X&\le C/\nu .\label{eq:loweq}
\end{align}
Indeed \eqref{eq:lowwt} holds without the weight up to a factor
$e^{4C_0\mu T}$. The projected fields and variations are bounded in
$X_{j_*}$, so their scaled diffusion terms are $O(\nu^{-1})$ in $X$.
In evaluating the nonlinear terms we may replace $W,V_1$ by
$w_L,v_L$ at cost $O(K^{-4})=O(\nu^{-1})$ in $X$ by
Lemma~\ref{lem:comp}. In particular $(V_1)_a$ and $V_a^\circ$
have this small bound. Also $\delta_U(V_1)_a=0$ and
$\delta_U V_a^\circ=\D\mathcal U[U_v](V_1)_a$ is $O(\nu^{-1})$
in $X$ by Lemma~\ref{lem:gauge} and $X\subset\mathcal B$, so the secondary clipping in
\eqref{eq:arF} is immaterial here. For the remaining low inputs
\eqref{eq:arF} and the linear terms give exactly the reaction
$F_*$ and its derivative. At the endpoint the discarded quadratic
term and its variation contain $Y=O(\nu^{-1})$ by \eqref{eq:smallY}.
Removing the output projection from $F_*$ and its variation costs
$O(K^{-4})$ by boundedness in $X_{j_*}$. This proves \eqref{eq:loweq}.

Set $y_L=w_L-\mathsf H(v_L)$ and $Y_L=U_w-\mathsf H'(v_L)U_v$.
By \eqref{eq:flat}--\eqref{eq:loweq}, the equations for
$\theta y_L'+a_0 y_L$ and $\theta Y_L'+a_0 Y_L$ have right sides
bounded in $X$, respectively, by
\[
 C/\nu+C R_1\|y_L\|_X,\qquad
 C/\nu+C R_1\|Y_L\|_X+C\|y_L\|_X.
\]
For the second estimate differentiate the identity in \eqref{eq:flat}
and compare the derivative at $w_L$ with that at $\mathsf H(v_L)$.
Convolution first for $y_L$ and then for $Y_L$, or Gronwall's inequality,
bounds the sum of their norms by
$C(\nu^{-1}+e^{-c_*(\tau+4T)/\theta})$. On $[-T,0]$ this is $O(\nu^{-1})$
for large $L_0$.
This already gives the endpoint estimate for $\delta_U Y$. In the
interior evaluate $\D E$ instead at $(\mathsf H(v_L),v_L)$ in the
direction $(\mathsf H'(v_L)U_v,U_v)$. The error is $O(\nu^{-1})$
in $X$ by the estimates just proved and the $K^{-4}$ tail bound.
The resulting derivative is that of the left side of
\eqref{eq:avidentity} at $v_L$ in direction $U_v$.
It is $O(\rho)$ if the change is trivial. Otherwise the right
side has the projection $I-P_\ell$, which gains $C/\nu$ in $X$
from two higher orders, also for the derivative. Applying the bounded
diagonal derivative of the secondary clip proves \eqref{eq:Ylow}.
\end{proof}

\subsection{The weighted Sobolev estimate}
In \eqref{eq:weakder} we estimated increments in $X_{s-2}$ and
$\mathcal B$, and in \eqref{eq:strongval} we estimated values at
Sobolev order $s$. For the differentiated history we need
\eqref{eq:capest} at both orders $s-2$ and $s$. When the spatial
weight falls on a background factor, we use the splitting of
Lemma~\ref{lem:low} to compensate for the factor $\nu^{1+m/4}$
in \eqref{eq:rough}.

\begin{lemma}\label{lem:capest}
For $j=s-2,s$, $\|\dot p\|_j\le1$ and $\sigma=\sigma_0$ we have
\begin{equation}\label{eq:capest}
 \mathcal N_{j,\sigma}(\dot Z)\le C,\qquad
 \mathcal F_{j,\sigma}(\delta_{\dot Z}\mathcal P_e)\le C R_1 .
\end{equation}
\end{lemma}

\begin{proof}
We first give the general product bounds, then estimate the low part
and the remainder. For justification of finiteness we can use throughout
the $\ell^2$ norm $B_M$ with weights \eqref{eq:cap} for the stated $j$
and $l=m+4$, and let $M\to\infty$ at the end. The norm in
\eqref{eq:weakgraph} controls these norms for fixed $M$. All product
bounds below are uniform in $M$.

\smallskip\noindent\textbf{Step 1. Assigning the spatial weight.}
Let $Z_1$ denote an arbitrary variation. When the spatial weight in
\eqref{eq:tame} is on $Z_1$, all products in the derivative cost at
most
\begin{equation}\label{eq:onvar}
 C R_1\mathcal N_{B_M,\sigma}(Z_1).
\end{equation}
Indeed the estimates of Lemma~\ref{lem:extension} use summable
convolution majorants in this case. Clipping acts on each real
Fourier pair separately. Scalar means and projections are bounded
by inserting the projection in the absolute convolution.
In the operators of Lemma~\ref{lem:gauge} we always assign the
spatial weight to the annular input as in \eqref{eq:col}. Thus a
variation of the matrix itself uses only a $\mathcal B$ norm on
the varying low argument.

For all terms with the spatial weight on a background factor,
on any subinterval we have the rough bound
\begin{equation}\label{eq:rough}
 C R_1 \nu^{1+m/4}\mathcal N_{\mathcal B,\sigma}(Z_1).
\end{equation}
We apply \eqref{eq:poly} to that factor in the unweighted Sobolev norm
and the unweighted $S_{\mathcal B}$ bounds on the other coefficients.
Smooth factors have the same polynomial bound after separating
off their value at zero. For the time integral on the variation
allow a factor $C\nu$ from the integral weights. These rules also
give \eqref{eq:rough} if the weight is on the input to a matrix
being varied. Indeed \eqref{eq:colbound} and its differentiated
bounds take the full time norm on the increment in $\mathcal B$.
Here the multiplier $P_\ell\mathcal A$ in \eqref{eq:ell} is bounded.

\smallskip\noindent\textbf{Step 2. The projected solution.}
Write $\mathcal D=\mathcal N_{B_M,\sigma}(U)$.
Before $-T$ the bound in \eqref{eq:rough} with $Z_1=U$ is at most
$C R_1\nu^{1+m/4}e^{-(\sigma-C_0\mu)T}$ by \eqref{eq:lowwt} and
the projected slow equation, so it is $O(R_1)$ for large $L_0$.
On $[-T,0]$ one has $S_{\mathcal B}(U)\le C$ and
$S_{\mathcal B}(U_v')\le C/\nu$ by \eqref{eq:Ylow}. We prove that the
terms with spatial weight on the background cost $C R_1$ there.
In each such term take the exponential weight on the background.
We use the value estimates \eqref{eq:values} in the corresponding
time norms.

In the interior every nonconstant coefficient built from $W,(V_1)_o$
alone has bracket \eqref{eq:valueI} bounded by $C R_1$ after
subtracting its value at zero. Thus products using only these
fields have the required estimate. For the other terms consider
the following possibilities.
\begin{itemize}
\item In $Y V_a^\circ$ the variation on $Y$ has
$S_{\mathcal B}(\delta_U Y)\le C\rho$ by \eqref{eq:Ylow}. With
spatial weight on $V_a^\circ$, use its weighted supremum to obtain
$C R_1(1+T)\rho$. With the weight inside the variation of $Y$
the background coefficients there use only $W,(V_1)_o$. For the
variation on $V_a^\circ$ use
\[
 \delta_U V_a^\circ=\D\mathcal U[U_v](V_1)_a,\qquad
 S_{\rm c}(\D\mathcal U[U_v])\le C .
\]
Thus $\delta_U V_a^\circ$ has the same weighted supremum bound
$C R_1$ in $S_s$ and unweighted bound $C R_1/\nu$ in
$S_{\mathcal B}$ as $V_a^\circ$. Use
$S_{\mathcal B}(Y)\le C R_1\rho$ or the full bracket on $Y$.
In the quadratic product with $Q$ at least one annular factor
can be used in $S_{\mathcal B}$, allowing the length $T$.
\item In $G^\circ$ all terms carry $\delta$ or $1/\nu$, also
after differentiation. Use just the weighted supremum on a
background factor and the length $T$. This costs
$C R_1\delta(1+T)$, since all the multipliers in the commutator
are bounded on their supports.
\item In \eqref{eq:gaugereg} a variation on $\mathcal H$ still
allows the integral with $g_i$ on $(V_1)_a$ by Lemma~\ref{lem:gauge}.
The derivative of $\D\mathcal U[L_\ell]$ has $S_{\rm c}$ bound
$C/\nu$ by \eqref{eq:ellsize} and
$S_{\mathcal B}(\delta_U L_\ell)\le C/\nu$. Indeed
$X_{j_*}$ embeds into $\ell^1(\la k\ra^{a_2+2})$, so
$S_{\mathcal B}(\mathcal A U)\le C/\nu$ by \eqref{eq:lowwt}.
For the last line of \eqref{eq:gaugereg} use the full bracket on
$W$ and on $(\mathcal A-I)(V_1)_a$, and
$S_{\rm c}(\delta_U\mathcal U)\le C$. A direct increment $U$ in
this line is projected out by $\mathcal U$ since it has low support.
The product with $G_{D,e}$ has a factor $\delta$.
If $S^{-1}$ is differentiated, use the value bounds of
Lemma~\ref{lem:extension} on the bracketed expression in
\eqref{eq:gaugereg} and $S_{\rm c}(\delta_U S^{-1})\le C$.
\end{itemize}

At the endpoint the ordinary term has factor $1/\nu$ and
$(\delta_U B_2)Y^2$ retains a copy of $Y$ small in $S_{\mathcal B}$.
For $2B_2Y\,\delta_U Y$ use $S_{\mathcal B}(\delta_U Y)\le C/\nu$.
Here $\delta_U Y$ is a bounded diagonal derivative on
$U_w-lU_v$ on the recent interval. Thus the weighted suprema suffice
with the factor $1+T$ for all background terms at the endpoint.

Together with \eqref{eq:onvar} this bounds the source on $U$ by
$C R_1(1+\mathcal D)$. The projected linear estimate gives
$\mathcal D\le C+C R_1(1+\mathcal D)$, hence $\mathcal D\le C$.

\smallskip\noindent\textbf{Step 3. The full solution.}
For $Z_{\rm rem}$ we use the $\mathcal B$ estimate from Step~1
of Lemma~\ref{lem:low}. The contribution in \eqref{eq:rough} is
at most $C R_1\nu^{1+m/4}K^{-m-6}\le C R_1$.
The remaining term \eqref{eq:onvar} is bounded by
$C R_1(\mathcal N_{B_M,\sigma}(\dot Z)+\mathcal D)$.
Apply the linear estimate to $\dot Z$ and absorb. Passing to the
limit gives both estimates in \eqref{eq:capest}.
\end{proof}

The history $\dot Z$ minus the unforced history for $\dot p$ has
zero terminal slow datum. By \eqref{eq:capest} and the linear
estimate its terminal norm is at most $C R_1$. This proves
\eqref{eq:slope}.
\subsection{The slope relative to the critical branch}\label{sec:dslopes}
It remains to prove \eqref{eq:defectD}. Even at the zero solution,
the error on the last retained mode can have order one in $H^s$.
We use the two fewer derivatives in the target norm to estimate the
diffusion terms on the entire history.

The bracket in \eqref{eq:valueI} uses $I_s$ and can cost a factor
$1/\rho$ on the annulus. In this subsection we work two orders lower
and put
\[
 |a|_{\lambda}=S_{s-2}(e^{\lambda\tau}a),\qquad
 [a]_\sigma=(S_{s-2}+I_{s-2})(e^{\sigma\tau}a),\qquad \sigma=\sigma_0 .
\]
Take $\|\dot p\|_s\le1$. By \eqref{eq:values} and \eqref{eq:capest},
\begin{equation}\label{eq:largeN}
 \mathcal N_{s,\sigma}(Z)\le C R_1,\qquad
 \mathcal N_{s,\sigma}(\dot Z)\le C,\qquad
 [v]_\sigma+[\dot v]_\sigma\le C .
\end{equation}
Indeed $1/g_k\le C\la k\ra^2$, so the integrals with weight $g_k$
in the two history norms control the integrals at order $s-2$ in
these brackets. In particular $[v]_\sigma\le C R_1$.

We will use the following convention in applying \eqref{eq:tame} to
a differentiated expression. In each product the spatial weight goes
on one factor. Bounded diagonal operations between multiplications,
including clipping derivatives, cost only a constant by the same
convolution proof. When the weight is on a coefficient and the
variation needs only an $\mathcal B$ bound, split the variation as in
Lemma~\ref{lem:low}. On $[-T,0]$ we have $S_{\mathcal B}(U)\le C$.
For $Z_{\rm rem}$ on the whole interval and $U$ on $\tau<-T$ we can
instead put the exponential and the entire time norm on that variation.
By \eqref{eq:poly} the background carrying the spatial weight
costs at most $C\nu^{m/4}$ and all other coefficients have
bounded unweighted $S_{\mathcal B}$ norms. By
\eqref{eq:lowwt}--\eqref{eq:remwt} the resulting factor is at most
\begin{equation}\label{eq:smallrem}
 C\nu^{m/4}\big(\nu K^{-m-6}+e^{-(\sigma-C_0\mu)T}\big)
 \le C/\nu
\end{equation}
for large fixed $L_0$. All small factors in the coefficient bounds are
retained. Thus smooth coefficients of $W,V_1$ and their first variations
are bounded in $S_s$ with the exponential weight on the result.
The same holds with the bounded diagonal operations in \eqref{eq:clip}.
Keeping the spatial weight on the input of each matrix in
\eqref{eq:col} allows derivatives on that matrix to use only
$\mathcal B$ on the varying coefficient. If a product contains
$(V_1)_a$ or $V_a^\circ$ it costs $C/\nu$ in $|\cdot|_\sigma$,
also after one variation. Indeed the annular factor with the spatial
weight has this bound from \eqref{eq:largeN}. Without the weight it
has this bound in unweighted $S_{\mathcal B}$ by \eqref{eq:smallY}.
The variation on $(V_1)_a$ has no contribution from $U$, and we use
\eqref{eq:smallrem} on the remainder. The variation on the phase
matrix is covered by \eqref{eq:colbound} with $U$ bounded in
$S_{\mathcal B}$ on the recent interval, again using
\eqref{eq:smallrem} elsewhere.

\smallskip\noindent\textbf{Case 1. Interior.}
Here $a_0/\theta-\sigma$ is bounded below by a positive constant
times $1/\theta$. We fix $\delta_1>0$ small enough that this remains
true with $\lambda=\sigma+\delta_1$ in place of $\sigma$. For this
comparison we introduce the static reference
\[
 v_*=v(0),\qquad Z_*=(\mathsf H(v_*),v_*),\qquad
 \dot Z_*=(\mathsf H'(v_*)\dot v(0),\dot v(0)).
\]
Here $w_*=\mathsf H(v_*)$ and $\dot w_*=\mathsf H'(v_*)\dot v(0)$
denote the first components of $Z_*$ and $\dot Z_*$. This reference
uses the transformed $v(0)$ without the correction $\mathcal T$.
By \eqref{eq:values} and \eqref{eq:slope} we have $\|Z_*\|_s\le CR$
and $\|\dot Z_*\|_s\le C$.
Up to errors of size $C/\nu$ in $|\cdot|_\sigma$, also for first
variations, the equations for $\theta w'$ and $v'$ reduce to
\begin{equation}\label{eq:staticred}
 \theta w'=-a_0(w-lv)+N_e,\qquad v'=0,\qquad
 N_e=\frac{N(W,V_1)+a_0\zeta(W-lV_1)}{1+\zeta},
\end{equation}
where $\zeta$ is evaluated at $(V_1)_\ell$. Indeed in \eqref{eq:arF}
we can discard products containing $(V_1)_a$ and replace $(V_1)_o$
by $V_1$ by the estimates just given. Diffusion including
$\mathcal A G_{D,e}$ has the factor $1/\nu$ with two spatial
derivatives. All terms of \eqref{eq:gaugereg} except the ordinary
reaction terms are supported in $r\ge1/4$. Use
\eqref{eq:strongval}, \eqref{eq:capest} and $\la k\ra^{-2}\le4/\nu$
there. The ordinary reaction terms already have the factor $1/\nu$.
The right side in \eqref{eq:staticred} vanishes at $Z_*$ and its
derivative on $\dot Z_*$ is zero.
Write $\Delta$ for subtraction of the static value. We have
\begin{equation}\label{eq:slowstatic}
 |v'|_\sigma+|\dot v'|_\sigma\le C/\nu,\qquad
 |\Delta v|_\lambda+|\Delta\dot v|_\lambda\le C/\nu .
\end{equation}
For the second inequality integrate back from zero. In addition the
low-frequency estimates yield, on $[-T,0]$,
\begin{equation}\label{eq:lowstatic}
 S_{\mathcal B}\big(e^{\delta_1\tau}
       (W-w_*, V_1-v_*, U-\dot Z_*)\big)\le C/\nu .
\end{equation}
In fact $v_L(0)$ and $U_v(0)$ differ from their references by at most
$C K^{-4}$ in $X_{s-6}$. Integrating \eqref{eq:Ylow} bounds the
differences for these two slow fields by $C(1+|\tau|)/\nu$ in that
norm. The two defect bounds in \eqref{eq:Ylow} give the same estimate
for $w_L$ and $U_w$. The clipped fields differ from the projected fields
by at most $C R_1 K^{-4}$ there. This proves \eqref{eq:lowstatic}
since $\sup_{\tau\le0}e^{\delta_1\tau}(1+|\tau|)<\infty$.

We detail the estimates after subtracting the static reference. They are
\begin{align}
 |\Delta N_e|_\lambda
 &\le C R_1|\Delta Z|_\lambda+C/\nu,\label{eq:staticN}\\
 |\Delta(\delta_{\dot Z} N_e)|_\lambda
 &\le C R_1|\Delta\dot Z|_\lambda+C/\nu
      \quad\text{once }|\Delta Z|_\lambda\le C/\nu .\label{eq:staticdN}
\end{align}
On $\tau<-T$ both left sides are $O(e^{-\delta_1 T})$ by
\eqref{eq:values}, \eqref{eq:capest} and the static bounds. Increase
$L_0$ if necessary. On the recent interval every smooth coefficient
of $W,V_1$ is bounded in $|\cdot|_\sigma$ and in unweighted
$S_{X_s}$. Its difference from the reference satisfies
\eqref{eq:lowstatic} by the mean derivative formula and the unweighted
$\mathcal B$ bounds. In $|\cdot|_\lambda$ the same formula gives the estimate
\[
 C|\Delta Z|_\lambda+C/\nu .
\]
Indeed if the spatial weight is on the increment use the Lipschitz
bound for the two clips. If it is on the mean derivative use its
$|\cdot|_\sigma$ bound and \eqref{eq:lowstatic} for the increment.
The constant on $|\Delta Z|_\lambda$ has the extra factor $R_1$
for a coefficient vanishing to second order. Projections,
including means in \eqref{eq:avcoeff}, preserve the bounds, so
applying the product rule in \eqref{eq:staticred} proves
\eqref{eq:staticN}.

For \eqref{eq:staticdN}, the variation of a primary clip differs from
its reference by a bounded diagonal operator on $\Delta\dot Z$ and a
term of size $O(\nu^{-1})$ in $|\cdot|_\lambda$. For example,
\[
 \big|[(\D\chi_b(w)-I)\dot w_*]^{\wedge}_k\big|
 \le C R_1^{-1}|\widehat{w-w_*}_k| .
\]
Indeed the left side vanishes inside the disk, and outside it
$|\widehat w_{*,k}|\le b_k/2$ and $|\widehat{\dot w}_{*,k}|\le C b_k/R_1$.
Here $R_1$ is fixed before taking $\nu$ large.

Expand the chain rule with these substitutions. A coefficient
difference acting on $\dot Z_*$ costs $C/\nu$ by the preceding
difference estimates, as the reference has bounded $H^s$ derivative.
When the spatial weight is on $\Delta\dot Z$, all other factors
are bounded in unweighted $S_{\mathcal B}$ and one contributes $C R_1$,
since the function of $W,V_1$ in \eqref{eq:staticred} is
quadratic at zero. When it is on any other factor,
use its $|\cdot|_\sigma$ bound and \eqref{eq:lowstatic} on
$U-\dot Z_*$, or \eqref{eq:smallrem} on $Z_{\rm rem}$.
For the extra term from a primary clip one uses its $|\cdot|_\lambda$
bound when it carries the spatial weight. In the other terms it obeys
\eqref{eq:lowstatic} as well, since the clips act identically up to
$K$ and $\dot Z_*$ has an $H^s$ bound. This proves \eqref{eq:staticdN}.

In the fast equation for $\Delta w$ use the kernel
$e^{-a_0\tau/\theta}$ for positive time. Its integral after weighting
by $e^{\lambda\tau}$ is at most $C\theta$. Diffusion and regular
terms are bounded by $C/\nu$ in $|\cdot|_\lambda$ by \eqref{eq:largeN}.
The remaining source is $(a_0 l\Delta v+\Delta N_e)/\theta$.
Thus \eqref{eq:slowstatic} and \eqref{eq:staticN} give
$|\Delta Z|_\lambda\le C/\nu+C R_1|\Delta Z|_\lambda$.
Absorption and the same argument on the differentiated equation using
\eqref{eq:staticdN} yield $|\Delta\dot Z|_\lambda\le C/\nu$. At time zero
$\mathcal T(v^\circ)$, $v^\circ-v$ and their variations are
$O(\nu^{-1})$ in $H^{s-2}$ by their Fourier support and the $H^s$
bounds. The same holds for $\mathsf H(v^\circ)-\mathsf H(v)$
and its variation by smoothness. This proves
\eqref{eq:defectD} in the interior.

\smallskip\noindent\textbf{Case 2. Endpoint.}
Now $\mathsf H(v)=lv$ and $F_e=B_2(W,V_1)Y^2$. We estimate the
nonlinear correction to the linear lift directly. Put
$F_0^e=\mathcal F_{s-2,\sigma}(F_e,G_e)$ and let $F_1^e$ denote
the same norm on the differentiated sources. By Lemma~\ref{lem:green},
\begin{equation}\label{eq:Ifast}
 [w]_\sigma\le C R_1+C F_0^e/\gamma,\qquad
 [\dot w]_\sigma\le C+C F_1^e/\gamma .
\end{equation}
For the correction use $h_k\ge\gamma$. For the unforced history use
$|w_s|\le C g_k$ in \eqref{eq:proj} and its weighted time integral
of order $1/g_k$ in the slow coordinate.

Since $S_{\mathcal B}(Y)\le C R_1/\nu$ and
$[Y]_\sigma\le C([w]_\sigma+[v]_\sigma)$, the product estimate gives
\[
 F_0^e\le (C R_1/\nu)([w]_\sigma+R_1).
\]
Here $\nu\gamma=\Delta_f$ is bounded below. For small $R_1$,
absorption in \eqref{eq:Ifast} gives
$[w]_\sigma+[Y]_\sigma\le C R_1$. We claim
\begin{equation}\label{eq:dendpoint}
 F_1^e\le (C R_1/\nu)(1+[\dot w]_\sigma).
\end{equation}
For $G_e$ and $(\delta B_2)Y^2$, we apply \eqref{eq:tame}. If the spatial
weight is on the variation, its time norm costs at most
$C(1+[\dot w]_\sigma)$ and the coefficient supplies $C R_1/\nu$.
Otherwise the coefficient has bracket at most $C R_1/\nu$ by
the value bounds, with at least one $Y$ left in unweighted
$S_{\mathcal B}$ in the quadratic product. We can then use $S_{\mathcal B}(U)$
on $[-T,0]$ and \eqref{eq:smallrem} elsewhere or for the remainder.
For $2B_2Y\,\delta Y$ the estimate with the spatial weight on
$\delta Y$ is unchanged since $\mathsf H$ is linear.
With the weight on $2B_2Y$ use its bracket bound $C R_1$ and
$S_{\mathcal B}(\delta_U Y)\le C/\nu$ from \eqref{eq:Ylow} on
$[-T,0]$, again with \eqref{eq:smallrem} for the other terms.
This proves \eqref{eq:dendpoint}. Absorbing in \eqref{eq:Ifast}
gives $F_1^e\le C R_1/\nu$. By \eqref{eq:greenest} the differentiated
terminal correction in $H^{s-2}$ is $O(1/\nu)$. For the linear lift
$|w_s-l|\le C(r+\nu^{-1})$ on retained modes by smooth dependence
of the frame at $r=0$. This proves \eqref{eq:defectD} at the endpoint
and completes the proof of
Proposition~\ref{prop:slopes}.

\subsection{Return to the current Fourier coefficients}
On the chart just constructed we prescribed $p=Pv$. By
\eqref{eq:realchange}, the desired projection on the original
solution is
\begin{equation}\label{eq:reparam}
 p^\circ=Pv^\circ=p+P\mathcal U(v_\ell)v_a,\qquad
 (w,v)=\Gamma_e(p).
\end{equation}
The derivative of the correction has norm at most $C R_1$ in
both orders $s-2,s$ by Lemma~\ref{lem:gauge} and
\eqref{eq:slope}. In particular for small $R_1$ the map is
injective, and its image contains a ball of half the radius by
contraction on a closed smaller ball. Its inverse is $C^1$ with
derivative bounded by two in both norms. On this image we define
$\Gamma(p^\circ)$ to be the lift \eqref{eq:realchange} at the
inverse parameter. This is a graph as in Definition~\ref{def:graph},
with uniform slopes in both orders. The additional term in
\eqref{eq:reparam} vanishes whenever $\beta=0$.
\section{Domination, tracking and the reduced equation}\label{sec:dynamics}

We now apply the linear boundary estimates on finite segments of
the original PDE. In comparing solutions we keep the same physical
time for both. This allows initial data off the graph and gives
domination without differentiating the graph twice.

\subsection{The source along physical solutions}
Let two solutions stay in a small ball of radius $r_0$ in $H^s$.
Use the coordinates of \eqref{eq:realchange} and let $\xi=Z_1-Z_2$
on $[0,T]$ in time $\tau=\tau_{z_1}$. Write $\mathcal L(Z)$ for
the full right side of \eqref{eq:pairforce} or \eqref{eq:mode}
in that solution's own scaled time, without any clipping, and
$\Lambda_i=\Lambda(v_i)$. Then
\begin{equation}\label{eq:jointclock}
 \xi'=\mathcal L(Z_1)-\mathcal L(Z_2)
       +\frac{\Lambda_1-\Lambda_2}{\Lambda_1}\mathcal L(Z_2).
\end{equation}
This identity accounts also for the time factor in a first variation.

\begin{lemma}\label{lem:source}
Equation \eqref{eq:jointclock} has the form \eqref{eq:pairforce}
with $Z=\xi$ and source tuple $\mathcal P$ satisfying
\begin{equation}\label{eq:sourcechart}
 \mathcal F_{s,\sigma}(\mathcal P)\le C r_0\,\mathcal N_{s,\sigma}(\xi)
\end{equation}
for \eqref{eq:sigma}, independently of $T$. At the endpoint use
\eqref{eq:mode} and its norms. The same estimates hold for the
variational equation along one solution.
\end{lemma}

\begin{proof}
We first bound the coefficients on physical trajectories, and then
estimate the increments including the last term in \eqref{eq:jointclock}.
Put $y_i=w_i+\mathcal T(v_i^\circ)-\mathsf H(v_i^\circ)$. By
Proposition~\ref{prop:compare}, Lemma~\ref{lem:gauge} and \eqref{eq:realchange},
\begin{equation}\label{eq:parts}
 S_s(Z_i,v_i^\circ,y_i)\le C r_0,\qquad
 y_i=y_i^a+y_i^b,\quad (S_s+I_s)(y_i^a)\le C r_0,\quad
 S_{s-2}(y_i^b)\le C r_0/\nu .
\end{equation}
Here choose $v^0(0)=v_i^\circ(0)$ in the proposition. For the first $T_0$
units of physical time use the decomposition in \eqref{eq:y}. For
later times take $y_i^a=0$. Indeed starting at a time $T_0/2$ earlier
gives pointwise bounds $C r_0$ and $C\eps r_0$ in $H^{s+m+1}$
for the original fields and $y_i$, respectively, by smoothing. These
imply bounds in $S_s$ on the entire later interval by summation
over $k$. Pass to $Z_i$ by \eqref{eq:col} and the product estimates.
In converting integrals we use $\dd\tau/\dd t\le C\nu$ and
$\nu\eps=\theta\le C$. In particular, by \eqref{eq:y} on the first
interval and smoothing on the second,
\begin{equation}\label{eq:endparts}
 I_s(y_i\,\mathbf1_{t\le T_0})\le C r_0,\qquad
 S_s(y_i\,\mathbf1_{t\ge T_0})\le C r_0/\nu ,
\end{equation}
with $t$ physical time.

Write $x=e_\sigma\xi$, $M=\mathcal N_{s,\sigma}(\xi)$. Then
\begin{equation}\label{eq:cost}
 I_s(x_v)\le M/\rho_*,\qquad I_{\mathcal B}(x_v)\le C M,\qquad
 I_s(x_w)\le M/\inf_k h_k .
\end{equation}
For the $\mathcal B$ estimate use Cauchy--Schwarz with
$1/g_k\le C\la k\ra^2$ and $s>a_2+2+m/2$. In the interior the definition
of the history norm also gives $I_s(x_w,(x_v)_o)\le C M$.

Consider first the interior. In place of the clipping estimate
\eqref{eq:smallY} we decompose $E_i=E(w_i,(v_i)_o)$ so that
\begin{equation}\label{eq:Ephys}
 S_s(E_i)\le C r_0,\qquad E_i=E_i^a+E_i^b,\qquad
 I_s(E_i^a)\le C r_0,\qquad S_{s-2}(E_i^b)\le C r_0\rho .
\end{equation}
In fact subtract $E(\mathsf H((v_i)_\ell),(v_i)_\ell)$, which has
the lower norm bound by \eqref{eq:avidentity} or the $O(\rho)$
contrast. In the difference the increments are smooth multiples
of $y_i$ and terms containing $\mathcal T(v_i^\circ)$
or $v_i^\circ-(v_i)_\ell$.
The last two fields cost $C r_0/\nu$ in $S_{s-2}$ by frequency support.
Apply \eqref{eq:parts} to the actual defects.

We take differences one factor at a time. On a varying low
coefficient the full exponential weight and time norms are available
in $\mathcal B$, by \eqref{eq:cost}. In particular for
$S_i=S((v_i)_\ell)$ one has
\[
 v_1^\circ-v_2^\circ=\xi_v+(S_1-I)(\xi_v)_a+(S_1-S_2)(v_2)_a,
 \qquad
 (S_{\rm c}+I_{\rm c})(e_\sigma(S_1-S_2))\le C M .
\]
By \eqref{eq:col} and \eqref{eq:parts} we have
$(S_s+I_s)(e_\sigma(S_1-S_2)(v_2)_a)\le C r_0 M$.
The first two terms together satisfy the
supremum and the first two integral bounds of \eqref{eq:cost}
up to a constant factor, by the same estimate. In particular the
annular increment $S_1(\xi_v)_a$ has weighted integral at most
$C M/\rho$ in $H^s$ and $C M$ in $\mathcal B$.

In $E_i(v_i^\circ)_a$ the increment of $E$ uses only $w,v_o$.
For $E_i^a S_1(\xi_v)_a$ we combine $I_s(E_i^a)$ with the weighted
supremum of the increment. For $E_i^b S_1(\xi_v)_a$ we pair
$S_{\ell^1}(E_i^b)\le C r_0\rho$ with $I_s(e_\sigma S_1(\xi_v)_a)$
and $S_s(E_i^b)$ with $I_{\mathcal B}(e_\sigma S_1(\xi_v)_a)$.
Indeed $S_s(E_i^a)\le C r_0$ by \eqref{eq:parts}, so
$S_s(E_i^b)\le C r_0$ by \eqref{eq:Ephys}. This gives $C r_0 M$.

For the other products use Steps~1--3 of Lemma~\ref{lem:extension}
when the spatial weight is on the increment. The actual annular
backgrounds have $S_{s-2}$ bound $C r_0/\nu$. In particular
\eqref{eq:Agauge} controls $(\mathcal A-I)S_1(\xi_v)_a$ with
the extra coefficient of order $r_0\delta$ in \eqref{eq:arG}.
Use \eqref{eq:colbound} directly for $\mathcal H_1(\xi_v)_a$.
If a matrix varies, including $\D\mathcal U[L_\ell]$, its
weighted supremum and integral in the matrix estimate cost $C M$.
Indeed $L_\ell$ in \eqref{eq:ell} uses only bounded multipliers
on low inputs and the reaction with factor $1/\nu$, with all
increments integrable in $\mathcal B$. Its value satisfies
\eqref{eq:ellsize} with $r_0$ in place of $R_1$.
When the spatial weight is on a background take its $S_s$ bound
and the weighted $\mathcal B$ integral of the increment.
All multipliers of $\mathcal A$ inside the regular terms are
bounded on the contributing frequencies. This proves
\eqref{eq:sourcechart} for the difference in the two individual clocks.

Finally $e_\sigma(\Lambda_1-\Lambda_2)/\Lambda_1$ has time supremum
and integral at most $C\delta M$ since it uses only the low slow
increment. In \eqref{eq:jointclock} the factor $\mathcal L(Z_2)$
has $S_s$ bounds $C r_0$ after separating $\theta^{-1}e_1$ and
$r$ in the fast reaction and diffusion, respectively. The factor
$r$ commutes with the scalar time coefficient. Thus these contributions
belong to $F,G_D$ or $G$ with the required bound.

At the endpoint the singular remainder is $B_2 y^2$.
Factorwise differences retain one actual $y_i$ in each coefficient,
since the increment of $y$ is $\xi_w-l\xi_v$. On the first interval in \eqref{eq:endparts}
put the time integral on $y_i$ throughout, and on the later one use
its $S_s$ bound and $\inf h_k\ge c_*/\nu$. This also handles the regular
term with its factor $1/\nu$. The estimates for derivatives follow by
using the same products at one solution.
\end{proof}

\subsection{The two boundary data}
We estimate the tangent evolution backward and the quotient
evolution forward by prescribing data at opposite ends of the interval.
For a variation or a difference as in Lemma~\ref{lem:source} put
$\Pi(w,v)=Pv$ and let $\mathcal Q_0=I-J_0\Pi$, in the $(w,v)$ coordinates.
On retained modes $\mathcal Q_0$ gives the vertical component along
the slow line. Its norm is uniformly equivalent on this component to
that of the fast projection in Lemma~\ref{lem:green}. In fact both
projections have the same kernel and bounded norms, so composing them
in either order gives the left factor. On omitted modes both are
the identity. Combining the finite-interval estimates of
Lemma~\ref{lem:green}, including \eqref{eq:pairforce}, with
\eqref{eq:sourcechart} and taking $r_0$ small gives
\begin{equation}\label{eq:boundary}
 \mathcal N_{s,\sigma}(\xi)\le C\big(
       e^{\sigma T}\|\Pi\xi(T)\|_s+\|\mathcal Q_0 \xi(0)\|_s\big).
\end{equation}
The norms for fixed parameters and finite $T$ are finite by the mild
and variational estimates in Section~\ref{sec:comparison}, applied on
finitely many intervals. For initial tangent variations the last term in
\eqref{eq:boundary} is bounded by $C R_1\|\Pi\xi(0)\|_s$ by
Proposition~\ref{prop:slopes}. The same is true for a difference of two
initial points on the graph by integration on the segment of slow inputs.

We decrease $R_1$ and the chart radius if necessary so that this term
can be absorbed, and set $\sigma_\pm=\sigma_0\pm2\eta\rho_*$. For a tangent solution
with prescribed final tangent vector, \eqref{eq:boundary} with
$\sigma_-$ bounds the initial vector by $C e^{\sigma_-T}$ times the
terminal norm. For an arbitrary initial variation choose its representative
of least norm in the quotient and subtract a tangent solution with the
same terminal $\Pi$ component. This is possible by invertibility on the
tangent and by the graph coordinates. For the new variation the first
term in \eqref{eq:boundary} vanishes. The second is bounded by $C$ times
the initial quotient norm plus $C R_1\|\Pi\xi(0)\|_s$, by the same slope
estimate. With $\sigma_+$ in \eqref{eq:boundary} we absorb the
small multiple of $\|\Pi\xi(0)\|_s$. This gives a terminal
representative of norm at most $C e^{-\sigma_+T}$ times the initial
quotient norm. The derivatives of the spatial coordinate change
and its inverse are uniformly bounded on these balls. The derivative
maps tangent spaces to tangent spaces, hence gives uniformly
equivalent quotient norms. This gives
\eqref{eq:separate} in the original variables. By $\Lambda\ge1/2$
and \eqref{eq:window} the product has relative exponent at least
$2\eta\nu\rho_*$. This is at least $\eta(n^+-n)$ in the interior
and on the chosen endpoint sequence of Section~\ref{sec:modes}.
For arbitrary endpoint cuts it gives the stated order under
\eqref{eq:endgap}. This proves Theorem~\ref{thm:quant}\sml{1}
and \sml{2} $\Rightarrow$ \sml{3} of Theorem~\ref{thm:class}. The implication \sml{3} $\Rightarrow$ \sml{1}
is immediate.

For tracking, let $Z$ be the given small solution. At a time $T'$ between
zero and $T$ prescribe the terminal coordinate $\Pi Z(T')$ and solve
the projected graph equation back to zero in physical time.
Here $T'$ denotes the time in the clock of the given solution,
and we evaluate both solutions at the same physical times. Denote its lift by $Z_*$ as long
as this construction succeeds. Subtracting $Z_*$ from $Z$ gives
$\Pi\xi(T')=0$ and
\[
 \|\mathcal Q_0 \xi(0)\|_s\le C\|Z(0)-\Gamma_e(\Pi Z(0))\|_s+
                            C R_1\|\Pi\xi(0)\|_s.
\]
In the transformed coordinates the map
$Z\mapsto Z-\Gamma_e(\Pi Z)$ is uniformly Lipschitz and vanishes
on the graph. Thus the first norm on the right is bounded by
$C\|z(0)-\Gamma(PVz(0))\|_s$ in the original variables, by
\eqref{eq:reparam} and the uniform bounds on the changes of coordinates.
Consequently \eqref{eq:boundary} with $\sigma_+$ gives \eqref{eq:track}
on $[0,T']$ after changing time and coordinates. For $\sup\|Z\|_s$
sufficiently small, the estimate keeps $Z_*$ in the ball of
Lemma~\ref{lem:source} and strictly inside the graph chart, with a
uniform margin. More explicitly, first restrict the chart so that
every lift in it lies in that ball, and then choose $\sup\|Z\|_s$ so
that the estimate gives projected norm less than half the chart radius.
The terminal construction starts at $T'=0$ and is open by continuous
dependence for the finite-dimensional projected equation. It is closed
by the same dependence and compactness of the smaller closed projected
ball for fixed parameters. Taking $T'=T$ proves tracking by one orbit for finite $T$.
For $T=\infty$ take terminal times tending to infinity and a subsequence
of projected initial points converging in the smaller closed ball.
Continuous dependence on every finite interval, with the same interior
margin, gives \eqref{eq:track} for the limiting lift on the half-line.

\subsection{Convergence in the current coordinates}
We now return entirely to the original fields, writing $v$ for the
physical slow field and $p=Pv$, to prove Theorem~\ref{thm:dynamics}\sml{3}.
On the smaller ball with the preceding
bounds, applying \eqref{eq:chart} and the uniform graph derivative
bound at order $s-2$ gives $\|z_t\|_{s-2}\le C\|p\|_s$ in physical time. Hence
\begin{equation}\label{eq:ystrong}
 \|u-h(x,v)\|_{s-2}\le C\eps\|p\|_s,
\end{equation}
by \eqref{eq:pde} and invertibility of the scalar mean $f_u$ between
$u$ and $h(x,v)$, bounded away from zero with reciprocal bounded as
a multiplier on $H^{s-2}$. To obtain the derivative in \eqref{eq:fastC}, take the graph solution
ending at $p$ and its tangent variation ending at $\|\dot p\|_s\le1$.
On a smaller ball both exist back to time $-1/\nu$, with $H^s$ norms
at most $C\|p\|_s$ and $C$, respectively. Indeed in \eqref{eq:chart}
the Lipschitz bound is $C\nu$ by \eqref{eq:slope}. In the differentiated
equation \eqref{eq:fastode}, \eqref{eq:ystrong} bounds
$\eps^{-1}(\D F(z)\delta z)y$ in $H^{s-2}$ by a constant, as is
$\delta R$. The coefficient $F(z)-F_0$ is small as a multiplier there.
Convolution with $e^{t F_0/\eps}$ and Gronwall's inequality, starting
with \eqref{eq:defectD} at $-1/\nu$, therefore give
\[
 \|\delta y(0)\|_{s-2}
 \le C\eps+C\nu^{-1}\exp(-c_*/(\eps\nu))\le C'\eps .
\]
This proves \eqref{eq:fastC}. The omitted part of the initial slow field and its first variation have
$H^{s-2}$ error at most $C/\nu$ times the respective $H^s$ input norms.

For all sufficiently small inputs $v$, the graph solution from
$\Gamma(Pv)$ remains in the chart on $[0,T_0]$ by
Proposition~\ref{prop:compare} and \eqref{eq:values}, decreasing $T_0$
if necessary. Apply that proposition with $v^0(0)=v$.
By \eqref{eq:ystrong} the homogeneous defect in \eqref{eq:y} stays
$O(\eps\|v\|_s)$ in $H^{s-2}$. The other terms in
\eqref{eq:compare} follow from \eqref{eq:v0} and the forced defect estimate.
For first variations use the differentiated comparison,
\eqref{eq:vary} and \eqref{eq:fastC}. This gives \eqref{eq:compare}
for $\alpha=1$. Both maps have uniform $C^1$ bounds in $H^s$ by
\eqref{eq:SM} and \eqref{eq:slope}. Interpolation gives the other
orders and completes the proof of Theorem~\ref{thm:dynamics}.
\section{Constancy of the entire slow spectrum}\label{sec:phase}

Theorem~\ref{thm:packets} compares real parts of decay rates. In several
fields a remaining possibility is oscillation with a frequency depending
on the solution. Such an oscillation changes the spatial frequency of a
localized wave. We now use this change to test normal domination, allowing
multiple eigenvalues and arbitrarily slow convergence of $\theta$ to
$\Theta$.

\begin{mainthm}\label{thm:phase}
Under the hypotheses of Theorem~\ref{thm:packets}, suppose that at zero
exactly $q$ eigenvalues of $\mathsf B(x,0;1)$, counted with algebraic
multiplicities, have minimal real part. This hypothesis is automatic for
$\Theta=0$. For all $x$ and all sufficiently small $\xi$, the eigenvalues
of $\mathsf B(x,\xi;1)$ at that real part are the same as at zero,
including their multiplicities.
\end{mainthm}

For example, if the $q$ eigenvalues at zero coincide, the matrix on
their spectral subspace must be scalar throughout a neighborhood. This
follows from semisimplicity in Theorem~\ref{thm:packets}. We will use
this consequence for the converse in Section~\ref{sec:systems}.

\subsection{The slow group on the two sides of the cut}
Write $d$ for the common minimum real part. By continuity, near the
cut and the zero state there is an isolated group of dimension $q$
which projects isomorphically onto the slow coordinates by $V_\Theta$.
At $r=1$ its entire spectrum has real part $d$, by the surjectivity in
Theorem~\ref{thm:packets}. Use slow coordinates on this group, and
write $B(x,\xi,r)$ for its matrix. For $r$ near one,
\begin{equation}\label{eq:onesided}
 \begin{aligned}
 \|\exp((B(x,\xi,r)-dI)t)\|&\le C &&(r\le1,\ t\ge0),\\
 \|\exp(-(B(x,\xi,r)-dI)t)\|&\le C &&(r\ge1,\ t\ge0).
 \end{aligned}
\end{equation}
Indeed for $r\le1$ take $r_+=1$ and $r_-=r$ in
\eqref{eq:matrixtest}, realizing the state by a small bump. The range
of $K$ has no component in the faster complementary group, hence
is the whole slow group. For $r\ge1$ take $r_-=1$ and $r_+=r$.
On this incoming group the exponential with the positive sign
has spectral radius $e^{dt}$. Since $V_\Theta K=I$ and $K$ spans the
group, $\|e^{B_-t}K\|\ge c e^{dt}$. This proves \eqref{eq:onesided}.

Suppose the conclusion is false. A coefficient of the characteristic
polynomial of $B(x,\xi,1)$ then differs from its constant value at
zero at arbitrarily small states. We choose an arbitrarily small smooth
bump profile $\psi$ taking such a value and zero on another open set,
and start at $\Gamma(P\psi)$ as in Section~\ref{sec:packets}. At a
sufficiently small fixed physical time $t_0>0$, the limiting reduced
solution $\xi(x)=v^0(t_0,x)$ still gives a nonconstant coefficient, so
on an open set one of its spatial derivatives is nonzero. We restrict
this set near a point with the largest number of distinct eigenvalues
there. Separated
groups then have locally constant multiplicities. The common eigenvalue
in each group is smooth, since it is the trace on that group divided by
the multiplicity. On a smaller open set some eigenvalue
\begin{equation}\label{eq:varyphase}
 d+i b(x)\qquad\text{satisfies}\qquad \nabla b(x)\ne0 .
\end{equation}
We use smooth bases only on small coordinate balls. All the projections
used to choose them come from finite-dimensional resolvent integrals.

Put $N=\sqrt\nu$. On the interval $t_0-1/N\le t_{\rm phys}\le t_0$
Proposition~\ref{prop:compare} gives
\begin{equation}\label{eq:phasebase}
 z=\mathcal K\xi+O(N^{-1}),\qquad z_{t_{\rm phys}}=O(1)
\end{equation}
in every needed fixed spatial order. Here $\xi$ denotes the frozen
profile at $t_0$. Indeed the approximation to the moving limiting
profile costs $O(\eps+\nu^{-1})$, and both time derivatives are
bounded by the argument in Step 1 of Theorem~\ref{thm:packets}.
All estimates below require only finitely many derivatives. For example
one may use $10(s+m+4)((p+q)^2+2)^2$ extra orders in that proposition,
choosing the initial ball accordingly before choosing $\psi$.

\subsection{Expansion in squared frequency}
In this subsection $B(x,r)=B(x,\xi(x),r)$. We need the first change
of the real part in the group \eqref{eq:varyphase}. The dependence on
$r$ is analytic. If a group splits, we may select a smaller invariant
block with an invariant complement, both smooth up to $r=1$.
For successive splitting by Taylor coefficients at equilibrium see
\cite[Construction~11.1, \S11.2]{LuCross}. Here we use both signs
in \eqref{eq:onesided} to find an odd order of variation along
a nonconstant profile.

\begin{lemma}\label{lem:order}
On a smaller open set there are an odd $j$, $1\le j\le(p+q)^2$, and
such a block of $B(x,r)$ of the form
\begin{equation}\label{eq:radblock}
 dI+i b(x,r)I+(r-1)^j M(x,r).
\end{equation}
Here $b$ is real with $b(x,1)=b(x)$ as in \eqref{eq:varyphase} and
$M(x,1)$ is positive stable. At $\Theta=0$ one can take $j=1$,
$b(x,r)=r b(x)$ and $M=dI$.
\end{lemma}

\begin{proof}
At zero product $B(x,r)=rS(x,\xi(x))$, so the last assertion follows
from semisimplicity. Suppose $\Theta>0$. Start on the whole isolated
group in \eqref{eq:varyphase}. At order $l$ write the current matrix as
\[
 dI+i b_{<l}(x,r)I+(r-1)^l M_l(x,r),
\]
where $b_{<l}$ is a real polynomial in $r-1$ of degree at most $l-1$.
This holds for $l=1$. By \eqref{eq:onesided} at
$t=T/|r-1|^l$, letting $r\to1$ on the two sides gives boundedness for
$T\ge0$ of
\[
 e^{-T M_l(x,1)},\qquad e^{(-1)^l T M_l(x,1)} .
\]
The smooth changes of basis used so far have bounded inverses locally.
If any eigenvalue has positive real part, $l$ is odd and we restrict
$M_l$ to the isolated group of those eigenvalues, shrinking the open
set as needed. This gives \eqref{eq:radblock}. Otherwise all eigenvalues
are imaginary and semisimple. On an open subset of locally constant
multiplicities take the spectral projection of $M_l(x,r)$ continuing
one such group. Its matrix at $r=1$ is scalar imaginary. Subtract
this scalar times $(r-1)^l$ in the original block and continue at
order $l+1$. The projections of the divided matrices commute with the
original blocks, including at $r=1$.

To bound the number of steps, at a fixed $x$ let
$F(r)=\mathsf B(x,\xi(x);r)-dI$. The polynomial
\[
 \det(F(r)\otimes I+I\otimes F(r))
\]
has degree $(p+q)^2$, since $D\otimes I+I\otimes D$ is invertible
by positive stability. Continuing past that degree would give an
eigenvalue of $F(r)$ with real part $O(|r-1|^{(p+q)^2+1})$.
The sum with its conjugate is a factor in this determinant, by
triangularization over $\C$. All other factors are bounded. This is
impossible for the indicated polynomial.
\end{proof}

\subsection{Testing an oscillatory observation}
We give the spatial estimates for the longer time intervals needed
below. Set $J_*=(p+q)^2$ and $a_*=J_* /(J_*+1)$. In \eqref{eq:pack}
we may use real carriers in a coordinate ball, extending compactly
supported amplitudes by zero, and use $N^{\mp s}$ for normalization
when $|k|/N\to1$. Suppose the amplitude $a_N$ satisfies
\begin{equation}\label{eq:moments}
 \|\pa^l a_N\|_{L^2}\le C_l N^{a_*l},
 \qquad 0\le l\le (J_*+1)(s+3),
\end{equation}
where all derivatives of total order $l$ are meant. The norms of the
injection and the observation are then $\|a_N\|_{L^2}+o(1)$.
Indeed, after rounding the carrier and absorbing the bounded change
of phase into the amplitude, the sum over offsets $|i|>\eta N$ is
$o(1)$ in both squared norms for every $\eta>0$. For the dual norm
use the worst squared weight ratio $C N^{2s}$ and the highest moment
in \eqref{eq:moments}. For the direct norm use the ratio
$C(1+|i|/N)^{2s}$. On $|i|\le\eta N$ the ratios tend uniformly to
one as $N\to\infty$ and then $\eta\to0$. In particular the norm is
$o(1)$ if the amplitude tends to zero in $L^2$ with the same moment
bounds. If the carrier is at distance $H_N\to\infty$ in length from
$N$, and $\|\nabla a_N\|_{L^2}=o(H_N)$, its projection to the other
side of the cut is $o(1)$, by the first moment on $|i|\le\eta N$.

We use the normalized slow frame $K_n$ for the actual matrix
\begin{equation}\label{eq:actualB}
 rD-\theta^{-1}E_f \D_z f(x,z(t_{\rm phys})),\qquad
 VK_n=I,\qquad L_n K_n=I ,
\end{equation}
where $L_n$ vanishes on the complementary group. Write $B_n=rVDK_n$
for the slow matrix. Both frames and this matrix are smooth functions
of the state, $\theta$ and $r$ near the specified parameters. This
includes $\theta=0$ by the contour argument of
Section~\ref{sec:packets}. In particular their physical time derivatives
are bounded by \eqref{eq:phasebase}.

We need lower bounds at the final time for columns and rows of the form
\begin{equation}\label{eq:partest}
 \mathcal I_{k_+}(K_n u_N),\qquad
 \mathcal O_{k_-}(l_N L_n),
\end{equation}
with $|k_\pm|=N\pm H_N$, $H_N=o(N)$, and $r\to1$ constant there.
Assume the row and column amplitudes $l_N,u_N$ have $L^2$ lengths
bounded above and away from zero, satisfy \eqref{eq:moments} and have
gradient norms $o(\min(H_N,N))$. For the column a lower bound in the
quotient follows from \eqref{eq:vertical}, $VK_n=I$ and the projection
estimate. For the row with $L_n$ replaced by $V$, a lower bound on the
tangent follows by testing on the lift of
$P\mathcal I_{k_-}(l_N^*)$, where $*$ denotes conjugate transpose.
The value is $\|l_N\|_{L^2}^2+o(1)$.

The change from $V$ to $L_n$ costs $o(1)$ on the tangent. At zero
product this follows from $L_n\to V$. At positive product we give
the argument, since no regularity of the tangent as a function of
space is assumed. We can pass to the limiting frame at the profile
$\xi$ and $r=1$ at cost $o(1)$. There $V-L_n$ in the limit annihilates
the slow group. In scaled time on the last interval of fixed length
$T$ ending at $t_0$, continue the resulting fast row backwards by
right multiplication by
$\exp(-\ell\mathsf B(x,\xi;1))$, $0\le\ell\le T$ measuring time
backwards. Pair it in \eqref{eq:transfer} with a slow column on an
omitted carrier, continued backwards by
$\exp(\ell\mathsf B(x,\xi;1))$. For this column take any fixed
smooth normalized slow amplitude on the patch and a carrier of length
$N+\sqrt N$. Its quotient norm at the terminal time is bounded below.
The residual tends to zero for fixed $T$ by \eqref{eq:phasebase} and
\eqref{eq:moments}. In detail, spatial differentiation of the amplitudes
in the scaled diffusion costs $O_T(N^{a_*-1}+N^{2a_*-2})$ in $L^2$
after removing the carrier. The resulting amplitudes still satisfy
\eqref{eq:moments} through order $(J_*+1)(s+3)-2$. This suffices
for the two norm limits because
$((J_*+1)(s+3)-2)(1-a_*)>s$. The initial
product norm has upper limit at most $C e^{-c_* T}$ by
\eqref{eq:onesided} and the spectral separation of the fast group.
Letting $T\to\infty$ proves the assertion for \eqref{eq:partest}.

\subsection{Two waves moving through the cut}
We finish the proof of Theorem~\ref{thm:phase}. Both waves will be
localized at the same point $x_*$ in the ball of
Lemma~\ref{lem:order}. We choose opposite directions so that, going
backwards from the terminal time, the omitted wave moves into the cut
and the retained one moves out. We verify the phases, the evolution of
the amplitudes and the error estimate in turn.

\smallskip\noindent\textbf{Step 1. Scales and phases.}
At $\Theta>0$ put $\eta=\theta/\Theta-1$. On the frozen profile, the
matrix in \eqref{eq:actualB} equals
$(1+\eta)^{-1}\mathsf B(x,\xi;(1+\eta)r)$. Define
\begin{equation}\label{eq:phasechoices}
 \begin{gathered}
 N\delta^2(|\eta|+\delta)^{j-1}=1,\qquad
 \chi=\delta/\sqrt{|\eta|+\delta},\qquad
 b_n(x,r)=(1+\eta)^{-1}b(x,(1+\eta)r).
 \end{gathered}
\end{equation}
Use the unique positive solution for $\delta$.
At $\Theta=0$ take instead
\begin{equation}\label{eq:phasezero}
 j=1,\qquad \delta=N^{-1/2},\qquad
 \chi=\delta/\sqrt{\theta+\delta},\qquad b_n(x,r)=r b(x).
\end{equation}
In both cases set $\Lambda=N\delta$. Then
\[
 N^{-1/2}\le\delta\le N^{-1/(j+1)},\quad
 \chi\to0,\quad \delta/\chi\to0,\qquad
 \chi^{-1}=o(\Lambda),\quad \Lambda\le N^{a_*}.
\]
Let $\ell=\nu(t_0-t_{\rm phys})$, $t=\ell/\Lambda$ and $s_1=\ell/N$.
We fix $T$, consider $0\le t\le T$, and choose opposite unit vectors
$\omega_\pm$ with $\beta_+<0<\beta_-$, where
$\beta_\pm=\omega_\pm\cdot\nabla_x b(x_*,1)$.
We then take real phases $\Phi_\pm(s_1,x)$ satisfying
\begin{equation}\label{eq:eikonal}
 \begin{aligned}
 \Phi_\pm(0,x)&=(1\pm\delta)\omega_\pm\cdot(x-x_*),\\
 r_\pm&=|\nabla_x\Phi_\pm|^2,\qquad
 \pa_{s_1}\Phi_\pm=b_n(x,r_\pm)+O_T(\delta^{j+1}).
 \end{aligned}
\end{equation}
Indeed compute a polynomial of degree $j+1$ in $s_1$ by equating
coefficients through degree $j$ in this equation. Each coefficient
requires only the preceding ones. Taylor remainders have the same bounds
with the needed spatial derivatives. On $|x-x_*|<\chi$ this gives, with
$e_\pm(t)=2(\pm1+t\beta_\pm)$,
\begin{equation}\label{eq:drift}
 r_\pm=1+\delta e_\pm(t)+
 \begin{cases}
 O_T(\delta(\chi+|\eta|+\delta)),&\Theta>0,\\
 O_T(\delta(\chi+\delta)),&\Theta=0 .
 \end{cases}
\end{equation}
Here we differentiated \eqref{eq:eikonal} at $s_1=0$, using $s_1=\delta t$.

\smallskip\noindent\textbf{Step 2. Columns, rows and scalar coefficients.}
Let $\varphi_\chi$ be a fixed smooth bump rescaled to the ball of
radius $\chi$ about $x_*$, normalized in $L^2$. In the slow coordinates
of \eqref{eq:actualB}, take a frame $U_n$ of the block described
below and a left inverse $W_n$ annihilating its invariant complement.
For unit column $a_n$ and unit row $l_n$ in that block define an
injection $I(\ell)$ and an observation $O(\ell)$ by their column and
integral row, respectively,
\begin{equation}\label{eq:twoosc}
 \begin{aligned}
 &N^{-s} e^{iN\Phi_+}\varphi_\chi\, K_n U_n a_n\, A_+(t),\\
 &N^s e^{-iN\Phi_-}\varphi_\chi\, l_n W_n L_n\, A_-(t).
 \end{aligned}
\end{equation}
All frames are evaluated at the respective $r_\pm$. The scalar factors
$A_\pm$ start at one at $t=0$. We choose them so that, for the
variational generator $\mathcal L$ in forward scaled time,
\begin{equation}\label{eq:inversephase}
 \pa_\ell I+\mathcal L I+c_n I=o_T(\Lambda^{-1}),\qquad
 \pa_\ell O-O\mathcal L-c_n O=o_T(\Lambda^{-1})
\end{equation}
with the \emph{same} scalar $c_n$. The errors are in $H^s$ and its dual.
We first specify the matrices and scalars in these relations.

At positive product use the block of Lemma~\ref{lem:order} at
$(1+\eta)r$ in the limiting slow coordinates. By \eqref{eq:phasebase}
its matrix for $B_n$, up to a full matrix error $O(N^{-1})$, is
\begin{equation}\label{eq:shiftblock}
 \frac{d I}{1+\eta}+ i b_n(x,r) I+
 \frac{((1+\eta)r-1)^j}{1+\eta}M(x,(1+\eta)r).
\end{equation}
This statement concerns the action on the columns and rows of the
chosen frame. We use the limiting block even if its eigenvalues coincide
with those of another block at $r=1$.
Take $a_n,l_n$ to be right and left eigenvectors of
$M(x_*,1+\eta)$ for a common eigenvalue $\mu_n$.
No normalization of $l_n a_n$ is needed. We have
$\Rea\mu_n\ge c_*>0$ and $|\mu_n|\le C$. Put
\begin{equation}\label{eq:amp}
 c_n=\frac{d+\eta^j\mu_n}{1+\eta},\qquad
 \frac{\dd A_\pm}{\dd t}
  =\pm\frac{\mu_n}{1+\eta}\,
    \Lambda\big[(\eta+\delta e_\pm(t))^j-\eta^j\big]\,A_\pm .
\end{equation}
The real factor multiplying $\pm\mu_n/(1+\eta)$ is bounded on every
fixed interval, has the sign of $e_\pm$, and has magnitude at least
$c|e_\pm|$ for $|e_\pm|\ge1$. Indeed, by \eqref{eq:phasechoices},
\[
 \Lambda[(\eta+\delta e)^j-\eta^j]
 = j e\int_0^1
   \left|\frac{\eta+u\delta e}{|\eta|+\delta}\right|^{j-1}\dd u .
\]
For $j>1$ the integral is comparable to
$((|\eta|+\delta |e|)/(|\eta|+\delta))^{j-1}$ by equivalence of norms
on the space of affine functions. For $j=1$ it is one.

At zero product take $U_n,W_n$ for the group continuing the eigenvalue
$r(d+i b(x))$ in the slow matrix at the frozen profile and actual
$\theta$. It is separated locally from the other slow eigenvalues.
Smoothness in $\theta$ and semisimplicity at $\theta=0$ give its matrix
in the form
\begin{equation}\label{eq:shiftzero}
 r(d+i b(x))I+\theta M_n(x,r)
\end{equation}
with uniformly smooth $M_n$. Again the actual slow matrix contributes
only an $O(N^{-1})$ error, by \eqref{eq:phasebase} and smooth dependence
of $B_n$. Take $a_n,l_n$ for the same eigenvalue $\mu_n$ of
$M_n(x_*,1)$ and put
\begin{equation}\label{eq:ampzero}
 c_n=d+\theta\mu_n,\qquad
 \frac{\dd A_\pm}{\dd t}=\pm d e_\pm(t) A_\pm.
\end{equation}
Since $\beta_+<0<\beta_-$, in both cases
\begin{equation}\label{eq:gauss}
 |A_+(T)|+|A_-(T)|\le C e^{-c_* T^2}\qquad(T\ge0)
\end{equation}
with constants independent of the sequence. Indeed after a fixed time
the real parts of both scalar generators are bounded above by $-c t$.

At zero product this calculation has a simple normalized form. Write
$\beta_-=-\beta_+=\beta>0$ and $u_*=\beta t$. By
\eqref{eq:drift} and \eqref{eq:ampzero} the leading displacements
are $e_\pm=\pm2(1-u_*)$ and
$(\beta/d)\log|A_+A_-|=4u_*-2u_*^2$. In Figure~\ref{fig:drift}
the displacements cross at $u_*=1$, where the normalized logarithm
reaches its maximum of $2$. The product $|A_+A_-|$ returns to
its initial value only at $u_*=2$.

\begin{figure}
\centering
\begin{tikzpicture}[font=\small,
 wavePlus/.style={bluegraph,line width=1pt},
 waveMinus/.style={redgraph,line width=1pt,dash pattern=on 4pt off 2pt},
 guideWave/.style={black!24,line width=.4pt},
 axisWave/.style={black!70,line width=.5pt}]
\begin{scope}[x=1.85cm,y=.375cm]
 \node[above] at (1.5,4.3) {(a) $(r_\pm-1)/\delta$ to leading order};
 \foreach \y in {-4,-2,0,2,4}{
   \draw[guideWave] (0,\y)--(3,\y);
   \node[left,font=\footnotesize] at (0,\y) {$\y$};
 }
 \draw[guideWave] (1,-4)--(1,4);
 \draw[axisWave] (0,4)--(0,-4)--(3,-4);
 \draw[axisWave] (0,0)--(3,0);
 \foreach \x in {0,1,2,3}
  \draw[axisWave] (\x,-4)--++(0,-.18) node[below,font=\footnotesize] {$\x$};
 \node[right] at (3,-4.26) {$u_*$};
 \draw[wavePlus] (0,2)--(3,-4);
 \draw[waveMinus] (0,-2)--(3,4);
 \node[bluegraph] at (2.06,-3.02) {$e_+$};
 \node[redgraph] at (2.06,3.02) {$e_-$};
\end{scope}
\begin{scope}[shift={(7.35cm,0cm)},x=1.85cm,y=.375cm]
 \node[above] at (1.5,4.3) {(b) $(\beta/d)\log|A_+ A_-|$};
 \foreach \y in {-6,-4,-2,0,2}{
   \draw[guideWave] (0,\y+2)--(3,\y+2);
   \node[left,font=\footnotesize] at (0,\y+2) {$\y$};
 }
 \draw[guideWave] (1,-4)--(1,4);
 \draw[axisWave] (0,4)--(0,-4)--(3,-4);
 \draw[axisWave] (0,2)--(3,2);
 \foreach \x in {0,1,2,3}
  \draw[axisWave] (\x,-4)--++(0,-.18) node[below,font=\footnotesize] {$\x$};
 \node[right] at (3,-4.26) {$u_*$};
 \draw[tealgraph,line width=1pt] (0,2).. controls (1,6) and (2,4)..(3,-4);
\end{scope}
\end{tikzpicture}
\caption{At $\Theta=0$ the leading displacements in \eqref{eq:drift}
cross at backward time $u_*=1$. By \eqref{eq:ampzero},
$(\beta/d)\log|A_+A_-|$ returns to zero at $u_*=2$. We test the
projections only at $u_*=0$.}\label{fig:drift}
\end{figure}

\smallskip\noindent\textbf{Step 3. Residuals and contradiction.}
For \eqref{eq:inversephase}, applying $A/N^2$ to a wave in
\eqref{eq:twoosc} gives the multiplier $r_\pm$ to leading order.
In the row this follows by moving $A$ onto the integral kernel.
Differentiating the phase in $\ell$ gives
$\pm i\pa_{s_1}\Phi_\pm$. With the signs in \eqref{eq:inversephase}
this cancels the imaginary scalar in \eqref{eq:shiftblock} or
\eqref{eq:shiftzero}. Using the actual $K_n,L_n$ in
\eqref{eq:twoosc} gives exact intertwining with $B_n$ for the
matrix in \eqref{eq:actualB}, including the singular factor
$1/\theta$. The change of the frames in $\ell$ costs $O_T(1/N)$
by \eqref{eq:phasebase} and \eqref{eq:eikonal}. The ordinary reaction
costs $O(N^{-2})$.

Here are the remaining error bounds after multiplication by $\Lambda$.
Spatial derivatives away from the phase and the second derivative
of the phase cost at most
\[
 C_T\Lambda\big((N\chi)^{-1}+(N\chi)^{-2}+N^{-1}\big)=o(1).
\]
The phase error is $O_T(\Lambda\delta^{j+1})=o(1)$.
In \eqref{eq:shiftblock}, replacing $M$ by $M(x_*,1+\eta)$ costs
\[
 C_T\Lambda (|\eta|+\delta)^j(\chi+\delta)=o(1)
\]
by \eqref{eq:phasechoices}. Replacing $((1+\eta)r_\pm-1)^j$ by
$(\eta+\delta e_\pm)^j$ costs $O_T(\chi+|\eta|+\delta)$ by
\eqref{eq:drift}. For instance the zeroth order term in the column after phase
cancellation, with $z_+=(\eta+\delta e_+)^j$, is
\[
 \frac{A_+'}{\Lambda A_+}-\frac{d+\mu_n z_+}{1+\eta}
   =-\frac{d+\mu_n\eta^j}{1+\eta}=-c_n
\]
by \eqref{eq:amp}. The corresponding row has the opposite sign.
In \eqref{eq:shiftzero}, freezing $M_n$ costs
$O_T(\Lambda\theta(\chi+\delta))=o(1)$ by \eqref{eq:phasezero}.
For the linear term use \eqref{eq:drift} and \eqref{eq:ampzero}.

These estimates hold in the two packet norms. More explicitly, remove
the carrier given by the terminal linear phase and the factors
$N^{\mp s}$. Each scaled error just estimated tends to zero in $L^2$.
On the rescaled ball $x=x_*+\chi y$ all the small coefficient errors
have the same bounds with derivatives in $y$, by the mean value
formula and \eqref{eq:eikonal}--\eqref{eq:drift}. Thus before restoring
the difference of phases each spatial derivative costs at most
$C_T/\chi$ in these bounds. Derivatives of positive order of
$N(\Phi_\pm(s_1,x)-\Phi_\pm(0,x))$ are $O_T(\Lambda)$.
Consequently \eqref{eq:moments} applies and proves \eqref{eq:inversephase}.
The same argument bounds $\|I(\ell)\|,\|O(\ell)\|$ by
$C|A_+(t)|+o_T(1), C|A_-(t)|+o_T(1)$, respectively, with $C$ independent
of fixed $T$ in the limit.

At $\ell=0$ the carrier lengths are $N\pm\Lambda$ and
$\chi^{-1}=o(\Lambda)$. The amplitudes in the slow coordinates have
norms bounded below since the frames and their inverses on the groups
are uniformly bounded. Hence \eqref{eq:partest} gives
\[
 \|Q(t_0) I(0) O(0)|_{E(t_0)}\|\ge c>0 .
\]
In forward time the product $I O$ has integrated residual $o_T(1)$
by \eqref{eq:inversephase}, since the two terms with $c_n$ cancel.
Use \eqref{eq:transfer} from $\ell=\Lambda T$ to $\ell=0$, then
\eqref{eq:gauss}. Passing to the limit gives $c\le C e^{-c_* T^2}$
for every $T$. This contradiction proves Theorem~\ref{thm:phase}.
\section{A converse for several fast and slow fields}\label{sec:systems}

Suppose every fast direction contributes to the slow flux, so that
the fast-to-slow block of $D$ is injective. At a scalar decay rate the
slow rows of the eigenvalue equation then determine the entire
eigenframe. By Theorem~\ref{thm:phase} one can test for a scalar
matrix at equilibrium, without assuming real spectrum along the branch.
We give the converse at a transverse crossing of this type.

\subsection{Conditions on the equilibrium matrices}
Use \eqref{eq:many}--\eqref{eq:stability}, with $p$ fast and $q$ slow
components, and put
\[
 D=\mat{D_{11}}{D_{12}}{C}{D_{22}},\qquad
 A_0=-f_u(x,0),\qquad A_*(x,\xi)=-f_u(x,h(x,\xi),\xi).
\]
Suppose $J=\D_z g(x,0)$ is constant. We specify the equilibrium
assumptions on the level under consideration. The derivative on an
eigenspace means the compression by its spectral projection.

\begin{definition}\label{def:level}
We consider $\Theta\ge0$ with a rate $d>0$ satisfying the following
conditions.
\begin{itemize}
\item For $\Theta=0$, $S_0=dI$.
\item For $\Theta>0$, $M_*(r)=rD-R_0/\Theta$ at $r=1$ has eigenvalue
$d$ semisimple of multiplicity $q$, and all remaining real parts are
larger. If $\Pi_*$ is its spectral projection at $d$, the compression
$\Pi_* D|_{\im\Pi_*}$ is positive stable. For $r\ge0$, $r\ne1$, the
matrix $M_*(r)$ has no eigenvalue with real part $d$.
\end{itemize}
\end{definition}

For positive product there are then exactly $q$ eigenvalues with
real part below $d$ at $0\le r<1$ and none at $r>1$. Indeed, in a
smooth local frame the group has matrix
$dI+(r-1)(D_*+O(r-1))$, where $D_*$ represents the compression.
To see the derivative, differentiate the matrix intertwining equation
and project at $r=1$. Terms from differentiating the frame cancel
because the group is scalar. The count follows near one, and elsewhere
by continuity. Write $E_*(r)$ for the group of dimension $q$ on
$[0,1]$, including its limit at one.

For a prescribed family of cuts we include the linear test at the actual
parameters. Take
\begin{equation}\label{eq:vcut}
 n\le\Theta/\eps<n^+\quad(\Theta>0),\qquad
 \theta=o(\rho)\quad(\Theta=0).
\end{equation}
In the second case one choice is $n\le\eps^{-1/3}<n^+$.
On retained modes let $\mathcal E_n(r)$ denote the spectral group
continuing $E_*(r)$ for
\begin{equation}\label{eq:Mkin}
 M_n(r)=rD-R_0/\theta-J/\nu,\qquad r=|k|^2/\nu .
\end{equation}
For $\Theta=0$ use the group of $q$ bounded eigenvalues, as in
Lemma~\ref{lem:matrix}. The groups are well defined uniformly on the
retained interval for large $\nu$. Let $\sigma_i$ be the largest real
part on the retained groups and $\sigma_o$ the smallest real part
over all omitted modes of \eqref{eq:Mkin}. The latter minimum exists by
positive stability of $D$.

\begin{mainthm}\label{thm:vector}
Assume \eqref{eq:many}--\eqref{eq:stability}, constant $J$ and
Definition~\ref{def:level}. Suppose $C$ is injective. For
a sequence satisfying \eqref{eq:vcut}, graphs on a fixed ball with
uniform slopes and uniform normal domination exist for all sufficiently
large indices if and only if the following conditions hold.
\begin{enumerate}
\item At positive product $V:E_*(r)\to\R^q$ is an isomorphism for
$0\le r\le1$. At either product
$\liminf\nu(\sigma_o-\sigma_i)>0$.
\item For a constant real $p\times q$ matrix $K$,
\begin{equation}\label{eq:vector}
 CK+D_{22}=dI,\qquad
 A_*(x,\xi)(h_v(x,\xi)-K)=\Theta(D_{11}K+D_{12}-Kd)
\end{equation}
on a neighborhood of zero.
\end{enumerate}
The constructions satisfy Theorem~\ref{thm:dynamics} with
$\rho_*=\rho$ and $\Lambda=1$. The projection
condition and \eqref{eq:vector} are necessary for \emph{any} sequence
with $\theta\to\Theta$ admitting such graphs. The gap condition in \sml{1} is automatic
under \eqref{eq:vcut} if $J$ is scalar. A nonlinear branch can satisfy
\eqref{eq:vector} at most at one product. Sufficiency holds also for
noninjective $C$ if a constant $K$ satisfying \eqref{eq:vector} is given.
\end{mainthm}

\subsection{Necessity and uniqueness of the product}
To prove necessity in Theorem~\ref{thm:vector}, at positive product
apply \eqref{eq:matrixtest} with $0<r_-\le1=r_+$ at zero.
Only $E_*(r_-)$ can contain the range of the right inverse in that
inequality, so $V$ is an isomorphism there. At $r=0$ the group is the
critical space. At equilibrium the spectral projection argument of
Section~\ref{sec:necessity} gives exactly $q$ tangent directions on
each retained wave and none on omitted waves. They must be the $q$
slowest on each retained wave, hence $\mathcal E_n(r)$ for large
indices. Applying \eqref{eq:dom} for arbitrarily long times at zero
gives $\nu(\sigma_o-\sigma_i)\ge\beta$.

By Theorem~\ref{thm:phase} the slow group at every small state at the
cut has matrix $dI$. At positive product write its frame as
$\bino{K(x,\xi)}I$. The bottom row gives $CK(x,\xi)+D_{22}=dI$.
Thus $K$ is constant by injectivity and the top row gives
\eqref{eq:vector}. At zero product $Ch_v+D_{22}=dI$ yields
$h_v=H=K$. This argument uses only convergence of the product.

If two different products give the same $d$, their matrices $K$ coincide,
so subtraction in \eqref{eq:vector} gives $D_{11}K+D_{12}-Kd=0$ and
$h_v=K$. For distinct $d$ the difference of the two matrices $K$ is a right
inverse of $C$ times a nonzero scalar. Thus $C$ is invertible.
Subtracting \eqref{eq:vector} first at the two products and then at
$\xi=0$ gives $A_*=A_0$. Hence $h_v=H$.

\subsection{Separation on the discrete modes}
To prove sufficiency in Theorem~\ref{thm:vector}, we set $w=u-Kv$. At positive product, $E_*(1)$ has
$w=0$ by \eqref{eq:vector} at zero. We verify the complete linear
estimate of Lemma~\ref{lem:green} in these coordinates with $h_k=1$.
At the same time we justify why only a positive gap in physical time
is needed in Theorem~\ref{thm:vector}.

At positive product put $r_*=\Theta/\theta$, so $|r_*-1|\le\rho$.
For $r$ near one, before subtracting $J/\nu$, the group in
\eqref{eq:Mkin} has matrix
\begin{equation}\label{eq:spliteigen}
 d r_* I+(r-r_*)\,D_1(r/r_*),\qquad D_1(1)=D_* ,
\end{equation}
since $rD-R_0/\theta=r_* M_*(r/r_*)$. Here $D_1$ is smooth and positive
stable. Choose $d_0>0$ smaller than the real parts on this compact
neighborhood and put $\sigma_c=d r_*+d_0(1-r_*)$. On retained modes
$r\le1-\rho\le r_*$, all real parts in \eqref{eq:spliteigen} are
at most $\sigma_c-d_0(1-r)$. On omitted modes $r\ge1+\rho\ge r_*$,
they are at least $\sigma_c+d_0(r-1)$. Moreover the matrices minus
$\sigma_c I$, divided by $r-1$, form a bounded family with real parts
at least $d_0$. At zero product take $\sigma_c=d$. On bounded
$r$ intervals the slow matrix before subtracting $J/\nu$ is
$rdI+O(\theta r^2)$, and $\theta=o(\rho)$ gives the same estimates
near one with a smaller $d_0$. In particular if $J=\zeta I$ we just
subtract $\zeta/\nu$ from $\sigma_c$, which proves the claimed
automatic gap.

With general $J$, in smooth frames the change of the slow matrix is
$O(1/\nu)$ uniformly on bounded $r$ intervals near one. For positive
product this follows from the resolvent formula. For zero product use
that formula for $\theta M_n(r)$, a perturbation of size
$O(\theta/\nu)$, then divide by $\theta$. When $\nu\rho$ is larger
than a sufficiently large fixed constant the preceding uniform
separation persists, with smaller margins, by compactness after
division by $r-1$. Take $\sigma_0=\sigma_c$ on that part of the
sequence. When $\nu\rho$ is bounded by that constant use
$\sigma_0=(\sigma_i+\sigma_o)/2$. We have
$|\sigma_0-\sigma_c|\le C\rho$ there. Indeed on each of the two
adjacent modes the group differs from $\sigma_c I$ by $O(\rho)$,
and the assumed positive gap orders the two extrema. For
$|r-1|\le C_1\rho$ the matrices relative to $\sigma_0$, divided by
$r-1$, are bounded and have real parts uniformly positive by the
gap condition. For $|r-1|>C_1\rho$ close to the cut use the preceding
perturbation argument with $C_1$ large.

All these conclusions persist for \eqref{eq:sigma} with $\eta$ small.
Away from a neighborhood of one there is strict separation on compact
intervals by Definition~\ref{def:level} or the expansion at zero
product. At large $r$ use Step 2 of Lemma~\ref{lem:green}. On
$[0,1+\delta_0]$ the group projects isomorphically by $V$ with
bounded inverse, by \sml{1} and compactness at positive product and by
the critical frame at zero product. Its $w$ component is $O(g_k)$
on discrete modes, since near one this component is
$O(|r-r_*|+\nu^{-1})$ at positive product and
$O(\theta(r+\nu^{-1}))$ at zero product. The complementary group has
scaled rates above $\sigma$ by at least $c_*/\theta$. Its slow
coordinate and the slow projection of $E_f$ are
$O(\theta(r+\nu^{-1}))$ by the projection expansion at $r=0$
and compactness. Thus the bounds on the exponential kernels used in
Lemma~\ref{lem:green} follow from the compact positive stable families
just obtained. The factor $O(g_k)$ is precisely what is needed in
the slow time integral for $w$. This proves \eqref{eq:greenest} and
its finite-interval version, with $J_0$ the normalized lift on the
retained groups.

\subsection{The reaction derivative in the annular expansion}
For sufficiency in Theorem~\ref{thm:vector} we now transfer the
nonlinear construction, from the annular expansion through the slope
and boundary estimates. No assumption on the
rank of $H-K$ is necessary. In fact with
\[
 \mathsf H=h-Kv,\qquad
 N(w,v)=f(x,w+Kv,v)+A_0(w-(H-K)v)
\]
the condition used in \eqref{eq:annjet} is exactly
\begin{equation}\label{eq:rank}
 N_v(\mathsf H(v),v)
    =A_*(x,v)(h_v(x,v)-K)-A_0(H-K)=0 .
\end{equation}
In particular $\mathsf H_v=A_*^{-1}A_0(H-K)$ has constant kernel,
but need not be injective or surjective.

Use the annulus of Section~\ref{sec:modes}, taking it small enough
for the group separation just proved. Set $\mathcal C=\zeta=0$, $\mathcal U=0$, $S=I$,
so $\Phi,G_D$ and the phase corrections vanish. The regular source is the
ordinary nonlinear remainder in the new coordinates divided by $\nu$.
Before division by $\theta$ the fast source is
\[
 N(w,v_o)+E(w,v_o)v_a+Q(w,v_o,v_a)[v_a,v_a],
 \qquad E(w,v_o)=N_v(w,v_o).
\]
This is vector Taylor expansion, with a smooth bilinear coefficient
$Q$. Clip the inputs and the entries of $E$ by \eqref{eq:clip}.
Steps~1--3 of Lemma~\ref{lem:extension} use only the norms of these
finitely many components, the factor $\rho$ on $Y$ and the annular
support of $v_a$. Thus \eqref{eq:weakder} and \eqref{eq:strongval}
hold, and the construction through Lemma~\ref{lem:values} applies.
For \eqref{eq:pointE} use \eqref{eq:rank} at $v_\ell$ and the same
high-frequency bound. In \eqref{eq:pointy} invert $A_0$ in place of
$a_0$. This proves restriction to the original system.

For completeness, in Lemma~\ref{lem:low} the low slow generator has
norm $O(\mu)$ by the group expansion at $r=0$, and the projection of
the fast source before division by $\theta$ costs $O(\theta\mu)$.
The forward fast kernel for the first step is $e^{-A_0\tau/\theta}$
with weighted integral at most $C\theta$. In Step~2 the unweighted
fast group has the same integral bound, and the slow propagator is
bounded by $C e^{C\mu|\tau|}$ on this low projection.
In Step~3 use $F_*=f(x,w+Kv,v)$. Convolution with the stable matrix
kernel in the equations for the two defects gives the same estimates,
and the derivative of \eqref{eq:rank} is zero. Thus \eqref{eq:Ylow}
and the estimates of Lemma~\ref{lem:capest} without the phase terms hold.
For \eqref{eq:defectD} the spectrum of $A_0/\theta$ lies above
$\sigma+\delta_1$ in real part by at least $c_*/\theta$, by
Definition~\ref{def:level} at $r=0$ or by $\theta\to0$. This gives
the weighted kernel bound used in Case~1 of
Section~\ref{sec:dslopes}.

Finally \eqref{eq:rank} gives \eqref{eq:Ephys} along actual
solutions by the same subtraction at $v_\ell$. In
Lemma~\ref{lem:source} the terms involving the time change are
absent. The boundary argument, tracking and comparison therefore
apply, using closeness of the averaged $f_u$ to $-A_0$ in
\eqref{eq:ystrong}. This proves the converse and completes
Theorem~\ref{thm:vector}.

\subsection{A criterion using one inner product}
The projection and separation hypotheses can often be checked by
the variational principle. The following consequence does not presume
that the equilibrium has a repeated eigenvalue at the proposed cut.

\begin{cor}\label{cor:sa}
Under \eqref{eq:many}--\eqref{eq:stability}, suppose $C$ is injective,
$J$ is constant scalar and $D,R_0$ are self-adjoint
in one fixed inner product. At positive $\Theta$ assume that the
$q$th eigenvalue of $\Theta D-R_0$ in increasing order is strictly
below $a_*=\min\spec A_0$. Then graphs on a fixed ball with uniform
slopes and uniform normal domination along some sequence with product
limit $\Theta\ge0$ exist exactly under the following conditions.
At positive product the first $q$ eigenvalues of $\Theta D-R_0$ all
equal $\Theta d$ for some $d>0$, and at zero product $S_0=dI$.
In either case \eqref{eq:vector} holds. When these conditions hold one
can choose the cut for every small $\eps$.
\end{cor}

\begin{proof}
The fast and critical spaces are orthogonal as the range and kernel
of $R_0$. The compression of $D$ to the critical space represents
$S_0$ in slow coordinates, hence $S_0$ has real spectrum. At positive
product the $(q+1)$st eigenvalue of $rD-R_0$ is at least $a_*$
for $r\ge0$ by testing on the fast space. Thus at positive product the surjectivity in
Theorem~\ref{thm:packets} requires the first $q$ eigenvalues to
coincide. At zero product the same theorem and self-adjointness
of the compression give $S_0=dI$.
When the first $q$ eigenvalues coincide at the proposed positive
product, the compression of $D$ is positive definite. Each ordered
eigenvalue increases with slope bounded below by $\min\spec D>0$
in the sense of differences. This gives Definition~\ref{def:level}.
For $r\le1$ the Rayleigh quotients of $M_*(r)$ on $E_*(r)$ are
strictly below $a_*/\Theta$, a lower bound on the fast space.
So $V$ is injective there, hence an isomorphism. The result now
follows from Theorem~\ref{thm:vector}.
\end{proof}

\subsection{A coupled example in every size}
We first pair $q\ge2$ fast fields with $q$ slow fields.
For $C=\diag(c_i)$ with distinct $1\le c_i\le2$, set
\begin{equation}\label{eq:cyclic}
 D=\mat{2I}{C}{C}{2I+C^2/4},\qquad
 f_i(u,v)=-u_i+(u_{i+1}+c_{i+1}v_{i+1}/4)^2
\end{equation}
with cyclic indices. Take any smooth $g$ vanishing at zero with zero
derivative there. The Schur complement $2I-C^2/4$ is positive definite.
Here $A_0=I$, $H=0$ and $R_0$ is symmetric. The reduced diffusion at
zero has $q$ distinct speeds. Yet at $\Theta=1/4$ the matrix
$\Theta D-R_0-I/2$ is positive semidefinite with kernel
$u=-Cv/4$, by taking the Schur complement of its top block $I$.
For $K=-C/4$ and $w=u-Kv$ the fast reaction and its nonlinear
remainder are
\[
 f_i(w-Cv/4,v)=-w_i+c_i v_i/4+w_{i+1}^2,\qquad
 N_i(w,v)=w_{i+1}^2 .
\]
Thus at fixed $w$ the derivative of $f(w-Cv/4,v)$ in $v$ is $C/4$,
while $N_v=0$. For $d=2$ we have $CK+D_{22}=2I$ and
$A_0(H-K)=C/4=\Theta(D_{11}K+D_{12}-Kd)$, so \eqref{eq:rank}
gives \eqref{eq:vector}.
The branch is curved in every component, since
$h_i(v)=c_{i+1}^2 v_{i+1}^2/16+O(|v|^3)$.
The same cut works for all these fields.

In fact no other finite product is possible.
For $\Theta>0$, Theorem~\ref{thm:packets} at the equilibrium requires
the lowest eigenspace of $D-R_0/\Theta$ to project onto all $q$ slow
components. Hence all $q$ two-dimensional blocks of $\Theta D-R_0$
have a common lowest eigenvalue $\lambda$. The determinant of each
block after subtracting $\lambda I$ is
\[
 (1+2\Theta-\lambda)(2\Theta-\lambda)
   +c_i^2\Theta\big((1+2\Theta-\lambda)/4-\Theta\big).
\]
Both coefficients must vanish. Since $\Theta>0$ this gives
$\lambda=2\Theta$ and $\Theta=1/4$. Product zero fails the test on
$S_0$.

The derivative in \eqref{eq:rank} may vanish even when the transformed
branch has deficient rank and the fast Jacobian varies along its
fibers. In this second example we take two fast and three slow fields.
Let $e_1,e_2,e_3$ be the standard basis of $\R^3$ and set
\[
 \begin{gathered}
 D_{11}=2I_2,\qquad C=(e_1,e_2),\qquad
 D_{12}=\bino{e_1^T}{0},\qquad D_{22}=2I_3+e_1e_1^T/4,\\
 f_1=(v_1^2/2-u_1)/(1+4v_1),\qquad f_2=-(1+v_3)u_2,\qquad g=0 .
 \end{gathered}
\]
Here $A_0=I$, $H=0$. Diffusion separates into a positive definite
first pair, a triangular second pair of speed $2$, and a scalar of
speed $2$. This proves \eqref{eq:stability}, since the fast diagonal
in each pair only increases in the decay matrix. For $\Theta=1/4$
the first pair has the crossing in \eqref{eq:cyclic} with $c_1=1$.
The other slow rates are both $2r$ and the other fast rate is $4+2r$
in $M_*(r)$. These blocks give Definition~\ref{def:level} and the
projection isomorphisms. With $d=2$, $K=-D_{12}/4$,
\eqref{eq:vector} holds since $(v_1+1/4)/(1+4v_1)=1/4$.
The transformed branch has rank one. At a fixed value of
$\mathsf H(v)$ the derivative of $f_2$ in $u_2$ can still vary
with $v_3$. Thus a reaction depending only on $w$ plus a constant
linear function of $v$ cannot agree to first order on this branch.
\section{Unit spectral gaps with different admissible cutoffs}\label{sec:arith}

We return to the two bounds of Theorem~\ref{thm:quant}.
In dimensions two and three the arrangement of the waves near
the cut can change how fast the cutoff may grow even at a fixed unit gap.
We first give the estimates on $\mathfrak d_\alpha$, which apply
to all the equations in that theorem.

\subsection{Three equally spaced wave vectors in an annulus}
For comparison, Guo and Ilyin \cite[Theorem~2.1, Remark~2.2,
Proposition~2.3]{GI} prove separation by any fixed distance in some
planar annuli of width at least $C\lambda^a$, $0<a<1/4$,
where $\lambda$ is the squared inner radius and width is the
difference of squared radii. For width $C\lambda^{1/4}$, $C>4\sqrt2$,
every sufficiently large such annulus contains two lattice points
at distance one. Guo \cite[Lemma~3.4, Remark~3.5]{Guo} obtains
separation by $\lambda^{a/2}$ in annuli of half-width at least
$C\lambda^a$ for $0<a<1/6$ in a construction of inertial manifolds.
These separation statements do not prescribe two occupied levels.
For \eqref{eq:triple} we need a lower bound only on triples in
arithmetic progression, with a weight on their direction. We will
require consecutive represented energies at the center.

\begin{prop}\label{prop:plane}
In dimension two, for every sufficiently large $Y$ one can choose
an integer $M\in[Y,2Y]$ such that
\begin{equation}\label{eq:plane}
 n=36M^4+4M^2,\qquad n^+=n+1,\qquad
 \mathfrak d_\alpha\asymp_\alpha \nu^{1/4}\quad(\alpha\ge8).
\end{equation}
\end{prop}

\begin{proof}
The two representations are
\[
 n=|(6M^2,2M)|^2,\qquad n+1=|(6M^2-1,4M)|^2 .
\]
The upper bound is \eqref{eq:tripleorder} and the estimate on $d_\perp$
following Theorem~\ref{thm:quant}. By monotonicity it suffices to
bound $\mathfrak d_8$ from below. We reduce the assertion to avoiding
small fractional parts and then count the excluded $M$.

\smallskip\noindent\textbf{Step 1. A necessary approximation for a small triple.}
Fix $0<c_0<1$. If $\mathfrak d_8<c_0Y$, by \eqref{eq:tripleorder}
there are $i$ and a primitive $q$ such that, with $Q_1=\la q\ra$,
\[
 \big||i|^2-\nu\big|+|i\cdot q|+|q|^2
                \le C c_0 Y Q_1^{-8}.
\]
Indeed dividing $q$ by any common divisor only decreases the
left side and the weight. In particular $Q_1\le C Y^{1/8}$.
By $|q|^2|i|^2=\det(i,q)^2+(i\cdot q)^2$,
\[
 \big||q|\sqrt\nu-|\det(i,q)|\big|
 \le C\left(\frac{c_0 Q_1^{-7}}{Y}+c_0^2 Q_1^{-17}\right).
\]
Since $\sqrt\nu=6M^2+1/3+O(Y^{-2})$, writing
$\|x\|_{\R/\Z}$ for distance to the nearest integer gives
\begin{equation}\label{eq:frac}
 \left\||q|(6M^2+1/3)\right\|_{\R/\Z}
                \le C_1 c_0 Q_1^{-4}
\end{equation}
for large $Y$ depending on $c_0$, with $C_1$ absolute.
If $|q|$ is integral it is prime to three, since two squares
sum to zero modulo three only when both entries vanish modulo
three. Then \eqref{eq:frac} is impossible for sufficiently small
$c_0$. The shift by $1/3$ in the radius excludes this case.

\smallskip\noindent\textbf{Step 2. Irrational lengths.}
Suppose $|q|$ is irrational. For any positive integer $h$ we have
\begin{equation}\label{eq:weyl}
 \left|\frac1Y\sum_{Y\le M\le2Y}
           \exp(2\pi\mathrm i h |q|(6M^2+1/3))\right|
 \le C\sqrt{\frac{hQ_1\log(2Y)}Y}.
\end{equation}
Indeed, squaring the unnormalized sum in modulus, differencing by
$j$ and summing a geometric series gives the bound
\[
 C Y+C\sum_{1\le j\le Y}
             \min\{Y,\|12h j |q|\|_{\R/\Z}^{-1}\}.
\]
The points $12h j |q|$ modulo one, including zero for $j=0$,
are separated by at least $c/(hY Q_1)$.
For a difference $j'\ne0$ use the nonzero integer difference of
the squares of $12h j' |q|$ and its nearest integer and divide by
the sum of their absolute values. Ordering by distance to zero now
gives $O(hY Q_1\log(2Y))$, proving \eqref{eq:weyl}.

Setting $\xi=C_1 c_0 Q_1^{-4}\in(0,1/8)$, we choose a positive integer
$L$ comparable to and no larger than
\[
 \min\{(4\xi)^{-1},(Y/(Q_1\log(2Y)))^{1/3}\}.
\]
On $\|x\|_{\R/\Z}\le\xi$ the Fej\'er kernel
$L^{-1}|\sum_{j=0}^{L-1}e^{2\pi\mathrm i jx}|^2$ is at least
$c L$ by the sine formula. Its Fourier coefficients have modulus
at most one and vanish for $|h|\ge L$. Thus the number of $M$
satisfying \eqref{eq:frac}, divided by $Y$, is at most
\[
 C\left(L^{-1}+\sqrt{L Q_1\log(2Y)/Y}\right)
 \le C'\left(c_0 Q_1^{-4}+(Q_1\log(2Y)/Y)^{1/3}\right).
\]
Summing over $Q_1\le C Y^{1/8}$ gives at most
$C''c_0+O(Y^{-1/24}\log(2Y)^{1/3})$, since
$\sum_{q\in\Z^2}\la q\ra^{-4}<\infty$. For small $c_0$ this
leaves an allowed $M$ in every such interval.
\end{proof}

\subsection{Simultaneous exclusion of triples in dimension three}
Consider a fixed finite family of rational quadratic polynomials in two
variables whose quadratic parts have negative discriminant. Their
values on $\Z^2$ omit common intervals $[x,x+c\log x]$ for some $c>0$
and arbitrarily large $x$ \cite[Theorem~4.3, Corollary~4.4]{GG}.
For a fixed nonempty finite set of negative discriminants, let
$(s_j)$ list in increasing order the positive integers represented
by at least one integral binary quadratic form with discriminant
in that set.
\.Zmija \cite[Theorem~1.1]{Zmija} gives an explicit positive lower
bound for $\limsup_j(s_{j+1}-s_j)/\log s_j$.

Guo and Ilyin \cite[Theorem~2.5, Proposition~2.6]{GI} obtain
separation by any fixed distance in some shells of width at least
a constant times $\sqrt{\log\lambda}$, and a distance-one pair in
every large shell of width $C\lambda^{1/8}$ for sufficiently large $C$.
Gal and Guo \cite[Proposition~4.5]{GG} state separation by any fixed
distance for squared radii in $[L-h,L+h]$ with $h>c\log L$ at
arbitrarily large $L$. We do not use this assertion. See
\cite[\S4.4]{GI} for the implications of larger widths for gaps
between sums of two squares.
At fixed width and distance, \cite[Lemma~3.2]{LuMulti} also preserves a
prescribed energy gap on translates with bounded waiting time.

For a step $q$ we use the planes $i\cdot q=w$ as in
\cite[(3.6)]{LuMulti}. The range of $w$ already grows with the
width for fixed $q$ in \cite[(4.20)--(4.29)]{GI}. Here the set
of steps to be tested also grows. We need a weighted bound for
all directions with two consecutive occupied levels $n,n+1$ at the
center, choosing $n\in[X,2X]$ for every sufficiently large $X$.
We prescribe one congruence for all the planes using an integer
which cannot be a sum of three rational squares.

\begin{prop}\label{prop:space}
Let $m=3$ and $\alpha>2$. For every sufficiently large $X$ there
exists an integer $n\in[X,2X]$ such that
\begin{equation}\label{eq:space}
 n,n+1\in\cS_3,\qquad \mathfrak d_\alpha\ge c_\alpha\sqrt{\log n}.
\end{equation}
\end{prop}

\begin{proof}
We first control the size of the modulus and then exclude each
possible triple by a ternary quadratic form.

\smallskip\noindent\textbf{Step 1. A common residue.}
Fix a large integer $J$. At $\nu=n+1/2$, if $\mathfrak d_\alpha<J$,
then for some $i,q$ the integers $d=|q|^2$, $w=i\cdot q$ and
$h=|i|^2-n$ satisfy
\begin{equation}\label{eq:triprange}
 1\le d\le W_d,\qquad |w|,|h|\le W_d,\qquad
 W_d=4J(1+d)^{-\alpha/2}.
\end{equation}
Indeed $d\le2B_\nu(i,q)$ by second differences and $B_\nu(i,q)\ge1/2$.
For an integer $L\equiv7\bmod 8$ in $[400J^2,401J^2]$ put
\[
 T=d(L+16h)-16w^2 .
\]
For all the triples of integers in \eqref{eq:triprange},
$0<T\le C d J^2\le C'J^3$.

We can choose $L$ so that the union of the odd prime divisors of
all these $T$ has cardinality $O_\alpha(J^2/\log J)$. For primes
up to $J^2$ this is Chebyshev's bound $\pi(x)\le C x/\log x$ for
$x\ge2$ \cite[Theorem~3.5]{Pollack}. For $p>J^2$, at fixed $d,w,h$,
the congruence $p\mid T$ allows at most one $L$ in the interval,
since $p>d$. There are $O(dJ^2/\log J)$ primes to consider and
$\asymp J^2$ possible $L$. Averaging the number of such prime
divisors, counted separately for each $d,w,h$, gives at most
\[
 \frac{C}{\log J}\sum_{1\le d\le W_d}d W_d^2
 \le \frac{C_\alpha J^2}{\log J},
\]
as $\alpha>2$. This proves the choice.

Include all odd primes up to $J^2$ in the union. For each prime in
this set take the least power exceeding $C'J^3$, and let $M_0$ be
the product of these powers. Thus $\log M_0\le C_\alpha J^2$.
Impose
\begin{equation}\label{eq:commonres}
 n\equiv1\bmod 8,\qquad 16n\equiv L\bmod M_0 .
\end{equation}
For $J=\lfloor c\sqrt{\log X}\rfloor$ with $c>0$ sufficiently small,
$8M_0<X$. By the Chinese remainder theorem a solution lies in
$[X,2X]$. Both $n$ and $n+1$ are represented by the three-square
theorem \cite[Theorem~4.9]{Pollack}.

\smallskip\noindent\textbf{Step 2. Exclusion on a plane.}
Suppose a triple in \eqref{eq:triprange} is realized by $i,q$.
Choose a nonzero integer vector $r\perp q$ with $b=|r|^2\le d$
by rotating two coordinates of $q$ through a right angle and
setting the third to zero. For $x=4i$ put $U=x\cdot r$ and
$V=x\cdot(q\times r)$. Orthogonal decomposition gives
\[
 V^2+dU^2=b T',\qquad T'=d(16n+16h)-16w^2 .
\]
We show that $V^2+dU^2=bT$ must then have a rational solution.
Write $d=d_0 u^2$, $bT=c_0 v^2$ with $d_0,c_0$ squarefree and
$g=\gcd(d_0,c_0)$. The required conic in homogeneous coordinates is
\begin{equation}\label{eq:ternary}
 g Y^2+(d_0/g) Z^2=(c_0/g) W^2 .
\end{equation}
In fact $(Y,Z,W)=(V/g,u U,v)$ solves \eqref{eq:ternary} with
the right side multiplied by $T'/T$.

For squarefree pairwise coprime nonzero integer coefficients of
mixed signs, Legendre's theorem \cite[Theorem~4.11]{Pollack}
gives a nonzero integral zero of a diagonal ternary form if the
negative product of any two coefficients is a square modulo the
third. At every odd prime $p$ dividing a coefficient in
\eqref{eq:ternary}, $T'/T$ is a unit congruent to $1$ modulo $p$,
by \eqref{eq:commonres} and the power used in $M_0$. Here $p$
divides $d$, $b$ or $T$. Scale the solution of the multiplied
equation to a primitive integer triple. The two coordinates with
unit coefficients cannot both vanish modulo $p$, since the third
coefficient has valuation one. Reduction modulo $p$ thus gives
the required square condition. It is automatic modulo two, so the
criterion holds by squarefreeness.

In a nonzero solution of \eqref{eq:ternary} we have $W\ne0$.
After scaling to $W=v$ we obtain rational $V=gY$, $U=Z/u$.
The rational vector
\[
 \frac{4w}{d}q+\frac{U}{b}r+\frac{V}{db}(q\times r)
\]
has squared length $L+16h\equiv7\bmod8$. This is impossible.
A least common denominator must be odd by reducing the sum of
squares modulo four after clearing denominators. Its square is
then $1$ modulo eight, and three squares cannot sum to $7$
modulo eight. Thus $\mathfrak d_\alpha\ge J$, as desired.
\end{proof}

\subsection{How large can the cutoff be at zero product?}
To see the different scales on the same equation, consider
\eqref{eq:pde} with
\begin{equation}\label{eq:arithmodel}
 D=\mat2112,\qquad f(u,v)=-u/(1+v),\qquad g=0 .
\end{equation}
For $\theta\to0$ the contrast \eqref{eq:contrast} on a fixed small
interval is comparable to $\theta$, since $H=0$,
$\kappa(\theta)=-\theta+O(\theta^3)$ and $a(v)=1/(1+v)$.

\begin{mainthm}\label{thm:arith}
Consider \eqref{eq:arithmodel} on $\T^2$ or $\T^3$ with
$\eps n\to0$. Require graphs on a fixed ball with uniform slopes
and uniform normal domination.
\begin{enumerate}
\item At $n=N^2$ we have $n^+=n+1$, and such graphs exist if and
only if $\eps\nu^2=O(1)$.
\item For every sufficiently small $\eps>0$ one can choose
$n^+=n+1$ with $\eps\nu^2\to\infty$ admitting such graphs. In
two dimensions one can achieve
\begin{equation}\label{eq:sharpPower}
 \eps\nu^2\asymp\nu^{1/4},\qquad n\asymp\eps^{-4/7},
\end{equation}
and $\eps\nu^2=O(\nu^{1/4})$ is necessary on every planar family
satisfying the requirements. In three dimensions one can achieve
\begin{equation}\label{eq:logpower}
 \eps\nu^2\asymp\sqrt{\log\nu},\qquad
 n\asymp\eps^{-1/2}(\log(1/\eps))^{1/4}.
\end{equation}
All constructions satisfy Theorem~\ref{thm:dynamics}.
\end{enumerate}
\end{mainthm}

\begin{proof}
\textbf{(1)} Apply Theorem~\ref{thm:quant} with
$d_\perp=1+1/\sqrt2$.

\smallskip\noindent\textbf{(2)}
The necessity in two dimensions follows from
Theorem~\ref{thm:quant} and $d_\perp=O(\nu^{1/4})$.
Take $Y=\eps^{-1/7}$ in Proposition~\ref{prop:plane}.
Since $s_-\ge8$ we have $\nu\omega=O(\mathfrak d_{s_-})$
and \eqref{eq:sharpPower}. In dimension three use
Proposition~\ref{prop:space} with $\alpha=s_-$ and
$X=\eps^{-1/2}(\log(1/\eps))^{1/4}$. We obtain
\eqref{eq:logpower} and $\nu\omega=O(\mathfrak d_{s_-})$.
Theorem~\ref{thm:quant} gives the required graphs in both dimensions.
\end{proof}

We leave the optimal order in dimension three open. If
$\eps\nu^2/\sqrt{\log\nu}\to\infty$ on a family with the required
estimates, there must be gaps larger than logarithmic between sums
of two squares. Indeed, by Theorem~\ref{thm:quant} and
\eqref{eq:tripleorder}, $d_\perp\ge c\eps\nu^2$. By
\eqref{eq:triple} there is no sum of two squares in
$(\nu-(d_\perp-1)^2,\nu]$. This is the same obstruction as
in the shell problem of \cite[\S4.4]{GI}. In the other direction,
a large gap between sums of two squares can give a large $d_\perp$.
For instance, the range of prescribed gaps in
\cite[Theorem~1]{Chen} extends beyond logarithmic order. A lower
bound on $\mathfrak d_\alpha$ in \eqref{eq:space} also requires
control of the nonaxial directions.
\section{Curvature, relaxation and oscillation}\label{sec:apps}

Theorem~\ref{thm:arith} separated cutoffs with the same spacing. We now
study how the local reaction law selects the scale. We start with a
reversible reaction and then vary the nonlinear relaxation while keeping
both the equilibrium linearization and the limiting PDE fixed. The last
examples test the fast threshold and oscillatory rates.

\subsection{Reversible reactions with power laws}
For two mobile species in fast reversible reaction, Bothe and Hilhorst
\cite[p.~125]{BH} study convergence to nonlinear diffusion. We ask
when the total concentration supplies coordinates for a dominated
graph. Use the periodic version of \cite[(1), (4)--(6)]{EHO}
with unit exchange factors and power laws,
\begin{equation}\label{eq:powers}
 \begin{split}
 U_t&=d_1\Delta U+\eps^{-1}(b_2 W^\ell-b_1 U^k),\\
 W_t&=d_2\Delta W-\eps^{-1}(b_2 W^\ell-b_1 U^k).
 \end{split}
\end{equation}
Here $d_1,d_2,b_1,b_2>0$, $d_1\ne d_2$, and $k,\ell$ are positive
integers. We center the system at any positive balance
$b_1 U_0^k=b_2 W_0^\ell=r_*$ and set
$u=U-U_0$, $v=U+W-U_0-W_0$. For $k=1,\ell=2$ the same change of
variables appears in \cite[(1.2)--(1.4)]{DKSTT}. The diffusivity
difference in \eqref{eq:powers} stays fixed as $\eps\to0$.

\begin{cor}\label{cor:powers}
For \eqref{eq:powers} there are graphs over $Pv$ on a fixed ball
with uniform slopes and uniform normal domination along some sequence
$\eps\to0$, $n\to\infty$ if and only if $k=\ell$. For $k=\ell>1$
every such sequence has $\eps n\to0$.
\end{cor}

\begin{proof}
In the coordinates $u,v$ we have $D=\mat{d_1}0{d_1-d_2}{d_2}$.
Parametrize the branch by $r=b_1 U^k=b_2 W^\ell$. Write
\[
 P_2(r)=\ell b_2^{1/\ell}r^{1-1/\ell},\qquad
 P_1(r)=k b_1^{1/k}r^{1-1/k}.
\]
Then $\dd v/\dd r=P_1^{-1}+P_2^{-1}>0$, $a=P_1+P_2$ and
$h_v=P_2/a$. In particular $0<H<1$ and $S_0>0$. At an admissible
product $\kappa$ is neither zero nor one by \eqref{eq:kappa}, since
$L(\kappa)=(d_1-d_2)\kappa(1-\kappa)$. The identity in
\eqref{eq:test} requires
\begin{equation}\label{eq:mass}
 (1-\kappa)P_2(r)-\kappa P_1(r)=\text{constant near }r_* .
\end{equation}
Distinct powers violate \eqref{eq:mass}, including when one is
constant. For equal powers $h_v=H$ and Theorem~\ref{thm:class}
gives zero product. If both powers exceed one, $a$ varies and
\eqref{eq:mass} requires $\kappa=H$, impossible at positive product
by \eqref{eq:kappa}.
\end{proof}

Unequal powers can still permit larger shrinking balls at one scale.
For $k=3,\ell=2$, take $d_1=2$ and $d_2=b_1=b_2=r_*=1$.
Then $a_0=5$, $H=2/5$, $\kappa(3/2)=1/3$ and $\lambda(3/2)=2$.
The first derivative of the left side in \eqref{eq:mass} at $r=1$ is
$1-3\kappa$. At $\kappa=1/3$ the second derivative is $-1/9$.
Since $\kappa'(3/2)=-4/99$, Taylor expansion in $v$ gives, for
$\theta\to3/2$,
\[
 \omega\asymp b|\theta-3/2|+b^2 .
\]
Indeed the linear and quadratic coefficients after scaling $v$ by
$b$ are bounded by a constant times the supremum of the quadratic
polynomial on $[-1,1]$, and the remainder is $O(b^3)$.
When $d_\perp=O(n^+-n)$, Theorem~\ref{thm:quant} therefore allows
exactly $b=O(\sqrt{\rho})$ at $\theta=3/2$. At every other fixed
interior limit it requires and suffices that $b=O(\rho)$.

\subsection{A curved branch with a unique cutoff scale}\label{sec:curved}
We return to \eqref{eq:intro}. Its data in the notation of
Section~\ref{sec:results} are
\begin{equation}\label{eq:example}
 D=\mat2112,\qquad h(v)=v^2/2,\qquad
 f(u,v)=a(v)(h(v)-u),\qquad a(v)=\frac1{1+c_0 v},
\end{equation}
with $g=0$. Here $a_0=1$, $H=0$ and
\[
 \kappa(q)=-\frac{2q}{1+\sqrt{1+4q^2}},\qquad
 \lambda(q)=q(2+\kappa(q)),\qquad
 \Omega_q(v)=\frac{(1+c_0\kappa(q))v}{1+c_0 v}.
\]
The equilibrium levels are admissible precisely for $0\le q\le2/3$,
as $\lambda$ is strictly increasing with $\lambda(2/3)=1$. At
$c_0=3$ the unique solution of the branch identity is
\begin{equation}\label{eq:tuned}
 \Theta_*=\frac38,\qquad \kappa(\Theta_*)=-\frac13,\qquad
 \lambda(\Theta_*)=\frac58 .
\end{equation}
For $c_0=3$ and every sufficiently small $\eps$, the choice
$n=n(\eps)$ with $n\le 3/(8\eps)<n^+$ gives graphs as in
Theorem~\ref{thm:class} by the construction in Section~\ref{sec:modes}.
Whatever the choice of cuts, any such family on a fixed ball must
satisfy $\eps n\to3/8$, since every convergent subsequence of
products in $[0,\infty]$ has that limit. For prescribed cuts the
limit alone does not suffice, as the square levels below illustrate.

At $c_0=0$ we have $\Omega_q(v)=v$ for every admissible $q$, so the
branch identity fails and no such family exists. In \eqref{eq:contrast}
the maximum is $\omega=b$. The two cases have the same linearization
at zero and the same reduced equation $v_t=\Delta(2v+v^2/2)$.

For the rate comparison in Figure~\ref{fig:rates}, divide the smaller
eigenvalue at state $(h(v),v)$ by $q$ and extend to zero. The resulting
rate and its change from the equilibrium value are
\begin{equation}\label{eq:figmetric}
 d_v(q)=2+\frac{2(a(v)v-q)}
      {a(v)+\sqrt{a(v)^2+4q(q-a(v)v)}},\qquad
 \Delta_v(q)=d_v(q)-d_0(q).
\end{equation}
The discriminant is positive for $|v|<1$ where $a>0$, by completing
the square. For $c_0=3$ the zero at $q=3/8$ holds for every sufficiently small
$v$ by \eqref{eq:tuned}. For $c_0=0$ neither curve for $v\ne0$
vanishes on the interval, by the branch test at that state.

\begin{figure}
\centering
\begingroup
\def\curveVaryingAbove{%
  \draw[rateAbove] plot coordinates {%
    (0.000000000,0.150000000) (0.006944444,0.147072388) (0.013888889,0.144088730) (0.020833333,0.141052623)%
    (0.027777778,0.137967836) (0.034722222,0.134838301) (0.041666667,0.131668087) (0.048611111,0.128461382)%
    (0.055555556,0.125222472) (0.062500000,0.121955722) (0.069444444,0.118665547) (0.076388889,0.115356395)%
    (0.083333333,0.112032720) (0.090277778,0.108698964) (0.097222222,0.105359531) (0.104166667,0.102018766)%
    (0.111111111,0.098680937) (0.118055556,0.095350214) (0.125000000,0.092030650) (0.131944444,0.088726170)%
    (0.138888889,0.085440550) (0.145833333,0.082177406) (0.152777778,0.078940184) (0.159722222,0.075732152)%
    (0.166666667,0.072556388) (0.173611111,0.069415776) (0.180555556,0.066313005) (0.187500000,0.063250562)%
    (0.194444444,0.060230733) (0.201388889,0.057255602) (0.208333333,0.054327058) (0.215277778,0.051446790)%
    (0.222222222,0.048616298) (0.229166667,0.045836895) (0.236111111,0.043109711) (0.243055556,0.040435706)%
    (0.250000000,0.037815669) (0.256944444,0.035250234) (0.263888889,0.032739880) (0.270833333,0.030284945)%
    (0.277777778,0.027885632) (0.284722222,0.025542019) (0.291666667,0.023254065) (0.298611111,0.021021620)%
    (0.305555556,0.018844434) (0.312500000,0.016722164) (0.319444444,0.014654381) (0.326388889,0.012640580)%
    (0.333333333,0.010680185) (0.340277778,0.008772559) (0.347222222,0.006917005) (0.354166667,0.005112780)%
    (0.361111111,0.003359094) (0.368055556,0.001655121) (0.375000000,0.000000000) (0.381944444,-0.001607157)%
    (0.388888889,-0.003167261) (0.395833333,-0.004681244) (0.402777778,-0.006150051) (0.409722222,-0.007574640)%
    (0.416666667,-0.008955977) (0.423611111,-0.010295032) (0.430555556,-0.011592777) (0.437500000,-0.012850187)%
    (0.444444444,-0.014068229) (0.451388889,-0.015247871) (0.458333333,-0.016390069) (0.465277778,-0.017495775)%
    (0.472222222,-0.018565927) (0.479166667,-0.019601457) (0.486111111,-0.020603279) (0.493055556,-0.021572297)%
    (0.500000000,-0.022509401) (0.506944444,-0.023415464) (0.513888889,-0.024291346) (0.520833333,-0.025137887)%
    (0.527777778,-0.025955913) (0.534722222,-0.026746234) (0.541666667,-0.027509640) (0.548611111,-0.028246905)%
    (0.555555556,-0.028958785) (0.562500000,-0.029646020) (0.569444444,-0.030309331) (0.576388889,-0.030949420)%
    (0.583333333,-0.031566973) (0.590277778,-0.032162660) (0.597222222,-0.032737131) (0.604166667,-0.033291021)%
    (0.611111111,-0.033824947) (0.618055556,-0.034339509) (0.625000000,-0.034835292) (0.631944444,-0.035312865)%
    (0.638888889,-0.035772779) (0.645833333,-0.036215572) (0.652777778,-0.036641764) (0.659722222,-0.037051863)%
    (0.666666667,-0.037446362)%
  };%
}
\def\curveVaryingBelow{%
  \draw[rateBelow] plot coordinates {%
    (0.000000000,-0.150000000) (0.006944444,-0.146785071) (0.013888889,-0.143563307) (0.020833333,-0.140336430)%
    (0.027777778,-0.137106156) (0.034722222,-0.133874197) (0.041666667,-0.130642253) (0.048611111,-0.127412011)%
    (0.055555556,-0.124185139) (0.062500000,-0.120963285) (0.069444444,-0.117748072) (0.076388889,-0.114541097)%
    (0.083333333,-0.111343926) (0.090277778,-0.108158091) (0.097222222,-0.104985088) (0.104166667,-0.101826377)%
    (0.111111111,-0.098683376) (0.118055556,-0.095557460) (0.125000000,-0.092449960) (0.131944444,-0.089362161)%
    (0.138888889,-0.086295299) (0.145833333,-0.083250564) (0.152777778,-0.080229093) (0.159722222,-0.077231973)%
    (0.166666667,-0.074260240) (0.173611111,-0.071314878) (0.180555556,-0.068396817) (0.187500000,-0.065506936)%
    (0.194444444,-0.062646061) (0.201388889,-0.059814966) (0.208333333,-0.057014372) (0.215277778,-0.054244950)%
    (0.222222222,-0.051507318) (0.229166667,-0.048802045) (0.236111111,-0.046129652) (0.243055556,-0.043490609)%
    (0.250000000,-0.040885341) (0.256944444,-0.038314225) (0.263888889,-0.035777594) (0.270833333,-0.033275738)%
    (0.277777778,-0.030808904) (0.284722222,-0.028377296) (0.291666667,-0.025981081) (0.298611111,-0.023620387)%
    (0.305555556,-0.021295306) (0.312500000,-0.019005894) (0.319444444,-0.016752172) (0.326388889,-0.014534132)%
    (0.333333333,-0.012351731) (0.340277778,-0.010204902) (0.347222222,-0.008093545) (0.354166667,-0.006017537)%
    (0.361111111,-0.003976729) (0.368055556,-0.001970948) (0.375000000,0.000000000) (0.381944444,0.001936331)%
    (0.388888889,0.003838280) (0.395833333,0.005706099) (0.402777778,0.007540059) (0.409722222,0.009340447)%
    (0.416666667,0.011107561) (0.423611111,0.012841717) (0.430555556,0.014543241) (0.437500000,0.016212469)%
    (0.444444444,0.017849752) (0.451388889,0.019455445) (0.458333333,0.021029915) (0.465277778,0.022573535)%
    (0.472222222,0.024086686) (0.479166667,0.025569753) (0.486111111,0.027023129) (0.493055556,0.028447209)%
    (0.500000000,0.029842392) (0.506944444,0.031209081) (0.513888889,0.032547681) (0.520833333,0.033858600)%
    (0.527777778,0.035142246) (0.534722222,0.036399029) (0.541666667,0.037629357) (0.548611111,0.038833641)%
    (0.555555556,0.040012290) (0.562500000,0.041165711) (0.569444444,0.042294313) (0.576388889,0.043398498)%
    (0.583333333,0.044478672) (0.590277778,0.045535235) (0.597222222,0.046568585) (0.604166667,0.047579118)%
    (0.611111111,0.048567227) (0.618055556,0.049533300) (0.625000000,0.050477723) (0.631944444,0.051400879)%
    (0.638888889,0.052303146) (0.645833333,0.053184898) (0.652777778,0.054046505) (0.659722222,0.054888334)%
    (0.666666667,0.055710745)%
  };%
}
\def\curveConstantAbove{%
  \draw[rateAbove] plot coordinates {%
    (0.000000000,0.150000000) (0.006944444,0.150142066) (0.013888889,0.150255608) (0.020833333,0.150340433)%
    (0.027777778,0.150396393) (0.034722222,0.150423392) (0.041666667,0.150421382) (0.048611111,0.150390365)%
    (0.055555556,0.150330394) (0.062500000,0.150241570) (0.069444444,0.150124046) (0.076388889,0.149978020)%
    (0.083333333,0.149803741) (0.090277778,0.149601501) (0.097222222,0.149371640) (0.104166667,0.149114539)%
    (0.111111111,0.148830624) (0.118055556,0.148520358) (0.125000000,0.148184243) (0.131944444,0.147822816)%
    (0.138888889,0.147436649) (0.145833333,0.147026344) (0.152777778,0.146592532) (0.159722222,0.146135868)%
    (0.166666667,0.145657034) (0.173611111,0.145156731) (0.180555556,0.144635678) (0.187500000,0.144094610)%
    (0.194444444,0.143534276) (0.201388889,0.142955435) (0.208333333,0.142358855) (0.215277778,0.141745308)%
    (0.222222222,0.141115573) (0.229166667,0.140470426) (0.236111111,0.139810647) (0.243055556,0.139137008)%
    (0.250000000,0.138450281) (0.256944444,0.137751229) (0.263888889,0.137040606) (0.270833333,0.136319159)%
    (0.277777778,0.135587622) (0.284722222,0.134846717) (0.291666667,0.134097151) (0.298611111,0.133339619)%
    (0.305555556,0.132574798) (0.312500000,0.131803349) (0.319444444,0.131025916) (0.326388889,0.130243126)%
    (0.333333333,0.129455585) (0.340277778,0.128663882) (0.347222222,0.127868588) (0.354166667,0.127070251)%
    (0.361111111,0.126269404) (0.368055556,0.125466556) (0.375000000,0.124662199) (0.381944444,0.123856805)%
    (0.388888889,0.123050825) (0.395833333,0.122244693) (0.402777778,0.121438822) (0.409722222,0.120633607)%
    (0.416666667,0.119829425) (0.423611111,0.119026633) (0.430555556,0.118225572) (0.437500000,0.117426564)%
    (0.444444444,0.116629915) (0.451388889,0.115835914) (0.458333333,0.115044835) (0.465277778,0.114256934)%
    (0.472222222,0.113472454) (0.479166667,0.112691623) (0.486111111,0.111914653) (0.493055556,0.111141743)%
    (0.500000000,0.110373081) (0.506944444,0.109608840) (0.513888889,0.108849180) (0.520833333,0.108094251)%
    (0.527777778,0.107344192) (0.534722222,0.106599129) (0.541666667,0.105859180) (0.548611111,0.105124451)%
    (0.555555556,0.104395040) (0.562500000,0.103671035) (0.569444444,0.102952516) (0.576388889,0.102239555)%
    (0.583333333,0.101532215) (0.590277778,0.100830552) (0.597222222,0.100134616) (0.604166667,0.099444448)%
    (0.611111111,0.098760086) (0.618055556,0.098081559) (0.625000000,0.097408891) (0.631944444,0.096742101)%
    (0.638888889,0.096081204) (0.645833333,0.095426208) (0.652777778,0.094777117) (0.659722222,0.094133932)%
    (0.666666667,0.093496649)%
  };%
}
\def\curveConstantBelow{%
  \draw[rateBelow] plot coordinates {%
    (0.000000000,-0.150000000) (0.006944444,-0.149829654) (0.013888889,-0.149631317) (0.020833333,-0.149405323)%
    (0.027777778,-0.149152051) (0.034722222,-0.148871919) (0.041666667,-0.148565387) (0.048611111,-0.148232954)%
    (0.055555556,-0.147875154) (0.062500000,-0.147492552) (0.069444444,-0.147085749) (0.076388889,-0.146655371)%
    (0.083333333,-0.146202071) (0.090277778,-0.145726526) (0.097222222,-0.145229436) (0.104166667,-0.144711517)%
    (0.111111111,-0.144173501) (0.118055556,-0.143616135) (0.125000000,-0.143040176) (0.131944444,-0.142446390)%
    (0.138888889,-0.141835547) (0.145833333,-0.141208425) (0.152777778,-0.140565800) (0.159722222,-0.139908448)%
    (0.166666667,-0.139237144) (0.173611111,-0.138552656) (0.180555556,-0.137855748) (0.187500000,-0.137147175)%
    (0.194444444,-0.136427683) (0.201388889,-0.135698006) (0.208333333,-0.134958866) (0.215277778,-0.134210973)%
    (0.222222222,-0.133455020) (0.229166667,-0.132691686) (0.236111111,-0.131921634) (0.243055556,-0.131145508)%
    (0.250000000,-0.130363936) (0.256944444,-0.129577526) (0.263888889,-0.128786870) (0.270833333,-0.127992538)%
    (0.277777778,-0.127195083) (0.284722222,-0.126395036) (0.291666667,-0.125592910) (0.298611111,-0.124789200)%
    (0.305555556,-0.123984377) (0.312500000,-0.123178898) (0.319444444,-0.122373196) (0.326388889,-0.121567687)%
    (0.333333333,-0.120762768) (0.340277778,-0.119958819) (0.347222222,-0.119156198) (0.354166667,-0.118355249)%
    (0.361111111,-0.117556296) (0.368055556,-0.116759647) (0.375000000,-0.115965594) (0.381944444,-0.115174412)%
    (0.388888889,-0.114386360) (0.395833333,-0.113601682) (0.402777778,-0.112820608) (0.409722222,-0.112043353)%
    (0.416666667,-0.111270118) (0.423611111,-0.110501092) (0.430555556,-0.109736450) (0.437500000,-0.108976355)%
    (0.444444444,-0.108220958) (0.451388889,-0.107470399) (0.458333333,-0.106724807) (0.465277778,-0.105984301)%
    (0.472222222,-0.105248988) (0.479166667,-0.104518969) (0.486111111,-0.103794333) (0.493055556,-0.103075161)%
    (0.500000000,-0.102361526) (0.506944444,-0.101653494) (0.513888889,-0.100951121) (0.520833333,-0.100254458)%
    (0.527777778,-0.099563549) (0.534722222,-0.098878431) (0.541666667,-0.098199135) (0.548611111,-0.097525686)%
    (0.555555556,-0.096858105) (0.562500000,-0.096196407) (0.569444444,-0.095540600) (0.576388889,-0.094890692)%
    (0.583333333,-0.094246682) (0.590277778,-0.093608567) (0.597222222,-0.092976342) (0.604166667,-0.092349995)%
    (0.611111111,-0.091729513) (0.618055556,-0.091114879) (0.625000000,-0.090506073) (0.631944444,-0.089903072)%
    (0.638888889,-0.089305852) (0.645833333,-0.088714385) (0.652777778,-0.088128642) (0.659722222,-0.087548590)%
    (0.666666667,-0.086974196)%
  };%
}
\begin{tikzpicture}[font=\small,
 rateAbove/.style={bluegraph,line width=1.0pt,line join=round},
 rateBelow/.style={redgraph,line width=1.0pt,dash pattern=on 4pt off 2pt,line join=round},
 baselineRate/.style={black!65,line width=.65pt},
 guideRate/.style={black!24,line width=.4pt}]
\foreach \offset/\labeltext in {0/{(a) $a(v)=1/(1+3v)$},7.28/{(b) $a(v)=1$}}{
 \begin{scope}[shift={(\offset cm,0cm)},x=8.52cm,y=9.5cm]
 \node[above] at (1/3,.18) {\labeltext};
 \foreach \y/\marktext in {-.15/{-0.15},0/{0},.15/{0.15}} {
    \draw[guideRate] (0,\y)--(2/3,\y);
    \node[left,font=\footnotesize] at (0,\y) {$\marktext$};
 }
 \draw[guideRate] (3/8,-.17)--(3/8,.17);
 \draw[black!70,line width=.5pt] (0,.17)--(0,-.17)--(2/3,-.17);
 \foreach \x/\marktext in {0/{0},.375/{3/8},.666666667/{2/3}}{
    \draw[black!70] (\x,-.17)--++(0,-.007) node[below,font=\footnotesize] {$\marktext$};
 }
 \node[right] at (2/3,-.17) {$q$};
 \draw[baselineRate] (0,0)--(2/3,0);
 \ifdim\offset pt=0pt
    \curveVaryingBelow
    \curveVaryingAbove
    \draw[fill=black,draw=white,line width=.55pt] (3/8,0) circle[radius=2.1pt];
    \node[left] at (0,.202) {$\Delta_v$};
 \else
    \curveConstantBelow
    \curveConstantAbove
 \fi
 \end{scope}
}
\draw[rateAbove] (1,-2.63)--++(.78,0) node[right,black] {$v=3/20$};
\draw[baselineRate] (5.55,-2.63)--++(.78,0) node[right,black] {$v=0$};
\draw[rateBelow] (9.2,-2.63)--++(.78,0) node[right,black] {$v=-3/20$};
\end{tikzpicture}
\endgroup
\caption{Rate differences \eqref{eq:figmetric} for \eqref{eq:example},
interpolated linearly between nodes $q=j/144$, $0\le j\le96$. In (a)
$\Delta_v(3/8)=0$ for all small $v$. In (b) neither curve for
$v=\pm3/20$ vanishes on the plotted interval.}\label{fig:rates}
\end{figure}

For the same example let $\theta\to\Theta_*$ and take balls of order
$b$. Since $\kappa'(\Theta_*)\ne0$, the bound
$\omega=O(\rho)$ becomes
\[
 b\left|\theta-\frac38\right|=O(\rho)\quad(c_0=3),\qquad
 b=O(\rho)\quad(c_0=0).
\]
For $a=1$ and $h(v)=v^{k+1}/(k+1)$, $k\ge1$ an integer, the
corresponding condition is $b=O(\rho^{1/k})$ at every interior
product. Each of these conditions is sharp when
$d_\perp=O(n^+-n)$ by Theorem~\ref{thm:quant}.

On the planar cuts in \eqref{eq:plane} one can instead replace
$\rho$ in these sufficient conditions by
$\nu^{-3/4}$. For example with $c_0=3$ fix the
radius and take $\eps=(3/8+\nu^{-3/4})/\nu$.
Then the difference between $\nu$ and $3/(8\eps)$ tends to infinity
despite the unit gap. On the square cuts that difference must stay
bounded. With $c_0=0$, a radius of order
$\nu^{-3/4}$ suffices on the selected cuts, and every
planar family of such graphs with $\theta\to\Theta_*$ has
$b=O(\nu^{-3/4})$.

\subsection{The endpoint and the norm of comparison}
To test the additional endpoint condition, keep $D$ and
$f=a(v)(h(v)-u)$ from \eqref{eq:example}. Choose
\[
 a(v)=1+v^2,\qquad h(v)=(\arctan v-v)/2 .
\]
Then $\Omega_q(v)=-(1/2+\kappa(q))v^2$ vanishes identically only at
$q=2/3$, where $\lambda(q)=1$. For each sufficiently small nonzero
scalar $v$, the pointwise relaxation rate $a(v)$ exceeds $a(0)=1$.
For a small nonzero bump $\psi$ vanishing on an open set, the
multiplier in \eqref{eq:threshold} tends pointwise to the discontinuous
indicator of $\{\psi=0\}$. Thus \eqref{eq:threshold} fails and
Theorem~\ref{thm:class} excludes all products.

For $h=0$ and $f=-u+(1+v)u^2$ both conditions in
\eqref{eq:test} hold at $2/3$. Take $g=0$, $m=1$, $n=N^2$ and
$\eps=2/(3(n+\ell))$, $0<\ell\le1$. Then
\[
 \Delta_f=(1-\lambda(\eps n))/\eps
         =\big(6/5+o(1)\big)\ell ,
\]
since $\lambda'(2/3)=6/5$. Despite the growing spatial gap $2N+1$,
the best relative exponent stays bounded for $\ell=1$, and
$\ell\to0$ precludes uniform normal domination.

At the exact threshold $\eps n=2/3$ the ordinary reaction can
decide existence. Keeping $f=-u+(1+v)u^2$, we set
$g=(j_u u,j_v v)^T$ with $j_u,j_v$ fixed. The matrix $B(2/3)$
is symmetric with unit slow eigenvector $(-1,2)^T/\sqrt5$.
Differentiating its simple eigenvalue under the perturbation $-\eps J$
gives
\[
 \Delta_f=\frac{1-\eps j_u-
  (1-\eps(j_u+4j_v)/5+O(\eps^2))}{\eps}
  =\frac45(j_v-j_u)+O(\eps).
\]
Hence these cuts support graphs on a fixed ball with the required
bounds exactly when $j_v>j_u$.

For \eqref{eq:example} with $c_0=3$ the derivative of the lift at
zero on an $H^s$-unit slow wave of energy $n$ has fast component
$\kappa(\eps n)$ times that wave, by the spectral ordering in
Section~\ref{sec:necessity}. The corresponding derivative of
$\mathcal K$ has zero fast component. Thus at $t=0$ the derivative
error on retained inputs is at least $|\kappa(\eps n)|$ in $H^s$
and $|\kappa(\eps n)|/(1+n)$ in $H^{s-2}$. The first quantity tends
to $1/3$. At every order $s-2\alpha$ the lower bound is
$|\kappa(\eps n)|(1+n)^{-\alpha}$. Since $\eps n\to3/8$,
this proves sharpness in both estimates of \eqref{eq:compare}
even on retained inputs, by differentiation at zero.

\subsection{Equal real parts with nonconstant imaginary parts}
The distinction between Theorems~\ref{thm:packets} and~\ref{thm:phase}
already arises with two fast and two slow components. Let
\[
 J_2=\mat0{-1}10,\qquad D=\mat{2I}0II,\qquad
 f(u,v)=|v|^2J_2 v-u,\qquad g=0 .
\]
The equilibrium pencil is block triangular, with $H=0$, $A_0=I$
and $S_0=I$, so \eqref{eq:stability} holds. At zero product,
\begin{equation}\label{eq:rotating}
 S(v)=I+J_2(|v|^2 I+2vv^T),\qquad
 \spec S(v)=\{1\pm i\sqrt3\,|v|^2\}.
\end{equation}
For $v\ne0$ the symmetric factor of the second term is positive
definite of condition number three. Conjugating by its square root
gives a skew-symmetric second term. Hence
$\|e^{t(S(v)-I)}\|\le\sqrt3$ for all real $t$, uniformly including
zero. In particular \eqref{eq:matrixtest} holds at zero product
for all profiles and all the radii in Theorem~\ref{thm:packets}.
Theorem~\ref{thm:phase} nevertheless excludes this product by
\eqref{eq:rotating}. At positive product the common slow eigenvalue
at equilibrium in \eqref{eq:pointmatrix} is $1$, with multiplicity
two and complementary rate $2+1/\Theta$. Its persistence as a
semisimple double eigenvalue would require $h_v=0$ by the two
block rows. This also fails.
\section*{Use of artificial intelligence}
OpenAI Codex was used extensively to develop and check the mathematical
arguments, search the literature, draft and revise the manuscript, prepare
the figures and run the reproducibility checks. Google Antigravity
was used to suggest revisions to the prose, proof presentation and
figure captions and to check the build of its proposed revision.
\newcommand{\arxivrecord}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexrecord}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}

\end{document}